\newif\ifllncs
\llncsfalse  

\ifllncs
    \documentclass[envcountsame,envcountsect,oribibl]{llncs}
\else
    \documentclass[letterpaper,11pt]{article}
\fi

\usepackage{amsmath,amssymb,mathtools}
\usepackage{enumitem,xspace,etoolbox}
\ifllncs
    \providecommand{\qedhere}{}
    \AtEndEnvironment{proof}{\qed}
\else
    \usepackage[margin=1in]{geometry}
    \usepackage{amsthm}
    \AtBeginEnvironment{thebibliography}{\small\raggedright}
    \apptocmd{\thebibliography}{\setlength{\itemsep}{.4pt plus .3pt minus .3pt}}{}{}
\fi
\usepackage{footmisc}
\usepackage{graphicx,booktabs,array,tabularx,bm}
\usepackage{float} 
\usepackage{xcolor,tikz}
\usepackage{microtype}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{placeins}
\usepackage[capitalise,nameinlink]{cleveref}

\numberwithin{equation}{section}
\definecolor{Maroon}{cmyk}{0,0.87,0.68,0.32}
\definecolor{ink}{HTML}{172F45}
\definecolor{accent}{HTML}{00675D}
\definecolor{sky}{HTML}{DFEAF3}
\definecolor{mint}{HTML}{DFF1EB}
\definecolor{slate}{HTML}{526471}
\definecolor{hair}{HTML}{91A7B0}
\newcommand{\papertitle}{Reusable Non-Interactive Classical Verification of QMA from LWE}
\hypersetup{
    hypertexnames=false,
    colorlinks=true,
    linkcolor=ink,
    citecolor=Maroon,
    urlcolor=accent,
    pdftitle={\papertitle},
    pdfdisplaydoctitle=true,
    bookmarksnumbered=true,
    bookmarksopen=true,
    bookmarksopenlevel=1,
    bookmarksdepth=3
}
\ifllncs
    \spnewtheorem{assumption}[theorem]{Assumption}{\bfseries}{\itshape}
    \spnewtheorem{construction}[theorem]{Construction}{\bfseries}{\rmfamily}
\else
    \newtheorem{theorem}{Theorem}[section]
    \newtheorem{lemma}[theorem]{Lemma}
    \newtheorem{proposition}[theorem]{Proposition}
    \newtheorem{corollary}[theorem]{Corollary}
    
    \newtheorem{assumption}[theorem]{Assumption}
    \theoremstyle{definition}
    \newtheorem{definition}[theorem]{Definition}
    \newtheorem{construction}[theorem]{Construction}
    \newtheorem{remark}[theorem]{Remark}
    
\fi
\renewcommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}

\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\defref}[1]{Definition~\ref{#1}}

\newcommand{\QMA}{\mathsf{QMA}}
\newcommand{\BQP}{\mathsf{BQP}}
\newcommand{\QCMA}{\mathsf{QCMA}}
\newcommand{\LWE}{\mathsf{LWE}}

\newcommand{\tr}{\Tr}
\setlist{leftmargin=*,topsep=4pt plus 1pt,itemsep=2pt plus 1pt,parsep=1pt,partopsep=0pt}
\allowdisplaybreaks[1]
\usetikzlibrary{arrows.meta,positioning,calc}

\ifllncs\else
\makeatletter
\patchcmd{\l@section}{1.0em \@plus\p@}{.44em \@plus .3pt}{}{}
\makeatother
\fi

\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{claim}{Claim}{Claims}
\crefname{fact}{Fact}{Facts}
\crefname{exttheorem}{External Theorem}{External Theorems}
\crefname{definition}{Definition}{Definitions}
\crefname{construction}{Construction}{Constructions}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{equation}{}{}
\Crefname{equation}{Equation}{Equations}
\crefname{enumi}{item}{items}
\crefname{appendix}{Appendix}{Appendices}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\poly}{\operatorname{poly}}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\bin}{\operatorname{bin}}
\newcommand{\rnd}{\operatorname{rnd}}
\newcommand{\enc}{\operatorname{enc}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\opnorm}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\qabs}[1]{\lvert #1\rvert_q}
\newcommand{\eps}{\epsilon}

\newcommand{\E}{\mathop{\mathbb{E}}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\braket}[2]{\langle #1\vert #2\rangle}

\newcommand{\proj}[1]{\lvert #1\rangle\!\langle #1\rvert}

\newcommand{\CNOT}{\mathrm{CNOT}}
\newcommand{\CCZ}{\mathrm{CCZ}}
\newcommand{\CZ}{\mathrm{CZ}}
\newcommand{\SWAP}{\mathrm{SWAP}}
\newcommand{\Had}{\mathrm{H}}
\newcommand{\Mg}{\mathsf{M}}          
\newcommand{\cczk}{\mathrm{ccz}}       

\newcommand{\alg}[1]{\mathsf{#1}}
\newcommand{\epsfront}{\epsilon_{\mathrm{front}}}
\newcommand{\KeyGen}{\alg{KeyGen}}
\newcommand{\Prove}{\alg{Prove}}
\newcommand{\Read}{\alg{Read}}
\newcommand{\Gen}{\alg{Gen}}
\newcommand{\Prep}{\alg{Prep}}
\newcommand{\Dec}{\alg{Dec}}
\newcommand{\Cache}{\alg{Cache}}
\newcommand{\LocalKey}{\alg{LocalKey}}
\newcommand{\Mask}{\alg{Mask}}

\newcommand{\Punct}{\alg{Puncture}}

\newcommand{\pk}{\mathsf{pk}}
\newcommand{\vk}{\mathsf{vk}}
\newcommand{\tk}{\mathsf{tk}}

\newcommand{\Lyes}{L_{\mathrm{yes}}}
\newcommand{\Lno}{L_{\mathrm{no}}}

\newcommand{\Lam}{\Lambda}
\newcommand{\Net}{\mathcal{N}}
\newcommand{\Tsym}{\mathcal{T}}
\newcommand{\Lay}{\mathcal{L}}
\newcommand{\nrep}{n_{\mathrm{rep}}}

\newcommand{\epshide}{\epsilon_{\mathrm{hide}}}
\newcommand{\epstree}{\epsilon_{\mathrm{tree}}}

\makeatletter
\newcommand*{\doi}{\begingroup\catcode`\_=12 \catcode`\#=12 \catcode`\%=12 \doi@}
\newcommand*{\doi@}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}\endgroup}
\makeatother
\ifllncs
    \let\paperdoi\doi
    \AtBeginDocument{\let\doi\paperdoi}
\fi

\ifllncs
    \title{\papertitle}
\else
    \title{Reusable Non-Interactive Classical Verification\\[3pt]of QMA from LWE}
\fi
\ifllncs
    \author{Anonymous submission}
    \institute{}
    \hypersetup{pdfauthor={Anonymous}}
\else
    \author{Agni Datta \and Omri Shmueli \and Tomer Solomon}
    \date{December 2026}
    \hypersetup{pdfauthor={Agni Datta, Omri Shmueli, Tomer Solomon}}
\fi

\begin{document}

\ifllncs
    \pagestyle{plain}
\else
    \pagenumbering{roman}
\fi
\maketitle
\begin{abstract}
We construct a reusable non-interactive classical argument for $\QMA$ in the standard model, assuming the sub-exponential quantum hardness of polynomial-modulus Learning with Errors ($\LWE$).

\vspace{1.5mm}
The verifier publishes a key once and keeps a secret verification key. A quantum prover can then prove any polynomial number of statements, sending one classical message per proof. The prover may learn each verification bit before choosing its next statement and proof. In fact, soundness holds even for superposition queries to the verifier. The honest prover uses polynomially many witness copies. Completeness and soundness errors are exponentially small.

\vspace{1.5mm}
To reuse the key, we introduce \emph{programmable oblivious state preparation}. A hidden program determines the basis in which the prover prepares a qubit for each statement. We can change this basis for one statement without the prover noticing, even as it learns the verifier's decisions on other statements.

\vspace{1.5mm}
A key difficulty in proving soundness is that our analysis yields a \emph{pseudo-state}, which may have negative eigenvalues. Even for a computation that always rejects, a pseudo-state can pass every history check with certainty. To overcome this, we show that passing the verifier's test, which inspects a single random step of the computation, would also mean passing it many times in a row on the same state. No pseudo-state can do this when the statement is false.
\end{abstract}

\ifllncs
    \thispagestyle{plain}
\else
    \thispagestyle{empty}
    \clearpage
    \thispagestyle{empty}
    \pdfbookmark[1]{Contents}{contents}
    {\small
     \setlength{\parskip}{0pt}
     \tableofcontents}
    \clearpage
    \pagenumbering{arabic}
    \pagestyle{plain}
\fi

\section{Introduction}\label{sec:intro}

A classical verifier receives a proof from a quantum prover, checks it using a secret key, and rejects. Can the verifier tell the prover that it rejected and still use the same key?

Mahadev~\cite{Mah18} showed that, assuming the hardness of Learning with Errors ($\LWE$), a classical verifier can verify any efficient quantum computation by interacting with a single quantum prover. We would like the verifier to publish a key once, before seeing any of the computations, and from then on receive a \emph{single classical message} for each computation. Since verification is private, one might hope to keep the outcome of each verification secret. Even this can be difficult.

\paragraph{How does the prover learn the verification bit?}
Consider a client who asks a quantum server to prove a statement $x$. The server sends a maliciously chosen proof, which the client rejects. Without telling the server, the client asks a \emph{different} server for a proof of the same statement. Suppose the two servers are operated by the same party and the client seeks a second proof only upon rejection. The request itself tells the first server that its proof was rejected.

More generally, a prover can use each verification bit to choose its next statement and proof. Even in the classical setting, the distinction matters. For instance, the verifiable computation scheme of Gennaro, Gentry and Parno~\cite{GGP10} guarantees security when the worker does not learn the verification decisions, or, with feedback, until the first rejection.

We would like to reveal the outcome of \emph{every} verification, including every rejection, and continue using the same key. We ask whether this is possible even for $\QMA$, where the prover receives a quantum witness and the verifier is entirely classical.

\subsection{Our Results}\label{sec:our-results}

We answer the question affirmatively. In fact, we allow the prover to query the verifier in superposition.

\begin{theorem}[Informal, see \thmref{thm:qma}]\label[theorem]{thm:intro-qma}
Assume the sub-exponential quantum hardness of decisional $\LWE$ with polynomial modulus (Assumption~\ref{ass:lwe}). Every promise problem in $\QMA$ has a non-interactive argument with a statement-independent public key generated by the verifier and one classical message from the prover. The classical verifier checks proofs deterministically using a fixed secret key and keeps no mutable state between proofs. For all sufficiently large $\lambda$, the following hold.
\begin{itemize}
\item \textbf{Completeness.} For every key pair in the support of $\KeyGen$, every YES instance and any valid witness, the honest quantum polynomial-time prover, given polynomially many independent copies of the witness, is rejected with probability at most $2^{-\lambda}$.
\item \textbf{Adaptive soundness.} Any quantum adversary of size at most $2^\lambda$ that receives the public key and makes at most $2^\lambda$ coherent queries to the verification decision outputs a NO instance and an accepting proof with probability at most $2^{-\lambda}$.
\end{itemize}
All honest costs are polynomial in $\lambda$ and the statement length.
\end{theorem}

\paragraph{What is reusable?}
Fix a $\QMA$ verifier and a padded input length. The verifier generates $(\pk,\vk)$ once, publishes $\pk$ and keeps $\vk$ secret. The same key pair supports \emph{any polynomial number of proofs}, without specifying the polynomial in advance. Each honest proof uses fresh witness copies. In particular, for $\BQP$ the prover needs no witness.

The adversary can choose the statement after seeing $\pk$, retain quantum memory, revisit a previous statement and apply the unitary
$$
 |x,\pi,z\rangle\ \longmapsto\
 |x,\pi,z\oplus\Read(\vk,x,\pi)\rangle.
$$
It can output a pair it queried earlier. The soundness probability is over the verifier's key generation and the adversary's execution. In particular, for every polynomial $q$, the probability that a polynomial-time prover \emph{ever} gets a NO instance accepted in $q$ classical submissions is at most $q\cdot 2^{-\lambda}$ for sufficiently large $\lambda$. Indeed, outputting a uniformly chosen submission loses at most a factor of $q$, even if the reduction cannot tell which statements are NO instances.\footnote{Pad shorter transcripts with a distinguished failure outcome. The reduction only has to record the selected submission.} The honest prover has no oracle access and sends a single message.

\paragraph{Why sub-exponential hardness?}
Barhoush, Morimae, Nishimaki and Yamakawa~\cite[Definition~12 and Theorem~7]{BMNY26} give a conditional barrier to proving adaptive soundness for non-interactive classical verification of $\QMA$, including private verification. Under their sub-exponential $\QMA$--$\QCMA$ gap hypothesis, they rule out quantum black-box reductions to falsifiable assumptions that turn every inverse-polynomial soundness violation into an inverse-polynomial advantage. Our proof can lose a factor of $2^m$ when comparing the outcomes of measurements on $m$ qubits, and $2^n$ when guessing a target statement of length $n$. We use the quantitative hardness of $\LWE$ to absorb these losses.

\subsection{Our Techniques}\label{sec:techniques}

\paragraph{Verifying a computation that always rejects.}
Consider the following verification circuit. Initialize a bit to zero, flip it, and accept if it is zero. Of course this circuit always rejects. To verify a history of the computation, we can check that the bit starts at zero, that it flips, or that it ends at zero. No quantum state can pass all three checks with certainty. \emph{The following trace-one Hermitian operator can.}
$$
  W=\frac{1}{4}\bigl(I+Z_{\rm data}+X_{\rm clock}X_{\rm data}\bigr).
$$
The data bit is zero with certainty when we read it in the computational basis, at either value of the clock. If instead we measure both qubits in the Hadamard basis, their signs agree with certainty, exactly as required by the propagation check for $X$. How is this possible?

The two nonidentity Pauli operators in $W$ anticommute. Consequently, the smallest eigenvalue of $W$ is $(1-\sqrt{2})/4$. Yet \emph{every commuting Pauli measurement} on $W$ gives a valid probability distribution (Remark~\ref{rem:two-time}). This is an example of a \emph{pseudo-state}, a trace-one operator that is nonnegative on stabilizer outcomes~\cite{ZOR20}.

This distinction is at the heart of our soundness proof. We can hide a list of commuting Pauli measurements from a prover and recover their outcomes from a single classical reply. The guarantee we obtain against a dishonest prover gives precisely the weaker positivity condition above. Thus, even for the one-bit computation, the usual spectral gap of the history test does not suffice.

\paragraph{Private commuting Pauli measurements.}
We formalize this task in \defref{def:spcpm}. The verifier hides a list $C$ of commuting Paulis in its public key $\pk$. A single classical reply determines a sign for every Pauli in the list. Write $\Pi_{C,v}$ for the projector onto the joint outcome $v$.

\begin{theorem}[Informal, see \thmref{thm:spcpm}]\label[theorem]{thm:intro-pcpm}
Given two-message oblivious state preparation with quantitative security, there is a static protocol for private commuting Pauli measurements. For every efficient prover there is a single pseudo-state $W$ such that, for every admissible list $C$ and joint outcome $v$,
$$
 \Pr[\text{the verifier decodes }v\text{ for }C]\le (1+\epsilon_d)\tr(W\Pi_{C,v}).
$$
On every record the decoded signs respect products. For an honest prover, the joint outcome distribution is within $N\eta$ of the Born distribution, where $N$ is the number of state preparations and $\eta$ their per-key error.
\end{theorem}

The order of quantifiers matters. We fix $W$ before choosing $C$. For each $C$, the probability is over fresh key generation and the prover's execution. In particular, we can bound the probability of passing all checks on many correlated blocks at once. We do not extract a quantum witness.

To recover a gap for pseudo-states, we ask for additional triples of qubits in the state $\mathrm{CCZ}|{+}{+}{+}\rangle$. The verifier only performs Pauli tests. In the analysis, a signed Clifford experiment on six tested triples lets us account for a Toffoli gate in expectation. This allows us to analyze a high power of the history test even though the verifier checks only a single term per block. We explain why taking powers helps in \secref{sec:power}.

\paragraph{Programmable oblivious state preparation.}
In oblivious state preparation (OSP)~\cite{BK24}, a classical sender causes a quantum receiver to prepare a qubit in a hidden basis and predicts the outcome of measuring in that basis from the receiver's classical reply. In our application, the basis depends on the statement $x$. We would like to change it at a single statement $x^*$ in the security proof. At the same time, we have to continue answering the prover's verification queries at every other statement. For this purpose we introduce \emph{programmable OSP}.

\begin{theorem}[Informal, see \thmref{thm:posp}]\label[theorem]{thm:intro-posp}
Under Assumption~\ref{ass:lwe}, there is a programmable OSP for any polynomial-size circuit layout. A classical public key hides a program $f$. At a public address $x$, the receiver prepares a qubit in the basis specified by $f(x)$. Two programs with the same layout are computationally indistinguishable even given coherent access to the private decoder on arbitrary replies at addresses where they agree.
\end{theorem}

More precisely, the decoder is available on any efficiently recognizable set of agreement with an efficiently computable common basis bit. Its local computation, given the basis bit and a public cache, is independent of the program and address lengths. The construction uses $\LWE$ alone. Its security bound has no multiplicative loss in the number of addresses or decoding queries, with the cost of simulating the queries charged to the reduction. Constant programs give ordinary two-message OSP (Corollary~\ref{cor:scalar-osp}). Table~\ref{tab:map} lists the formal statements.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ccc@{}}
\toprule
 & Definition & Construction & Guarantee\\
\midrule
Puncturable function & \ref{def:prg-owf-pprf} & \ref{con:tree} & \ref{lem:tree}\\
Programmable OSP & \ref{def:posp} & \ref{con:posp} & \ref{thm:posp}\\
Private commuting Pauli measurements & \ref{def:spcpm} & \ref{con:spcpm} & \ref{thm:spcpm}\\
Reusable $\QMA$ argument & \ref{def:decision-game} & \ref{con:qma} & \ref{thm:qma}\\
\bottomrule
\end{tabular*}
\caption{The four constructions and their security guarantees.}\label{tab:map}
\end{table}

\subsection{Related Work}\label{sec:related}

\paragraph{Non-interactive verification.}
Classical verification of quantum computation has been obtained in the quantum random oracle model~\cite{ACGH20,BKLMMVVY22}. In particular, Mantri~\cite[Corollary~5.12]{Man26} gives a publicly verifiable one-message classical argument for $\QMA$ using polynomially many independent witness copies. The query bound there concerns the random oracle. In our setting the adversary queries the private verifier's decision and the protocol uses no random oracle. Bartusek, Gupte, Mutreja and Shmueli~\cite{BGMS26} obtain blind, publicly verifiable delegation for $\BQP$ relative to a classical oracle, where the client sends an encryption of the input. Gheorghiu, Gupte, Havl\'{\i}\v{c}ek and Liu~\cite{GGHL26} give two-message protocols for $\BQP$ from quantum indistinguishability obfuscation, additionally assuming quantum-secure one-way functions for public verification. In both protocols the verifier uses the circuit to generate its first message.

Other works allow quantum preprocessing~\cite{CVZ20,MY22}, secret parameters~\cite{BG20}, or a quantum proof~\cite{Shm21,BCKM21}. The reusable malicious designated-verifier NIZK of Bartusek, Coladangelo, Khurana and Ma~\cite[Definition~6.1 and Theorem~6.2]{BCKM21} uses a single witness copy and gives the prover verification access. Under polynomial hardness the final false statement is fixed in advance. They observe that complexity leveraging gives adaptive soundness~\cite[footnote~10]{BCKM21}. Bartusek and Malavolta~\cite[Definition~4.3 and Theorem~4.5]{BM22} obtain a publicly verifiable NIZK argument for $\QMA$ with classical public data and a classical proof. Their construction uses witness encryption for $\QMA$. Their proposed instantiation uses classical indistinguishability obfuscation, $\LWE$ and a dual-mode verification protocol for which they give a quantum random oracle candidate. Public verification lets the prover compute each decision locally. Their soundness guarantee fixes the target before the public data are generated. We make no zero-knowledge claim.

\paragraph{Witness copies and interaction.}
Kalai, Khurana and Raizes~\cite{KKR26cat} give an interactive classical verification protocol for $\QMA$ from $\LWE$ using a single witness copy. Interaction with the honest verifier leaves the witness negligibly disturbed whenever the original verifier accepts with overwhelming probability. They also construct a maliciously secure two-party computation protocol between a classical client and a quantum server, allowing the client to keep hidden quantum memory across rounds~\cite{KKR26}. Our reusability guarantee concerns the classical keys. In our protocol each proof consumes $R b r_0$ independent witness copies, where $r_0=45$ and $b,R$ are polynomially bounded (\secref{sec:qma-parameters}).

\paragraph{Measurements and succinctness.}
Mahadev's measurement protocol~\cite{Mah18} relates the measurement outcomes to a physical state. Gunn, Kalai, Natarajan and Vill\'anyi~\cite{GKNV25} define classical commitments to quantum states that can later be opened qubit by qubit. Arora et al.~\cite{ABCC24} turn contextuality games into tests of a single computationally bounded device. Metger, Natarajan and Zhang~\cite[Theorems~1.1 and~7.5]{MNZ24} obtain succinct interactive arguments for $\QMA$ through compiled nonlocal games and a succinct self-test for Pauli measurements. Our proof uses multiplicativity of the decoded signs and positivity on commuting Pauli outcomes.

Bartusek, Liu and Malavolta~\cite{BLM26} give classically verifiable succinct arguments for $\QMA$ from OSP and collapsing hash functions. With quantum verifiers, Bartusek and Malavolta~\cite{BM26} obtain succinct arguments from collapsing hash functions alone, and Chiesa and Hu~\cite{CH26} obtain them in the quantum random oracle model without further assumptions. The bootstrapping protocol of~\cite{BM26} uses classical communication to expand a small supply of quantum correlations into claw states. Its security bounds the probability of recovering a claw. Here we require hiding even with access to the sender's private decoder.

\paragraph{Programming OSP.}
Our starting point is the two-message OSP of Bartusek and Khurana~\cite{BK24}. Related remote state preparation protocols include QFactory~\cite{CCKW19} and the one-round preparation of states in the $XY$-plane up to a $Z$ correction~\cite{AMMW24}. A close precedent for our hiding requirement is the batch key generation of Bartusek et al.~\cite[Definition~7.2]{BKLMMVVY22}, instantiated using indistinguishability obfuscation. There the public key and the secret keys on a set of indices where two mode functions agree hide which function was used. A reversible lookup in such a list of secret keys would suffice to answer coherent queries, but its cost could depend polynomially on the size of the domain. Our addresses are statements, of which there are exponentially many. We require only the restricted decoder, dispense with secret-key release and external-key programming, and obtain costs polynomial in the address length from $\LWE$ alone.

\paragraph{Concurrent and independent work.}
While attempting to upload the paper to hexagonmath.org, Hexagon brought to our attention a recent preprint by Chen, Cheng and Yu~\cite{CCY26}, posted on December~24, 2026. According to its description, it gives a non-interactive classical verification protocol for BQP in the plain model from LWE, based on a related pseudo-state approach, and it raises the question of soundness when the verifier's decisions are revealed to the prover. Our work differs in two respects. First, we verify QMA, not only BQP. Second, our verification key is reusable: soundness holds against a prover that learns the verifier's decision on every proof it submits, and even when it queries the verifier in superposition. Our results were obtained independently and before~\cite{CCY26} appeared. We regard the two works as concurrent and leave a detailed technical comparison to a future version.

\subsection{Open Questions}\label{sec:open}
Can one avoid either of the exponential losses in the proof? In light of~\cite{BMNY26}, for which notions of non-interactive verification can one obtain a reduction with polynomial loss? A second question concerns the assumptions needed for programmable OSP. For polynomially many addresses, a black-box construction follows from two-message OSP with per-key correctness and a puncturable function (Remark~\ref{rem:poly-domain}). Can one obtain programmable OSP with restricted coherent decoding over exponentially many addresses from OSP or dual-mode trapdoor claw-free functions in a black-box way?

\section{Technical Overview}\label{sec:overview}

The honest prover prepares a history state of the $\QMA$ verification circuit and some auxiliary qubits. The verifier chooses a hidden list of commuting Pauli observables and uses the prover's reply to read their signs. We first show how to check a computation on a pseudo-state using only Pauli measurements. We then explain how a classical verifier can obtain the joint measurement guarantee of \thmref{thm:intro-pcpm} and how to reuse its key. Figure~\ref{fig:dependencies} shows how the ingredients fit together.

\subsection{Why taking powers helps}\label{sec:power}

Let $A$ be the average pass effect of a history test on $a$ qubits. On a NO instance we have $\|A\|\le 1-g$ for an inverse-polynomial $g$. For a quantum state $\rho$, this immediately gives $\tr(\rho A)\le 1-g$. The example in \secref{sec:techniques} shows exactly where this reasoning fails for pseudo-states.

Here is a useful observation. Although a pseudo-state $W$ may have negative eigenvalues, every Pauli expectation lies in $[-1,1]$. Moreover, the coefficients in the Pauli expansion of $A^k$ are exponentially small in $gk$. Thus
$$
  |\tr(W A^k)|\le
  \sum_{P\in\{I,X,Y,Z\}^{\otimes a}}
       2^{-a}|\tr(PA^k)|\,|\tr(WP)|
  \le 4^a(1-g)^k .
$$
A polynomially bounded power of two $k$ suffices to make the right-hand side smaller than $1/2$. The difficulty is to get back from $A^k$ to $A$. Why should a pseudo-state that passes $A$ with high probability also pass a high power of $A$?

\paragraph{Squaring the test.}
Consider any linear functional $w$ with $|w(P)|\le1$ for each tensor Pauli $P$. Suppose we could show that $w(2C-C^2)\le1$ for $C=A,A^2,A^4,\ldots,A^{k/2}$. Rearranging and iterating, we would get
$$
  1-w(C^2)\le 2(1-w(C))
  \qquad\Longrightarrow\qquad
  1-w(A^k)\le k(1-w(A)).
$$
Together with the Pauli expansion bound this gives $w(A)\le 1-1/(2k)$.

The operator $2C-C^2$ is the effect of an efficient quantum test. Run a coherent implementation of $C$, copy out the decision bit, and uncompute. The event that the decision was zero and all workspace returned to zero has effect $(I-C)^2$. Its complement has effect $2C-C^2$. The analogous event for decision one has effect $C^2$, which lets us iterate. But these circuits use Toffoli gates, and positivity on stabilizer outcomes says nothing directly about their acceptance probabilities.

\paragraph{Where the six triples enter.}
Write $\Mg$ for the projector onto $\mathrm{CCZ}|{+}{+}{+}\rangle$ and $E=(I+\Mg)/2$ for the average pass effect of the three-qubit Pauli test of \secref{sec:triple}. We ask the honest prover for six triples per Toffoli gate, allowing for the largest of the above circuits. If the bound is $t$ Toffoli gates, the functional of interest is
$$
    w(C)=\tr\bigl(W(C\otimes E^{\otimes 6t})\bigr).
$$
The actual verifier checks the history and all the triples. In particular, $w(A)$ is exactly the probability that one block passes under the ideal Pauli law of $W$.

To see why six triples suffice, let $\mathcal T$ be the random Clifford operation of \lemref{lem:twirl}. There are two mixtures of stabilizer states $\sigma_+,\sigma_-$ such that, for every operator $B$ on a triple,
$$
 \Mg\tr(EB)=\mathcal T(B)+(2\sigma_+-3\sigma_-)\tr((I-E)B).
$$
The left side describes a perfect resource state weighted by the probability of passing the test. On the right side the first term is a physical operation. The correction is signed and has total absolute coefficient \emph{five}.

Reserve a uniformly chosen triple and test the other five. If they all pass, apply $\mathcal T$ to the reserved triple. If exactly one fails, test the reserved triple as well. If it passes, output $\sigma_+$ with sign $+1$ with probability $2/5$, or $\sigma_-$ with sign $-1$ with probability $3/5$. In every remaining case give score zero. For each possible failed triple there are five choices of the reserved triple. This cancels the factor of five in the correction. In signed expectation the experiment therefore outputs $\Mg$ weighted by the effect of testing all six triples, even in the presence of an arbitrary reference.

One copy of $\Mg$ implements a Toffoli gate by Clifford operations and measurements (\lemref{lem:injection}). Every branch of our signed experiment uses only stabilizer operations and has score in $[-1,1]$. Its expected score on a pseudo-state is therefore also in $[-1,1]$. This proves the desired bound on $w(2C-C^2)$ as well as $|w(P)|\le1$ for every Pauli $P$. The preceding argument now applies to $w$. The entire signed experiment takes place in the proof. The verifier never executes a powered test.

\paragraph{The history test.}
We use Feynman--Kitaev history states~\cite{KSV02}, a Gray-code clock, and gates diagonal in tensor products of $X$ and $Z$ bases, extending the two-basis gate set of~\cite{MN25}. Verification of physical quantum proofs by single-qubit measurements goes back to~\cite{MNS16,FHM18}. In our setting each block has a gap even for pseudo-states. Conditioning on stabilizer outcomes preserves this class of operators~\cite[Lemma~1]{ZOR20}, so we can amplify the gap on correlated blocks (\lemref{lem:repetition}).

\subsection{One pseudo-state for all hidden questions}\label{sec:all-questions}

Why ask for joint outcomes? If we check the signs of two commuting Paulis $P$ and $Q$, we would like their product to equal the sign assigned to $PQ$, even on a fabricated reply. We also want the mean of this product to agree, up to small error, with the mean we would have obtained had we asked for $PQ$ alone. The first property is algebraic. The second uses cryptography.

\paragraph{Hiding the question.}
Encode a Pauli $\zeta X^{s_X}Z^{s_Z}$ by $s=(s_X,s_Z)\in\mathbb F_2^{2m}$ and put $Js=(s_Z,0)$. The labels of a commuting list span a space on which $s\cdot Js'=s'\cdot Js$. We can therefore extend $J$ on that space to a symmetric matrix $\mathcal T$. Let the rows $a_j^\top$ of $\mathcal N$ be all nonzero binary vectors of weight at most three. Sample a uniform solution $b$ of
$$
 \sum_j b_ja_ja_j^\top=\mathcal T.
$$
The verifier uses $b_j$ as the hidden basis bit of the $j$th OSP instance. The prover applies a fixed CNOT network specified by $\mathcal N$ and reports the measurement bits together with its OSP replies. The sign rule of Construction~\ref{con:spcpm} respects products on every record.

\paragraph{Why weight three?}
To read the sign of $s$, only the rows satisfying $a_j\cdot s=1$ are active. Their basis bits obey $\sum_{j\,\mathrm{active}} b_j a_j=Js$. In fact, they are uniform subject to this single vector constraint. To see why, fix any admissible choice of active bits. The remaining matrix is symmetric and annihilates $s$. It suffices to span every such matrix by the rank-one forms of the inactive rows. For $s\ne0$, choose $i$ with $s_i=1$. The vectors $e_j+s_je_i$ for $j\ne i$ form a basis of $s^\perp$. Each basis vector has weight at most two, and \emph{the sum of any two has weight at most three}. The rank-one forms of these vectors and their pairwise sums give exactly the span we need (\lemref{lem:mask}).

\paragraph{From means to probabilities.}
Couple two questions containing $s$ in their spans by using the same active bits. OSP hiding lets us change the inactive bits one at a time, since reading the sign of $s$ never uses their private decoders. Thus the mean of each product agrees approximately with its singleton mean. Use all singleton means as the Pauli coefficients of one Hermitian operator. Expanding each joint projector in the Pauli basis now compares its expectation with the probability of the joint outcome. Adding a small multiple of the identity gives simultaneous domination and positivity on all stabilizer outcomes. Normalizing costs a dimension factor $2^m$ (\lemref{lem:static-comparison}). This construction of private commuting Pauli measurements uses ordinary two-message OSP as a black box.

\begin{figure}[tbp]
\centering
\resizebox{.97\linewidth}{!}{%
\begin{tikzpicture}[
  unit/.style={rounded corners=2pt,draw=hair,fill=sky!60,inner sep=5pt,align=center,text=ink,minimum height=31pt,font=\small},
  edge/.style={-Latex,draw=slate,semithick},
  tagtext/.style={font=\footnotesize,fill=white,text=slate,inner sep=1.6pt}]
\node[unit,minimum width=130pt] (lwe) at (0,0) {\textbf{Decisional LWE}\\Assumption~\ref{ass:lwe}};
\node[unit] (prf) at (-5.1,-1.95) {\textbf{Puncturable function}\\Lemma~\ref{lem:tree}};
\node[unit] (osp) at (0,-1.95) {\textbf{Programmable OSP}\\Theorem~\ref{thm:posp}};
\node[unit] (pcpm) at (5.1,-1.95) {\textbf{Static Pauli protocol}\\Theorem~\ref{thm:spcpm}};
\node[unit,fill=mint] (gap) at (5.1,-4.25) {\textbf{Gap for pseudo-states}\\Lemma~\ref{lem:pseudo-gap}};
\node[unit,fill=mint] (ccz) at (5.1,-6.13) {\textbf{CCZ identities}\\Section~\ref{sec:triple}};
\node[unit,fill=mint,draw=accent,line width=1pt,minimum width=144pt] (qma) at (0,-4.25)
{\textbf{Reusable QMA argument}\\Theorem~\ref{thm:qma}};
\draw[edge] (lwe.west) -| (prf.north);
\draw[edge] (lwe) -- (osp);
\draw[edge] (osp.east) -- (pcpm.west);
\draw[edge] (prf.south) -- node[tagtext,align=center]{puncturing} (prf.south |- qma.west) -- (qma.west);
\draw[edge] (osp.south) -- node[tagtext]{restricted decoding} (qma.north);
\draw[edge] (pcpm.south west) -- (qma.north east);
\draw[edge] (ccz) -- (gap);
\draw[edge] (gap.west) -- (qma.east);
\end{tikzpicture}}
\caption{Constant programs suffice for the static Pauli protocol. To reuse the key, we need programmable OSP with restricted decoding and a puncturable function. The gap for pseudo-states is information-theoretic.}\label{fig:dependencies}
\end{figure}

\subsection{Changing one question while answering all the others}\label{sec:change-one}

In the reusable scheme a pseudorandom function $H$ assigns a private tape $H(x)$ to each statement $x$. The tape determines the history slots, the triple tests and the randomness of the mask. A repeated statement gets the same tape. Since there are exponentially many statements, we cannot publish a separate copy of the measurement protocol for each one.

Each OSP instance instead hides a program that computes its basis bit from $x$. In the proof we would like to change the program at a target statement $x^*$ while still answering verification queries elsewhere. Ordinary OSP gives no hiding guarantee in the presence of decoding queries. Indeed, a receiver that could query the decoder at the hidden input could prepare a qubit honestly and measure it in the $X$ basis. Its outcome would agree with the decoded bit almost always for basis $X$ and only half of the time for basis $Y$.

\paragraph{How to program the basis.}
We start from the dual-mode approach to two-message OSP~\cite[Theorem~5.7]{BK24} and the encrypted choice of mode of Gupte and Vaikuntanathan~\cite[Section~6]{GV24}, following Brakerski~\cite{Bra18}. A bit $b$ is encoded as $B=AR+E+bG$, where $G$ is a gadget matrix. The receiver prepares a superposition over a bit $\alpha$ and vectors $s,r,e$ in boxes and measures the image $As+Br+e+\alpha\Delta$. Here $\Delta$ is the last gadget column. In mode zero, a hidden projection recovers $\alpha$. In mode one, $r$ can absorb $\Delta$ and the opening $R$ lets the sender predict the Fourier sign. The key point is that this works for an \emph{evaluated} encoding. We prove it directly from the algebra of the encodings. The construction of programmable OSP itself therefore uses more than black-box access to ordinary OSP.

We evaluate the hidden program using a leveled GSW computation~\cite{GSW13,BV14}. Only the last conversion to $B$ needs an opening that the sender can recover. A branching program reads the bits of a short secret key, encrypted as selector matrices. The sender can recompute the final opening from the openings of these selectors. Given the basis bit and a public cache, the resulting local decoder works independently of the program and address lengths (\lemref{lem:compact}). We do not use this last property in the $\QMA$ protocol.

\paragraph{How can we decode with a key we are replacing?}
Run four encrypted computations arranged in two rows of two, using the same qubit $\alpha$. Change one computation at a time and use the others to answer queries. There is a catch. Two decoders that agree on every honest reply can disagree on a single string chosen by the adversary. This would invalidate the switch.

In mode one, uniqueness of the recovered Fourier label lets us use a single valid encoding in each row. In mode zero we must ensure that both hidden projections round to the same bit. We include a classical consistency check whose challenge is computed by a correlation-intractable hash derived from~\cite{PS19}. In the hybrid in which we switch decoders, a passing reply on which the rows disagree would force the hash to equal an excluded value. This holds for \emph{every} reply. Thus, at the switch, the two decoders compute exactly the same Boolean function on the allowed inputs and induce identical unitaries, even on entangled inputs (\lemref{lem:live}).

\paragraph{What about queries at the target itself?}
The restriction to addresses where the programs agree applies only to our intermediate primitive. The adversary in the final protocol can query \emph{every} statement, including the one on which it eventually succeeds.

Fix a NO instance $x^*$. First replace the programs computing $H$ by equivalent programs that store a punctured key and the value $H(x^*)$ separately. Now replace that value by a uniform tape. To bound the success probability $s$ in the resulting experiment with feedback at $x^*$ disabled, we use the static comparison. We can vary the individual basis bits at $x^*$ while decoding arbitrary replies everywhere else, since all programs agree off $x^*$. This gives one pseudo-state for the comparison of all target questions (\lemref{lem:blanked}).

Restoring the decision at $x^*$ can affect a query only through its amplitude on accepting proofs of $x^*$. Measuring the query registers immediately before a call in the disabled experiment gives a candidate proof. Its probability of success bounds the squared norm of this component. Applying the same argument separately to every query and the final output, a quantum hybrid argument~\cite{BBBV97,Unr15,AHU19} bounds the restored probability by $(2Q+1)^2s$. Each application may use a different pseudo-state. Finally, we account for the two initial replacements and sum over at most $2^n$ targets (Proposition~\ref{prop:restore}). The actual verifier never changes its key.

\FloatBarrier

\section{Preliminaries}\label{sec:prelims}

\subsection{Notation and conventions}\label{sec:notation}

The security parameter is $\lambda$. Logarithms are to base two unless written $\ln$. A function is \emph{negligible} if it is eventually below every inverse polynomial. For an integer $k\ge 1$ we write $[k]=\{1,\dots,k\}$, and for a positive integer $S$ we write $[S]_0=\{0,\dots,S-1\}$. For a bit string $v$, $\abs{v}$ denotes its Hamming weight as an integer, and $u\cdot v$ denotes the inner product over $\F_2$; $u\odot v$ is the entrywise product. Membership is always written with the set on the right.

\paragraph{Residues.} For an integer modulus $q$ we identify $\Z_q$ with $\{0,\dots,q-1\}$ and write $\qabs{t}=\min_{j\in\Z}\abs{t-jq}$ for the circular magnitude of $t\in\Z_q$; for vectors and matrices $\norm{\cdot}_\infty$ is the maximum circular magnitude of an entry. For even $q$, $\rnd\colon\Z_q\to\{0,1\}$ returns the bit $\beta$ whose centre $\beta q/2$ is nearer in circular distance, with ties resolved towards $0$.

\paragraph{Distributions.} For finitely supported nonnegative measures (subdistributions) $P,Q$ on the same set, $\norm{P-Q}_1=\sum_y\abs{P(y)-Q(y)}$, and $\TV(P,Q)=\frac12\norm{P-Q}_1$ when both are probability distributions. The trace distance between density operators is $\frac12\norm{\rho-\sigma}_1$. For unit vectors $\psi,\phi$,
\begin{equation}\label{eq:pure-td}
\tfrac12\bigl\|\proj{\psi}-\proj{\phi}\bigr\|_1=\sqrt{1-\abs{\braket{\psi}{\phi}}^2}\le\norm{\psi-\phi},
\end{equation}
as one sees by diagonalising the difference in the span of the two vectors (its eigenvalues are $\pm\sqrt{1-\abs{\braket{\psi}{\phi}}^2}$) and using $1-\abs{\braket{\psi}{\phi}}^2\le 2(1-\abs{\braket{\psi}{\phi}})\le 2-2\,\mathrm{Re}\braket{\psi}{\phi}=\norm{\psi-\phi}^2$.

\paragraph{Public headers.} Every scheme is parametrised by a public header $\mathbf{B}$ that fixes the language or universal verifier, circuit descriptions, the padded input length $n$ and all resource bounds. These quantities are polynomially bounded in $\lambda$. Encodings are unambiguous and padded; an exterior string with invalid syntax is rejected. Where a theorem is stated for sufficiently large parameters, the threshold depends only on the constants $\delta$ and $d_{\mathrm{LWE}}$ of \cref{ass:lwe} and on the fixed polynomials of the construction and of the header family; it never depends on the adversary. A \emph{circuit size} is an upper bound in the indicated gate model, so a reduction of smaller size may always be padded.

\begin{definition}[Algorithms, games and adversary classes]\label[definition]{def:adversaries}
PPT and QPT denote uniform classical randomised and uniform quantum polynomial-time algorithms; the public size parameters are supplied to all algorithms. A \emph{game at budgets $(T,Q)$} quantifies over nonuniform quantum circuits with at most $T$ gates and hardwired bits in total, where the count includes the number of qubits of an auxiliary quantum advice state that is independent of the fresh coins of the game, and with at most $Q$ calls to the indicated oracles. Local computation may be adaptive, and the cost of implementing an oracle is charged to the reduction that implements it.
\begin{itemize}
\item A \emph{coherent call} to a deterministic function $f$ with one-bit output applies $\ket{z,b}\mapsto\ket{z,b\oplus f(z)}$, extended by linearity, possibly with an enable wire (a controlled call). It gives no access to the implementation of $f$ or to its key.
\item A reduction may receive independently supplied tensor copies of the initial advice of an adversary, provided their total size is charged; it never copies a live unknown state.
\end{itemize}
\end{definition}

\subsection{Quantum computation}\label{sec:quantum}

\paragraph{Gate set.} We work with classical Boolean computation and the native quantum gate set
\[
\Had,\qquad T=\diag(1,e^{i\pi/4}),\qquad X,\qquad \CNOT,\qquad \text{Toffoli},
\]
together with ancillas initialised to $\ket 0$ and measurement in the computational basis. Inverses are available since $T^{-1}=T^7$; moreover $S=T^2$, $Z=T^4$, $\CZ=(I\otimes \Had)\CNOT(I\otimes\Had)$ and $\CCZ=(I\otimes I\otimes \Had)\,\mathrm{Toffoli}\,(I\otimes I\otimes\Had)$. (The letter $T$ also denotes size budgets; the meaning is always clear from context.) Clean reversible evaluation of a Boolean circuit with $s$ gates on $u$ inputs uses $O(s+u)$ reversible gates and wires: compute every AND into a fresh zero wire with a Toffoli, implement XOR and negation by CNOT and $X$, copy the result, and reverse the computation. A register of measured bits may control later gates, and a bounded-arity classically controlled gate can be applied coherently by including its control in the unitary.

\paragraph{Paulis and Cliffords.} A Hermitian Pauli operator on $m$ qubits is $P=\zeta X^{s_X}Z^{s_Z}$ with $s=(s_X,s_Z)\in\F_2^{2m}$ and $\zeta\in\{\pm1,\pm i\}$ such that $P$ is Hermitian, i.e.\ $\zeta^2=(-1)^{s_X\cdot s_Z}$. We call $s$ the \emph{label} of $P$. Two Paulis with labels $s,s'$ commute iff $s_X\cdot s'_Z+s'_X\cdot s_Z=0$; this symplectic form is nondegenerate. A list of Paulis is \emph{independent} if its labels are linearly independent. A Clifford unitary conjugates Paulis to Paulis.

\paragraph{Uniform gate synthesis.} We give a self-contained synthesis lemma with explicit precision, using the linear-combination-of-unitaries method together with oblivious amplitude amplification in the form of \cite[Eq.~(13)]{BCCKS15}; the Solovay--Kitaev theorem \cite{KSV02} would also suffice, but the following version makes the uniformity and the dependence on the precision of the entries explicit.

\begin{lemma}[Uniform approximation on clean inputs]\label[lemma]{lem:synthesis}
Fix a constant $a$. Let $U$ be a unitary on at most $a$ qubits whose entries can be computed to additive error $2^{-b}$ in time polynomial in $b$ and its description length. For every $0<\eps<1$ a deterministic classical algorithm constructs a native unitary $V$ acting on the $a$ target qubits and on extra wires such that, for the isometry $\iota\ket\psi=\ket{0\cdots0}\ket\psi$ adjoining the extra wires in state zero,
\[
\opnorm{V\iota-\iota U}\le\eps.
\]
The algorithm runs in time polynomial in the description length and $\lceil\log(1/\eps)\rceil$, and the numbers of gates and extra wires are $O_a(1+\log(1/\eps))$. The approximation includes the global phase and holds on arbitrary entangled inputs.
\end{lemma}

\begin{proof}
Pad $U$ with identities to exactly $a$ qubits. The $4^a$ real monomials $P=X^{s}Z^{t}$ are unitary and orthogonal under $\langle P,P'\rangle=2^{-a}\Tr(P^\dagger P')$, so $U=\sum_P u_P P$ with $u_P=2^{-a}\Tr(P^\dagger U)$ and $\abs{u_P}\le1$ by Cauchy--Schwarz.

\emph{A linear combination with total weight one.} Fix the least integer $j\ge0$ with $2\cdot4^a z\le1/2$, where $\theta=\pi/(2\cdot3^{j})$ and $z=\sin\theta$. Put weights $\max(\pm\mathrm{Re}(zu_P),0)$ on the unitaries $\pm P$ and $\max(\pm\mathrm{Im}(zu_P),0)$ on $\pm iP$; their total is at most $2\cdot 4^a z\le 1/2$. Add equal weights on $I$ and $-I$ so that the total weight is one. The resulting list of $K_a=4\cdot4^a+2$ signed monomials $W_1,\dots,W_{K_a}$ with weights $w_k\ge0$, $\sum_k w_k=1$, satisfies $\sum_k w_kW_k=zU$. The scalar $z$ can be computed to $b$ bits in polynomial time (by a convergent arctangent series for $\pi$ and the Taylor series of $\sin$), and so can the weights.

\emph{Dyadic weights.} Compute the cumulative sums $w_1+\dots+w_k$ to error $2^{-b}$, round them to the grid $2^{-b}\Z$, clip to $[0,1]$, take running maxima and set the last one to $1$. Each endpoint then has error at most $2^{1-b}$, so the resulting dyadic weights $\tilde w_k$ (consecutive differences, all in $2^{-b}\Z$, summing to one) satisfy $\abs{\tilde w_k-w_k}\le2^{2-b}$.

\emph{The block encoding.} Use $b$ address qubits. Let $V_0$ apply $\Had^{\otimes b}$ to the address, then for every address value $\kappa\in[2^b]_0$ the monomial $W_{k(\kappa)}$, where $k(\kappa)$ is the index of the dyadic interval containing $\kappa 2^{-b}$, and then $\Had^{\otimes b}$ again. The selection is implemented by computing, for each $k$, a flag for ``$\kappa$ lies in interval $k$'' (a comparison of $\kappa$ with two fixed endpoints, $O(b)$ reversible gates using a stored borrow per bit), applying the controlled monomial (CNOTs and CZs from the flag) and the phase $\pm1,\pm i$ by $T^0,T^4,T^2,T^6$ on the flag, and uncomputing the flag. Write $\Pi_0=\iota\iota^\dagger$ for the projector onto the zero address (all scratch is restored exactly and suppressed). The zero-to-zero block $B_0=\iota^\dagger V_0\iota$ equals $2^{-b}\sum_\kappa W_{k(\kappa)}=\sum_k\tilde w_kW_k$, hence
\[
\opnorm{B_0-zU}\le\sum_k\abs{\tilde w_k-w_k}\le C_a2^{-b},\qquad C_a=4(4\cdot4^a+2).
\]

\emph{Oblivious amplitude amplification.} Let $R_0=I-2\Pi_0$, implemented by $X$ gates on the address, a multiply-controlled $Z$ (a Toffoli ladder with restored ancillas) and $X$ gates again; a global sign $-I$ is implemented by $XZXZ$ on one wire. Define $V_{i+1}=-V_iR_0V_i^\dagger R_0V_i$ and $B_i=\iota^\dagger V_i\iota$. Expanding the product and using $V_i^\dagger V_i=I$, $\iota^\dagger\Pi_0=\iota^\dagger$ and $\Pi_0\iota=\iota$,
\[
B_{i+1}=-B_i+2B_i+2B_i-4B_iB_i^\dagger B_i=3B_i-4B_iB_i^\dagger B_i .
\]
The map $f(B)=3B-4BB^\dagger B$ sends $\sin(t)U$ to $\sin(3t)U$, so $j$ iterations starting from $zU=\sin(\theta)U$ give exactly $\sin(\pi/2)U=U$. All $B_i$ and all ideal iterates are contractions, and on contractions $\opnorm{BB^\dagger B-B'B'^\dagger B'}\le3\opnorm{B-B'}$ (change the three factors one at a time), so $f$ is $15$-Lipschitz there. Hence $\opnorm{B_j-U}\le15^jC_a2^{-b}$.

\emph{Conclusion.} Take $b=\lceil\log(2\cdot15^jC_a/\eps^2)\rceil$ and $V=V_j$. For every unit vector $\psi$ (possibly entangled with a reference, on which everything acts as the identity),
{\ifllncs\small\fi
\[
\norm{V\iota\psi-\iota U\psi}^2=2-2\,\mathrm{Re}\langle\psi|U^\dagger B_j|\psi\rangle=2\,\mathrm{Re}\langle\psi|U^\dagger(U-B_j)|\psi\rangle\le 2\opnorm{B_j-U}\le\eps^2 .
\]}
The circuit $V_j$ consists of $3^j$ copies of $V_0^{\pm1}$ and $3^j-1$ reflections, each with $O_a(b)$ gates and wires; since $j$ depends only on $a$, all stated costs follow.
\end{proof}

\begin{corollary}[Composing the precision budget]\label[corollary]{cor:precision}
Consider a quantum algorithm in which at most $G_*$ gate locations on any branch are replaced by the circuits of \cref{lem:synthesis}, each with accuracy $\eps/\max(1,G_*)$ and fresh scratch wires. Then the law of every classical output changes by at most $\eps$ in total variation.
\end{corollary}

\begin{proof}
Purify the algorithm by keeping orthogonal records instead of measuring (or condition on each classical branch and average). Replace the gate locations one at a time. By \cref{lem:synthesis}, one replacement changes the global pure state by at most $\eps/\max(1,G_*)$ in Euclidean norm, hence by \eqref{eq:pure-td} it changes the probability of any later event, which pulls back to an effect between $0$ and $I$, by at most that amount. The triangle inequality over at most $G_*$ replacements on each branch gives the claim.
\end{proof}

\paragraph{The quantum Fourier transform.} For $q=2^\ell$, the Fourier transform $\ket{x}\mapsto q^{-1/2}\sum_y e^{2\pi i xy/q}\ket y$ factors, in reversed output-wire order, into the single-qubit states $(\ket0+e^{2\pi ix/2^{j}}\ket1)/\sqrt2$ for $j=1,\dots,\ell$. Processing the input bits from the most to the least significant, a Hadamard supplies the sign of the current bit and controlled phases $\diag(1,e^{2\pi i/2^{j-b}})$ from each lower bit $b$ supply the remaining angles; a final reversal of the wire order completes the transform. This uses $O(\ell^2)$ bounded-arity gates whose entries are computable to any precision by elementary series, so \cref{lem:synthesis,cor:precision} give a uniform polynomial-time native implementation of Fourier measurements to any inverse-exponential accuracy.

\subsection{Concentration and hashing}\label{sec:concentration}

\begin{lemma}[Hoeffding's inequality \cite{Hoe63}]\label[lemma]{lem:hoeffding}
Let $Z_1,\dots,Z_k$ be independent random variables with values in $[0,1]$ and let $\bar Z=\frac1k\sum_iZ_i$. For every $\alpha>0$,
\[
\Pr\bigl[\bar Z\ge\E\bar Z+\alpha\bigr]\le e^{-2k\alpha^2}\qquad\text{and}\qquad\Pr\bigl[\bar Z\le\E\bar Z-\alpha\bigr]\le e^{-2k\alpha^2}.
\]
\end{lemma}

\begin{proof}
For one variable put $h(u)=\ln\E e^{u(Z_i-\E Z_i)}$. Then $h(0)=h'(0)=0$ and $h''(u)$ is the variance of $Z_i$ under the exponentially tilted law, which is at most $1/4$ for a variable with values in $[0,1]$. Hence $h(u)\le u^2/8$. Multiplying over the independent variables and applying Markov's inequality to $e^{\pm u k(\bar Z-\E\bar Z)}$ with $u=4\alpha$ gives both bounds.
\end{proof}

\begin{lemma}[Leftover hash lemma \cite{HILL99}, with side information]\label[lemma]{lem:lhl}
Let $\mathcal H$ be a family of functions $\{0,1\}^r\to\{0,1\}^t$ such that for a uniform $h\in\mathcal H$ and any two distinct inputs, $\Pr[h(u)=h(u')]=2^{-t}$ (e.g.\ uniform binary affine maps). Let $(U,Z)$ be jointly distributed and independent of $h$, and let $c=\E_{Z}\bigl[\sum_u\Pr[U=u\mid Z]^2\bigr]$ be the average conditional collision probability. Then
\[
\TV\bigl((h,Z,h(U)),(h,Z,V)\bigr)\le\tfrac12\sqrt{2^tc},
\]
where $V$ is uniform on $\{0,1\}^t$ and independent of everything else.
\end{lemma}

\begin{proof}
Condition on $Z=z$ and on $h$, and let $p_{h,z}$ be the law of $h(U)$. With $U,U'$ independent copies given $z$ and $c_z$ their collision probability, $\E_h\sum_y(p_{h,z}(y)-2^{-t})^2=\E_h\Pr[h(U)=h(U')\mid z]-2^{-t}\le c_z$, because distinct inputs collide with probability exactly $2^{-t}$. By Cauchy--Schwarz over the $2^t$ outputs, $\E_h\TV(p_{h,z},V)\le\frac12\sqrt{2^t\E_h\sum_y(p_{h,z}(y)-2^{-t})^2}\le\frac12\sqrt{2^tc_z}$, and concavity of the square root gives the claim after averaging over $z$.
\end{proof}

\subsection{Learning with errors and a finite error sampler}\label{sec:lwe}

For a real $s>0$ let $D_s$ denote the discrete Gaussian on $\Z$ with mass proportional to $\exp(-\pi j^2/s^2)$ at $j$.

\begin{assumption}[Quantitative decision LWE]\label[assumption]{ass:lwe}
There are constants $0<\delta<1$ and $d_{\mathrm{LWE}}$ such that for every power of two $d\ge d_{\mathrm{LWE}}$, with
\[
q=d^{32},\qquad \ell=\log q=32\log d,\qquad M=d\ell+4d+1,
\]
the following holds. For independent uniform $A\in\Z_q^{M\times d}$, $s\in\Z_q^d$, $u\in\Z_q^M$ and $e\in\Z^M$ with independent coordinates distributed according to $D_d$, every quantum circuit of size at most $2^{d^\delta}$ (in the sense of \cref{def:adversaries}) distinguishes $(A,As+e\bmod q)$ from $(A,u)$ with advantage at most $2^{-d^\delta}$.
\end{assumption}

Thus an LWE instance has dimension $d$, $M$ samples, modulus $q=d^{32}$ and discrete Gaussian errors of width parameter $d$, so the ratio of the width parameter to the modulus is $d^{-31}$ (the standard deviation is asymptotic to $d/\sqrt{2\pi}$). Since $q$ is a power of two, residues have canonical $\ell$-bit representations. Worst-case to average-case reductions relate LWE with polynomial modulus and inverse-polynomial noise rate to standard lattice problems, by a quantum reduction \cite{Reg05} and by a classical one \cite{BLPRS13}; we use none of them and assume the subexponential quantitative statement directly. Throughout we put
\[
d_0=\max\{d_{\mathrm{LWE}},2^{17}\};
\]
every LWE dimension below is a power of two $d\ge d_0$, so that \cref{ass:lwe} applies and the numerical conditions of \cref{lem:numerics} hold. Different uses may take different dimensions, always with independent coins.

\begin{remark}[Parameter scaling]\label[remark]{rem:scaling}
Suppose a reduction must reach advantage $2^{-D_*}$ against size $T_*$, and let $\mathsf{b}$ bound $D_*+\log(T_*+2)+\lambda$ plus all public lengths fixed before the keys in question are generated. Fix an integer $a>1/\delta$ and let $d$ be the least power of two with $d\ge\max\{d_0,(\mathsf b+10)^a\}$. Then $d\le2\max\{d_0,(\mathsf b+10)^a\}$ and $d^\delta\ge(\mathsf b+10)^{a\delta}$ with $a\delta>1$, so for any fixed constant $c'$, $d^\delta\ge c'(\mathsf b+\log d)$ as soon as $\mathsf b$ exceeds a threshold depending only on $c'$, $\delta$, $a$ and $d_0$. This absorbs any fixed polynomial simulation overhead in $(\mathsf b,d)$ and any polynomial number of hybrid steps. Hardwired addresses, masks, controllers and tests count towards size, and multipliers that arise from summing over events are included in $D_*$.
\end{remark}

\paragraph{A finite error sampler.} Honest algorithms sample errors from a bounded dyadic approximation of $D_d$. Let $F_j$ be the cumulative distribution function of $D_d$ conditioned on $[-d^2,d^2]\cap\Z$. Compute each $F_j$ to error $2^{-3d-2}$, round down to the grid $2^{-(3d+2)}\Z$, clip to $[0,1]$, take running maxima from $j=-d^2$ upwards and set the last threshold to one. The sampler $e\colon\{0,1\}^{3d+2}\to[-d^2,d^2]\cap\Z$ reads its input as a multiple $\kappa$ of $2^{-(3d+2)}$ in $[0,1)$ and returns the least $j$ whose threshold exceeds $\kappa$.

\begin{lemma}[Finite sampler]\label[lemma]{lem:sampler}
The sampler $e$ is computable in time polynomial in $d$. For a uniform input, $e$ is within total variation $\nu_1=(2d^2+1)2^{1-3d}+2e^{-\pi d^2}/(1-e^{-2\pi})$ of $D_d$, and a column of $M$ independent samples is within
\begin{equation}\label{eq:nu}
\nu=M\Bigl((2d^2+1)2^{1-3d}+\frac{2e^{-\pi d^2}}{1-e^{-2\pi}}\Bigr)=2^{-\Omega(d)}
\end{equation}
of $D_d^M$.
\end{lemma}

\begin{proof}
\emph{Tails.} The normaliser of $D_d$ is at least one, and for $j=d^2+t$ with $t\ge1$ we have $\pi j^2/d^2\ge\pi d^2+2\pi t$. Hence the mass of $D_d$ outside $[-d^2,d^2]$ is at most $2e^{-\pi d^2}\sum_{t\ge1}e^{-2\pi t}\le2e^{-\pi d^2}/(1-e^{-2\pi})$, and conditioning on the interval changes the law by exactly this mass in total variation.
\emph{Thresholds.} Each computed threshold is within $2^{-3d-1}\le2^{-3d}$ of the true $F_j$ before the running maximum; since the true $F_j$ are nondecreasing, taking running maxima, clipping and fixing the last threshold to $F_{d^2}=1$ preserve this accuracy. Each of the $2d^2+1$ point masses is a difference of two thresholds and so changes by at most $2^{1-3d}$; summing the absolute changes bounds the total variation (with room to spare).
\emph{Columns.} Total variation is subadditive over independent coordinates.
\emph{Time.} The arguments $\pi j^2/d^2$ are at most $\pi d^2$; computing $\pi$ to $O(d^2+d)$ bits (e.g.\ by Machin's formula) and each exponential by its Taylor series with $O(d^2+d)$ terms and remainder at most $x^{k+1}/(k+1)!$ gives every weight to absolute error $2^{-5d}$. With $2d^2+1$ terms and a normaliser at least one, the normalised cumulative sums then have error at most $2(2d^2+1)^22^{-5d}<2^{-3d-2}$ for $d\ge16$, in particular for $d\ge d_0$.
\end{proof}

\subsection{Stabilizer-positive functionals}\label{sec:pseudostates}

For a commuting list $C=(C_1,\dots,C_k)$ of Hermitian Paulis on $m$ qubits and signs $v\in\{\pm1\}^k$, the \emph{joint outcome projector} is
\[
\Pi_{C,v}=\prod_{i=1}^k\frac{I+v_iC_i}{2}.
\]
It is an orthogonal projector, possibly zero; the empty list gives $I$.

\begin{lemma}[Rank of joint outcomes]\label[lemma]{lem:rank}
If $C$ is independent, then $\rank\Pi_{C,v}=2^{m-k}$ for every $v$. In general a nonzero $\Pi_{C,v}$ equals $\Pi_{C',v'}$ for any maximal independent sublist $C'$ with the corresponding signs $v'$, and it is a sum of rank-one projectors onto pure stabilizer states.
\end{lemma}

\begin{proof}
For independent $C$, the product expands to $2^{-k}\sum_{S\subseteq[k]}(\prod_{i\in S}v_i)\prod_{i\in S}C_i$, and $\prod_{i\in S}C_i$ is a nonidentity Pauli (up to a scalar) for $S\ne\emptyset$ by independence, hence traceless. So $\rank\Pi_{C,v}=\Tr\Pi_{C,v}=2^{m-k}$. A dependent element of $C$ is $\pm$ a product of elements of $C'$; on the range of $\Pi_{C',v'}$ it has a definite eigenvalue, so the corresponding factor either acts as the identity there or annihilates. Finally, since the symplectic form is nondegenerate, an isotropic subspace of dimension $j<m$ is contained in its symplectic complement, which has dimension $2m-j>j$, so it can be extended by a further independent commuting Pauli; extending $C'$ to $m$ independent commuting constraints and summing over the signs of the additional constraints writes $\Pi_{C',v'}$ as a sum of rank-one stabilizer projectors.
\end{proof}

\begin{definition}[Pseudo-states]\label[definition]{def:pseudostate}
Let $\Lam_m$ be the set of Hermitian operators $W$ on $m$ qubits with $\Tr W=1$ and $\Tr(W\Pi_{C,v})\ge0$ for every commuting list $C$ and every $v$. Elements of $\Lam_m$ are called \emph{pseudo-states}, and $\Lam_m^+=\{cW:c\ge0,\ W\in\Lam_m\}$.
\end{definition}

By \cref{lem:rank}, $W\in\Lam_m$ iff $W$ has unit trace and is nonnegative on every pure stabilizer state; thus $\Lam_m$ is exactly the polytope of stabilizer-positive functionals of Zurel, Okay and Raussendorf \cite[Eq.~(1)]{ZOR20}. A pseudo-state can have negative eigenvalues: $W=(I+X+Z)/2$ has eigenvalues $(1\pm\sqrt2)/2$, yet its values on the six single-qubit stabilizer states are $1,0,1,0,\frac12,\frac12$.

\begin{lemma}[Trace-zero functionals vanish]\label[lemma]{lem:trace-zero}
If $W$ is Hermitian, $\Tr W=0$ and $\Tr(W\Pi_{C,v})\ge0$ for all $C,v$, then $W=0$.
\end{lemma}

\begin{proof}
For every Pauli $P$ the two values $\Tr(W(I\pm P)/2)$ are nonnegative and sum to $\Tr W=0$, so both vanish and $\Tr(WP)=0$. All Pauli coefficients of $W$ vanish.
\end{proof}

We use the closure of $\Lam$ under stabilizer operations, which underlies the hidden-variable model of \cite{ZOR20} (closure under Pauli measurements is \cite[Lemma~1]{ZOR20}); we include a proof of the form we need.

\begin{lemma}[Closure under stabilizer experiments]\label[lemma]{lem:closure}
Let $W\in\Lam_m$ be the input to an adaptive experiment that uses Clifford gates, ancillas in pure stabilizer states, Pauli measurements, discarding of registers, independent classical randomness and classical control. Then:
\begin{enumerate}
\item every unnormalised residual operator (the image of $W$ along a branch) belongs to the corresponding $\Lam^+$;
\item the branch probabilities are nonnegative and sum to one;
\item conditioning on an outcome of positive probability leaves a normalised element of $\Lam$ on the remaining registers;
\item every score with values in $[-1,1]$ has expectation in $[-1,1]$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first show three facts about a nonzero joint projector $B=\Pi_{G,+}$ written with independent signed generators $G=(G_1,\dots,G_k)$, all with sign $+1$ (signs are absorbed into the generators).

\emph{(a) Sandwiching.} Let $D=(I+H)/2$ for a Hermitian Pauli $H$. If every $G_i$ commutes with $H$, then $D$ commutes with $B$ and $DBD=DB$ is the joint projector of the list $(G,H)$, possibly zero. Otherwise pick $G_1$ anticommuting with $H$ and replace every other anticommuting $G_i$ by $G_iG_1$; this is Hermitian, commutes with $H$, and has eigenvalue $+1$ on the range of $B$, so $B$ is unchanged. Now $B=\frac{I+G_1}2B'$ with $B'$ commuting with $D$ and with $G_1$, and since $DG_1D=0$,
\[
DBD=\tfrac12\bigl(DB'D+DG_1B'D\bigr)=\tfrac12\bigl(DB'+DG_1DB'\bigr)=\tfrac12DB',
\]
which is one half of a joint projector.

\emph{(b) Partial trace.} If $B$ acts on registers $1\otimes2$, write $B=\abs{\mathcal S}^{-1}\sum_{g\in\mathcal S}g$ over the signed abelian group $\mathcal S$ generated by $G$, which does not contain $-I$. Only elements of the form $g_1\otimes I$ survive the partial trace over register $2$; their restrictions form a subgroup $\mathcal S_1$ not containing $-I$, so $\Tr_2B=2^{m_2}\abs{\mathcal S_1}\abs{\mathcal S}^{-1}\,\Pi_{\mathcal S_1}$ is a nonnegative multiple of the joint projector $\Pi_{\mathcal S_1}=\abs{\mathcal S_1}^{-1}\sum_{g_1\in\mathcal S_1}g_1$, where $m_2$ is the number of qubits of register $2$.

\emph{(c) Ancillas.} If $A$ is the projector onto a pure stabilizer state of an ancilla register, it is a product of commuting projectors $(I+H_i)/2$. Applying (a) successively shows that $(I\otimes A)B(I\otimes A)$ is a nonnegative multiple of a joint projector, and (b) shows that its partial trace over the ancilla is one as well.

Now let $W\in\Lam^+$. Clifford conjugation permutes joint projectors, so $UWU^\dagger\in\Lam^+$. For a Pauli measurement outcome $D$, $\Tr(DWD\,B)=\Tr(W\,DBD)\ge0$ by (a). For a partial trace, $\Tr((\Tr_2W)B)=\Tr(W(B\otimes I))\ge0$. For an ancilla, $\Tr((W\otimes A)B)=\Tr(W\Tr_{\mathrm{anc}}((I\otimes A)B(I\otimes A)))\ge0$ by (c). Mixtures are handled by linearity. Induction along the tree of the experiment proves item 1. A branch probability is the trace of the residual, i.e.\ its value on $I=\Pi_{\emptyset}$, hence nonnegative; the outcome traces of each measurement step sum to the trace before it, so the probabilities sum to one. A residual of probability zero has trace zero and vanishes by \cref{lem:trace-zero}, and dividing a residual of positive probability by its trace gives item 3. Item 4 follows since the branch probabilities form a genuine probability distribution.
\end{proof}

\subsection{Cryptographic primitives}\label{sec:primitives}

\begin{definition}[Generators, one-way functions and puncturable functions]\label[definition]{def:prg-owf-pprf}
\leavevmode
\begin{enumerate}
\item A deterministic classical polynomial-time map $G\colon\{0,1\}^u\to\{0,1\}^{u+g}$ with $g>0$ is a \emph{generator with error $\gamma$ at size $T$} if every size-$T$ test distinguishes $G(U_u)$ from $U_{u+g}$ with advantage at most $\gamma$, where $U_j$ is uniform on $\{0,1\}^j$.
\item A deterministic classical polynomial-time family $(f_u)_u$ is \emph{one-way with inversion bound $\beta(T)$} if $\Pr_{z\leftarrow U_u}[f_u(\mathcal I(1^u,f_u(z)))=f_u(z)]\le\beta(T)$ for every size-$T$ inverter $\mathcal I$. It is \emph{subexponentially secure} if for a constant $\rho>0$ this holds at $T=2^{u^\rho}$ with $\beta(T)\le2^{-u^\rho}$ for all large $u$.
\item A keyed function $F_{\tk}\colon\{0,1\}^a\to\{0,1\}^b$ with classical polynomial-time key generation is \emph{puncturable with error $\epstree$ at size $T$} \cite{SW14} if a classical polynomial-time algorithm $\Punct(\tk,z)$ returns a string $\tk\{z\}$ from which a deterministic evaluator computes $F_{\tk}(x)$ exactly for every $x\ne z$ and every key, and for every fixed $z$ the distributions $(\tk\{z\},F_{\tk}(z))$ and $(\tk\{z\},U_b)$ are $\epstree$-indistinguishable at size $T$. This is a fixed-address game: there is no adaptive target and no evaluation oracle.
\end{enumerate}
\end{definition}

\subsection{QMA}\label{sec:qma-def}

\begin{definition}[QMA promise problems]\label[definition]{def:qma}
A promise problem $(\Lyes,\Lno)$ is in QMA if there are polynomials and a uniform family of quantum circuits such that on input $x\in\{0,1\}^n$, adjoining initialised ancillas, applying the circuit and measuring its acceptance qubit induces an effect $0\le V_x\le I$ on the witness register with $\norm{V_x}\ge2/3$ for $x\in\Lyes$ and $\norm{V_x}\le1/3$ for $x\in\Lno$. A state $\rho$ with $\Tr(V_x\rho)\ge2/3$ is a \emph{valid witness}. Strings outside $\Lyes\cup\Lno$ carry no requirement.
\end{definition}

\section{Private Non-Interactive Verification}\label{sec:model}

The classical verifier generates its own keys once, before seeing any statements. The model requires neither a third party nor a random oracle. We impose no zero-knowledge requirement.

\begin{definition}[Syntax]\label[definition]{def:syntax}
Fix a public header $\mathbf B$. A private non-interactive verification scheme consists of three algorithms
\[
(\pk,\vk)\leftarrow\KeyGen(1^\lambda,\mathbf B),\qquad \pi\leftarrow\Prove(\pk,x,\rho_{\mathrm{in}}),\qquad a=\Read(\vk,x,\pi).
\]
The verifier runs the classical PPT algorithm $\KeyGen$ independently of the statement. It publishes the public key $\pk$, which includes the header, and keeps the secret verification key $\vk$, which may include a copy of $\pk$. The QPT prover uses fresh workspace and no oracle; its input $\rho_{\mathrm{in}}$ is the specified supply of witnesses. The only message is the classical proof $\pi$. $\Read$ is deterministic classical polynomial time, has neither mutable state nor online coins, and returns one bit $a$. All lengths and honest costs are polynomial in $\lambda$ and the public bounds. Adversarial submissions may be computed jointly with a retained quantum register, to which the verifier has no access.
\end{definition}

\begin{definition}[Adaptive decision game]\label[definition]{def:decision-game}
Let $V_x$ be the witness acceptance effect of a fixed uniform QMA verifier (\cref{def:qma}), and write $D_{\vk}(x,\pi)=\Read(\vk,x,\pi)$.
\begin{itemize}
\item The \emph{completeness error} at a supported key pair is the supremum, over $x\in\Lyes$ and states $\rho$ with $\Tr(V_x\rho)\ge2/3$, of the probability that $\Read$ rejects the honest proof computed from $\rho^{\otimes b_*}$, for a declared polynomial $b_*$. The statement may be chosen after seeing $\pk$.
\item In the \emph{soundness game} the verifier samples $(\pk,\vk)\leftarrow\KeyGen(1^\lambda,\mathbf B)$ once. The adversary receives $\pk$ and may apply, at most $Q$ times and possibly in controlled form, the unitary
\[
\ket{x,\pi,z}\longmapsto\ket{x,\pi,z\oplus D_{\vk}(x,\pi)}.
\]
Its final classical output is a pair $(X,\Pi)$, which may have been queried. At size $T$ the \emph{soundness error} is the supremum over such adversaries of $\Pr[X\in\Lno\wedge D_{\vk}(X,\Pi)=1]$, including the randomness of key generation and all measurements.
\end{itemize}
A scheme is \emph{secure} if both errors are bounded as claimed. A per-key statement ranges over the support of $\KeyGen(1^\lambda,\mathbf B)$ for every legal header $\mathbf B$, and no honest probability is conditioned on a favourable decision.
\end{definition}

Coherent access gives the adversary the action of a unitary without disclosing a circuit description that contains the secret key. An adversary can simulate a classical query by measuring its query register before the call, so the soundness game also covers classical access.

\section{A Puncturable Function from LWE}\label{sec:tree}

We build a length-extending generator with a fixed-length random tape from \cref{ass:lwe} and use it in the tree construction of Goldreich, Goldwasser and Micali \cite{GGM86}, which is puncturable in the sense of \cref{def:prg-owf-pprf} \cite{SW14,BW13,KPTZ13,BGI14}. We work out the loss explicitly because the applications need a fixed polynomial overhead and an exponentially small error.

\begin{construction}[Seed expansion]\label[construction]{con:prg}
Fix a dimension $d$ with the parameters $q,\ell,M$ of \cref{ass:lwe}. Let $e\colon\{0,1\}^{r}\to[-d^2,d^2]^M$ apply the finite sampler of \cref{lem:sampler} to $M$ consecutive blocks of $3d+2$ bits, so $r=M(3d+2)$. Put
\[
b_0=\lceil\log(2d^2+1)\rceil,\qquad t=r-Mb_0-4d .
\]
A seed consists of a uniform $A\in\Z_q^{M\times d}$, a uniform $s\in\Z_q^d$, a uniform tape $U\in\{0,1\}^r$ and a uniform binary affine map $L\colon\{0,1\}^r\to\{0,1\}^t$ (a $t\times r$ matrix and a translation vector). Define
\[
G(A,s,U,L)=\bigl(A,\ L,\ As+e(U),\ L(U)\bigr),
\]
with the canonical binary encodings. The seed has $u_0=Md\ell+d\ell+r+t(r+1)$ bits, and the output exceeds it by the \emph{gain} $g=(M-d)\ell-Mb_0-4d$, which is positive (as is $t$) for $d\ge d_0$ by \cref{lem:numerics}, since $\ell=32\log d$ while $b_0\le2\log d+2$.
\end{construction}

\begin{construction}[Expansion and the tree]\label[construction]{con:tree}
To \emph{expand} a seed to $L'$ bits, iterate $G$: use the first $u_0$ output bits as the next seed and append the remaining $g$ bits to the output, until $L'$ bits are available, then truncate. For an address length $a$ and output length $b$ let
\[
I=1+\bigl\lceil(2u_0+b)/g\bigr\rceil ,
\]
which bounds the number of calls to $G$ needed to expand a seed to either $2u_0$ or $b$ bits. The key $\tk$ is a uniform root seed. Every node of the complete binary tree of depth $a$ carries a seed; the two children of a node with seed $\sigma$ carry the two halves of the expansion of $\sigma$ to $2u_0$ bits. For $x\in\{0,1\}^a$, $F_{\tk}(x)$ is the expansion to $b$ bits of the seed of the leaf reached by following the bits of $x$. To \emph{puncture} at $z$, store $z$ together with the $a$ seeds of the siblings of the nodes on the path to $z$; to evaluate at $x\ne z$, start from the stored sibling at the first position where $x$ and $z$ differ and follow the remaining bits of $x$.
\end{construction}

\begin{lemma}[Puncturable expansion]\label[lemma]{lem:tree}
Assume that every test below, including the reduction, fits the size bound of \cref{ass:lwe}.
\begin{enumerate}
\item One call of $G$ on a uniform seed is $\gamma$-indistinguishable from uniform, where $\gamma=2^{-2d-1}+\nu+2^{-d^\delta}$ and $\nu$ is from \eqref{eq:nu}.
\item Expanding a uniform seed to at most $\max(2u_0,b)$ bits is $I\gamma$-indistinguishable from uniform.
\item $F$ is puncturable with error $\epstree=(2a+1)I\gamma$: for every fixed $z$, $(\tk\{z\},F_{\tk}(z))$ and $(\tk\{z\},U_b)$ are $\epstree$-indistinguishable, and $\tk\{z\}$ evaluates $F_{\tk}$ exactly at every $x\ne z$.
\item Puncturing and evaluation use at most $(a+1)I$ calls of $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Item 1.} Start from $(A,L,As+e(U),L(U))$. For each value $\varepsilon$ of $e(U)$ let $N_\varepsilon$ be its number of preimages. The average collision probability of $U$ conditional on $e(U)$ is $\sum_\varepsilon(N_\varepsilon2^{-r})N_\varepsilon^{-1}$, the number of attained values divided by $2^r$, hence at most $(2d^2+1)^M2^{-r}\le2^{Mb_0-r}$. Since uniform affine maps collide on distinct inputs with probability exactly $2^{-t}$, \cref{lem:lhl} with side information $(e(U),A,s)$ replaces $L(U)$ by an independent uniform string at cost $\frac12\sqrt{2^t2^{Mb_0-r}}=2^{-2d-1}$. Now $U$ enters only through $e(U)$, which \cref{lem:sampler} replaces by $e\sim D_d^M$ at cost $\nu$. Finally \cref{ass:lwe} replaces $As+e$ by a uniform vector at cost $2^{-d^\delta}$; since $q$ is a power of two, the canonical encoding of a uniform element of $\Z_q^M$ is uniform, so the whole output is uniform.

\emph{Item 2.} Replace the outputs of the successive calls by uniform strings, starting with the first. Once the outputs of the first $k$ calls are uniform, the seed of call $k+1$ is fresh and uniform, so one more replacement costs $\gamma$ by item 1 (the reduction samples the earlier outputs and computes the later calls from the challenged seed part). At most $I$ calls are made.

\emph{Item 3.} Exact evaluation away from $z$ is clear. Let $v_0,\dots,v_a$ be the nodes on the path to $z$ and call the pair of children of $v_{i-1}$ the \emph{$i$-th pair}. Consider the hybrids:
\begin{itemize}
\item for $i=0,\dots,a$, in $\mathsf H_i$ the pairs $1,\dots,i$ are replaced by independent uniform strings and everything else is computed honestly;
\item in $\mathsf H_{a+1}$, additionally the target output $F_{\tk}(z)$ is replaced by an independent uniform string;
\item for $j=1,\dots,a$, in $\mathsf H_{a+1+j}$ the pairs $a-j+1,\dots,a$ are restored to honest expansions of their parents, while the target output stays independent and uniform.
\end{itemize}
$\mathsf H_0$ is the real distribution of $(\tk\{z\},F_{\tk}(z))$ and $\mathsf H_{2a+1}$ is the distribution of $(\tk\{z\},U_b)$. In every step the parent of the changed pair (or the leaf, for the target output) carries a seed that is uniform and independent of all stored siblings above it, because all pairs above it are uniform. A reduction therefore samples those siblings itself, embeds the challenge (an expansion of a uniform seed or a uniform string) as the changed pair or target output, and computes everything below from the challenge. By item 2 each of the $2a+1$ steps costs at most $I\gamma$. No hybrid over all leaves is needed.

\emph{Item 4} is immediate from the construction.
\end{proof}

\begin{corollary}[One-way functions with explicit loss]\label[corollary]{cor:owf}
Let $f_{u_0}(z)$ be the expansion of $z\in\{0,1\}^{u_0}$ to $2u_0$ bits. Every inverter whose size, together with the expansion test and the reductions above, fits $2^{d^\delta}$ inverts with probability at most $I\gamma+2^{-u_0}$. Consequently \cref{ass:lwe} yields a subexponentially secure one-way function on all sufficiently large input lengths, for instance with exponent $\rho=\delta/8$.
\end{corollary}

\begin{proof}
Given $y$, run the inverter and check its answer by recomputing $f_{u_0}$. If $y$ is uniform on $\{0,1\}^{2u_0}$, it lies in the image with probability at most $2^{-u_0}$, so the check passes with at most that probability; item 2 of \cref{lem:tree} bounds the difference. Here $r,t=\Theta(d^2\log d)$, so $u_0=\Theta(d^4\log^2d)$, and consecutive values of $u_0$ over powers of two $d$ have bounded ratio. For an arbitrary length $u$ take the largest such $u_0\le u$ and evaluate $f_{u_0}$ on the prefix, ignoring the rest; an inverter at length $u$ yields one at length $u_0$. Now $u^{\delta/8}=o(d^\delta)$, $I$ is polynomial in $d$ and $\nu=2^{-\Omega(d)}$, so the reduction overhead fits $2^{d^\delta}$ and $I\gamma+2^{-u_0}\le2^{-u^{\delta/8}}$ for all large $u$.
\end{proof}

\section{Programmable Oblivious State Preparation}\label{sec:osp}

Oblivious state preparation (OSP) lets a classical sender cause a quantum receiver to hold an eigenstate of a hidden single-qubit basis, while the sender can predict the eigenvalue from a classical reply. We use the chosen-input OSP of Bartusek and Khurana \cite[Definition~4.1]{BK24}, in the two-message form defined right after that definition, with the two bases $X$ and $Y$ (a fixed Clifford maps the conventional pair $Z,X$ to $X,Y$), and a new programmable form in which the hidden basis is computed from a public address by a hidden program. Known constructions of OSP are discussed in \cref{rem:known-osp}.

\begin{definition}[Two-message chosen-input OSP]\label[definition]{def:osp}
At a public security parameter, on input $b\in\{0,1\}$ the classical PPT sender samples a public message $p$ and a private state $k$. The QPT receiver, on input $p$, sends a classical reply $r$ and keeps one qubit. The deterministic classical polynomial-time sender output $l=\Dec(k,r)$ predicts the eigenvalue $(-1)^l$ obtained by measuring the qubit with $O_0=X$ or $O_1=Y=iXZ$ according to $b$, with error at most $\eta$; and for every size-$T$ test the laws of $p$ for $b=0$ and $b=1$ are $\xi$-indistinguishable. All fields have fixed polynomially bounded lengths. The error is over both parties' coins for each fixed bit unless it is specified per key.
\end{definition}

\begin{definition}[Programmable OSP with restricted decoding]\label[definition]{def:posp}
A padded public \emph{layout} $\Lay$ is a Boolean circuit that computes an output bit $f_z(a)$ from $p$ private description bits $z$ and a public address $a$. The scheme consists of:
\begin{itemize}
\item classical PPT key generation $(\pk,k)\leftarrow\Gen(\Lay,z)$ by the sender, who publishes $\pk$ and keeps $k$, which contains $z$ and $\pk$;
\item public QPT preparation $\Prep(\pk,a)$, which uses fresh workspace and returns a classical reply $r$ and a qubit;
\item deterministic total classical polynomial-time decoding $\Dec(k,a,r)\in\{0,1\}$.
\end{itemize}
\emph{Correctness.} For every supported key pair and every address $a$, measuring the qubit with $O_{f_z(a)}$ yields $(-1)^{\Dec(k,a,r)}$ except with probability at most $\eta$.

\emph{Hiding with restricted decoding.} Let $z_0,z_1$ be two descriptions for the same layout, let $S$ be a set of addresses with an efficient membership circuit such that $f_{z_0}(a)=f_{z_1}(a)$ for every $a\in S$, and let an efficient circuit compute this common bit on $S$. A test receives $\pk$ generated from $z_\beta$ and controlled coherent access to the oracle
\[
\mathcal O_S\colon\ \ket{a,r,c}\longmapsto\ket{a,r,c\oplus\ind_{a\in S}\Dec(k,a,r)} ,
\]
which it may apply to arbitrary addresses and fabricated replies in superposition. The absolute difference between its acceptance probabilities for $\beta=0$ and for $\beta=1$ is at most $\xi$. The descriptions, the set, the common-mode circuit and auxiliary information may be correlated with each other but are independent of the fresh coins of $\Gen$; fixing them and averaging suffices. The membership and common-mode circuits, the test and all simulated oracle calls (including controls and uncomputation) are charged to the reduction budget, and the bound holds for every number of calls that fits this budget. The empty set gives ordinary hiding.

\emph{Compact local decoding.} There are a public map $\Cache(\pk,a)$, a secret $\LocalKey(k)$ and a deterministic total local decoder $\alg{LocDec}$ such that $\alg{LocDec}(\LocalKey(k),\Cache(\pk,a),f_z(a),r)=\Dec(k,a,r)$ for all $a,r$. The lengths of the cache and the local key and the running time of $\alg{LocDec}$ are bounded by a polynomial in the local security and repetition parameters, independently of the length and depth of the program and of the address length. Computing the cache and the mode is charged separately.
\end{definition}

The QMA scheme of \cref{sec:qma} uses correctness and hiding with restricted decoding. It does not need compact local decoding, which lets hidden programs that are generated later decode earlier helpers (\cref{sec:compact}).

\begin{theorem}[Programmable OSP from LWE]\label[theorem]{thm:posp}
Let $D=M\ell$, let $h$ be the number of encrypted transitions of the compiled layout (including a forced final copy), and let $\nrep$ be odd. Under \cref{ass:lwe}, for every power of two $d\ge d_0$ the scheme of \cref{con:posp} in \cref{sec:posp-lwe} realises \cref{def:posp} with
{\ifllncs\small\fi
\[
\eta=e^{-\nrep/8},\qquad \xi=4\bigl(4\Gamma(2M)+2h\Gamma(M)+\Gamma(p)\bigr),\qquad \Gamma(c)=2^{-2d}+2cD\bigl(2^{-d^\delta}+\nu\bigr),
\]}
where $\nu$ is from \eqref{eq:nu}. The prediction bound refers to ideal rotations, and every final circuit in the reduction must fit size $2^{d^\delta}$.
\end{theorem}

\Cref{sec:posp-lwe} gives the construction and the proof: correctness is \cref{lem:amplified-helper}, compactness is \cref{lem:compact}, and hiding with restricted decoding is \cref{lem:live}. Our quantum preparation follows the dual-mode approach to two-message OSP \cite[Theorem~5.7]{BK24}. The polynomial-modulus construction of Gupte and Vaikuntanathan \cite[Section~6]{GV24}, based on Brakerski \cite{Bra18}, uses an encrypted bit to select the mode; we compute that bit from the hidden program by an ordinary encrypted computation, the front end. To preserve hiding under restricted coherent decoding, we also arrange alternative decoders that agree on every reply during the relevant changes of keys: two rows of two front ends supply four encodings of the same mode, a programmed exclusion hash forces the zero-mode readers of the two rows to agree on all fabricated replies, and in the other mode either front end of a row recovers the unique possible Fourier label. Thus one front end at a time can be changed while the restricted decoder is simulated from the surviving secrets. The construction is not black-box in OSP: the mode of each scalar step is an evaluated ciphertext rather than a fresh key, and the hiding proof decodes with secrets of the encodings it leaves unchanged, so we prove correctness and hiding directly from LWE.

\paragraph{Sizes and precision.} In \cref{con:posp} every chain has $h+1$ matrices. With two shared terminal matrices and the hash, the public and additional private bit counts per helper, excluding the layout, are
\begin{align*}
P_{\mathrm{row}}&=\ell\bigl[(4h+3)Md+(4p+4hM+2M)MD\bigr],\\
K_{\mathrm{row}}&=p+(4h+2)M+4(p+hM)dD\ell ,
\end{align*}
the latter storing the description, the $4h+2$ distinct projections of the chains and the openings of the chain ciphertexts. The cache has $4M\ell$ bits. A trial reply consists of $2M$ image residues, $2MD$ residues of hash inputs, $D$ responses each with one bit and $2d+4D+2M$ residues, and $2d+4D$ frequency residues, so
{\ifllncs\small\fi
\[
R_1=D+\ell\bigl[2M+2MD+D(2d+4D+2M)+2d+4D\bigr],\qquad R_{\mathrm{row}}=\nrep R_1+\nrep-1 .
\]}
Generation uses $(4h+3)(M-1)(d\ell+1)+(4p+4hM+2M)D(d\ell+M(3d+2))$ random bits. With $u=M+D+d+\ell+2$ and $C$ the number of padded wires and gates of the layout including inputs, a coarse bound per helper for generation, preparation or decoding is $O((C+1)(\nrep+1)u^{16})$ bit operations or exact rotation gates; this includes the $D$ hash evaluations, reversible cleanup and the sampler tables. Approximating each of $G_*$ rotations to clean-input isometry error $\eps/G_*$ costs a factor $\poly\log(G_*/\eps)$ and changes every outcome law by at most $\eps$ (\cref{lem:synthesis,cor:precision}). Only honest quantum circuits require such rotations.

\begin{corollary}[Constant programs give the static helper]\label[corollary]{cor:static-helper}
\Cref{thm:posp} implies \cref{def:osp} with per-key error $\eta$ and hiding gap $\xi$, in the ideal-rotation convention and at the same reduction budget.
\end{corollary}

\begin{proof}
Use the layout with one private bit, a single fixed public address and output equal to that bit, followed by the mandatory copy. Run generation and preparation once and decode at the fixed address; per-key prediction is the correctness of \cref{def:posp}. For hiding take $S=\emptyset$ and make no decoder calls. With finite gates the preparation error is additive by \cref{cor:precision}.
\end{proof}

\begin{remark}[Known constructions of OSP]\label[remark]{rem:known-osp}
Bartusek and Khurana construct OSP from trapdoor claw-free functions \cite[Theorem~5.4]{BK24} and two-message OSP from dual-mode trapdoor claw-free functions with efficient phase computation \cite[Theorem~5.7]{BK24}, in which an injective key cannot be told apart from a claw-free one. Such functions are known from LWE: claw-free functions with an adaptive hardcore bit are given by Brakerski, Christiano, Mahadev, Vazirani and Vidick \cite{BCMVV21}, Mahadev's measurement protocol pairs them with an injective family whose keys are computationally indistinguishable \cite{Mah18}, and Gupte and Vaikuntanathan \cite[Section~6]{GV24}, following Brakerski \cite{Bra18}, obtain a $q$-ary dual-mode variant from LWE with polynomial modulus-to-noise ratio. Earlier, Cojocaru, Colisson, Kashefi and Wallden had proposed the version with the bases $Z$ and $X$ as a basis-blind four-state QFactory from LWE \cite{CCKW19}, as noted in \cite{BK24}, and Alnawakhtha, Mantri, Miller and Wang prepare an arbitrary state of the $XY$-plane blindly, up to a $Z$ correction, in one round from LWE \cite{AMMW24}. The scalar step of our construction gives such an OSP directly, with hiding gap $\Gamma(1)$ in the notation of \cref{thm:posp} (\cref{cor:scalar-osp}). \Cref{thm:spcpm} uses only \cref{def:osp}, so any two-message OSP with bases $X$ and $Y$, per-key prediction error $\eta$ and hiding gap $\xi$ at the sizes of \cref{sec:pcpm} can replace \cref{cor:static-helper}; with only key-averaged correctness, the completeness bound of \cref{thm:spcpm} holds averaged over keys. None of these constructions computes the basis from a public address, and their hiding guarantees give no access to the sender's decoder; the QMA scheme of \cref{sec:qma} needs both features, which is why we introduce \cref{def:posp}.
\end{remark}

\begin{remark}[Polynomially many addresses]\label[remark]{rem:poly-domain}
If the address set has polynomial size $m$, programmable OSP follows from any two-message OSP with per-key correctness and a puncturable function, without encrypted evaluation. Publish, for every address $a$, an OSP public message for the basis $f_z(a)$ together with the sender's private state masked by the output at $a$ of a puncturable function (\cref{lem:tree}). The local key is the key of the puncturable function, and the cache at $a$ consists of the index of $a$ and the masked state, so the local decoder unmasks the state and runs the OSP decoder. To change $z_0$ to $z_1$, treat the addresses at which the two programs differ one at a time: puncture the function there, replace the mask by a uniform string, switch the OSP message, which is never decoded there because the address lies outside $S$, and undo the first two steps. All keys on $S$ remain available to the reduction, so the absolute gap is at most $m(2\epstree+\xi_{\mathrm{OSP}})$, where $\xi_{\mathrm{OSP}}$ is the hiding gap of the OSP. The length of the public key grows linearly with $m$, so this does not scale to the exponentially many addresses of \cref{sec:qma}; \cref{sec:posp-lwe} handles them with costs polynomial in the address length.
\end{remark}

\section{Programmable OSP from LWE}\label{sec:posp-lwe}

This section constructs programmable OSP and proves \cref{thm:posp}; \cref{sec:pcpm,sec:triple,sec:qma} use only the interface of \cref{sec:osp}. The construction is modular and has three parts.
\begin{enumerate}
\item \emph{A scalar dual-mode step} (\cref{sec:scalar}). A matrix that encodes a bit under a terminal matrix with a hidden projection serves as the key of an LWE image: in mode zero the image determines the retained qubit, and in mode one the sender recovers its Fourier sign. This follows the dual-mode route to two-message OSP of Bartusek and Khurana \cite[Theorem~5.7]{BK24}, with the mode given by an encrypted bit as in the polynomial-modulus construction of Gupte and Vaikuntanathan \cite[Section~6]{GV24}, which builds on Brakerski \cite{Bra18}. The switch between an injective and a claw-free key is that of Mahadev's measurement protocol \cite{Mah18}, which builds on \cite{BCMVV21}, and letting a ciphertext produced by homomorphic evaluation control a quantum operation goes back to the encrypted CNOT of \cite{Mah18HE}.
\item \emph{A classical front end} (\cref{sec:encrypted-evaluation}). An ordinary encrypted computation, in the matrix form of GSW encryption \cite{GSW13} with branching programs in the style of \cite{BV14}, publishes a string from which anyone computes, at an address, a short vector whose decryption under a short secret is the basis bit. Only the last conversion into the matrix of the scalar step needs recoverable openings, and it uses only the short secret.
\item \emph{Redundancy for the hiding proof} (\cref{sec:exclusion,sec:posp-construction,sec:trial,sec:live}). The proof must change the encrypted program while it simulates the restricted decoder on replies chosen by an arbitrary prover, and that decoder uses the secrets of the encryptions being changed. Two rows of two front ends each, together with an exclusion hash derived from the correlation-intractable hash of Peikert and Shiehian \cite{PS19}, give two equivalent ways of computing each relevant decoder at every point where a key is changed.
\end{enumerate}
A forced final copy gate makes the secret part of local decoding compact (\cref{sec:compact}). In this section the letter $x$ denotes an address and $a$ a hidden projection.

Throughout, $d,q,\ell,M$ are as in \cref{ass:lwe}, $d\ge d_0$ is a power of two, and $D=M\ell$. The correctness proofs assume honestly generated keys, even when the reply is arbitrary.

\subsection{Numerical conditions}\label{sec:numerics}

The construction uses the error bound $E_*=2D^2d^2$ of fresh and evaluated encodings, the widths and cutoffs
\[
L=L_0=d^{11},\qquad U=U_0=d^{16},\qquad T=T_0=d^{24},
\]
and the derived quantities
\begin{gather*}
B_Z=4MDE_*U+2MU_0,\qquad B_X=T+ME_*T_0,\\
\beta=D\Bigl(\frac{4DL}U+\frac{2ML_0}{U_0}\Bigr),\qquad\eta_1=\sqrt{2\beta}+\frac{Mq}{L_0T_0}+\frac{2Dq}{LT}.
\end{gather*}

\begin{lemma}[Numerical conditions]\label[lemma]{lem:numerics}
For every power of two $d\ge2^{17}$:
\begin{enumerate}
\item $ME_*<q/4$ and $MDE_*<q/2$;
\item $B_Z<q/8$, and hence also $2MDE_*L+ML_0<q/8$;
\item $B_X<q/4$;
\item $\eta_1\le1/4$;
\item the gain $g$ and the integer $t$ of \cref{con:prg} are positive.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $x=\log d\ge17$. Since $4+1/d\le x$, we have $M=d(32x+4)+1\le33dx$, hence $D=M\ell\le1056dx^2$, $E_*\le2\cdot1056^2d^4x^4\le2.24\cdot10^6d^4x^4$, $ME_*\le7.4\cdot10^7d^5x^5$ and $MDE_*\le7.9\cdot10^{10}d^6x^7$. With $q=d^{32}$ the claims reduce to the following inequalities.
(1) $3\cdot10^8x^5<d^{27}$ and $1.6\cdot10^{11}x^7<d^{26}$.
(2) Since $2MU_0\le66d^{17}x$, we have $B_Z\le3.2\cdot10^{11}d^{22}x^7$, and it suffices that $2.6\cdot10^{12}x^7<d^{10}$; the second inequality follows because $L\le U$ and $L_0\le U_0$.
(3) $B_X\le d^{24}(1+7.4\cdot10^7d^5x^5)\le7.5\cdot10^7d^{29}x^5$, and it suffices that $3\cdot10^8x^5<d^3$.
(4) $\beta=(4D^2+2DM)d^{-5}\le4.6\cdot10^6x^4d^{-3}$, while $Mq/(L_0T_0)=Md^{-3}\le33xd^{-2}$ and $2Dq/(LT)=2Dd^{-3}\le2112x^2d^{-2}$.
At $x=17$ these hold: for instance $3\cdot10^8\cdot17^5<4.3\cdot10^{14}<2^{51}=d^3$ in (3), and in (4) $\beta\le1.8\cdot10^{-4}$, so $\eta_1<0.02$. Each inequality in (1)--(3) has the form $c\,x^k<d^a$ with $a\ge3$ and $k\le7$, and $d^a/x^k$ is increasing in $x$ for $x>k/(a\ln2)$, in particular for $x\ge17$; likewise the bounds in (4) decrease with $d$. (5) With $b_0=\lceil\log(2d^2+1)\rceil\le2x+2\le3x$, we have $Mb_0\le3xM$ and $(M-d)\ell\ge32x(M-d)$, so $g\ge x(29M-32d)-4d>0$; and $t=M(3d+2-b_0)-4d>0$.
\end{proof}

\subsection{Matrix encodings}\label{sec:encodings}

Let
\[
G=[I_M\mid2I_M\mid\cdots\mid(q/2)I_M]\in\Z_q^{M\times D},\qquad\Delta=(q/2)e_M ,
\]
so that $\Delta$ is the last column of $G$, and let $\bin(V)$ expand each column of a matrix $V$ with $M$ rows into its $\ell$ bit planes, least significant first, so that $G\bin(V)=V$.

\paragraph{Hidden projection.} Choose $A'\in\Z_q^{(M-1)\times d}$ and $a'\in\{0,1\}^{M-1}$ independently and uniformly, append the row $-(a')^\top A'$ to $A'$ to form $A$, and put $a=(a',1)$. Then $a^\top A=0$ and $a^\top\Delta=q/2$. For two distinct binary vectors, at least one coordinate of their difference is a unit modulo $q$, so their products with a uniform $A'$ agree with probability $q^{-d}$. If $p_{A'}$ is the conditional law of the last row given $A'$, then $\E_{A'}\sum_zp_{A'}(z)^2=2^{-(M-1)}+(1-2^{-(M-1)})q^{-d}$; subtracting $q^{-d}$ gives the mean squared $\ell_2$ distance from uniform, and Cauchy--Schwarz and concavity bound the total variation distance of $A$ from uniform by
\[
\rho=\tfrac12\sqrt{q^d/2^{M-1}}=2^{-2d-1}.
\]

\paragraph{Fresh encryptions.} In the matrix form of GSW encryption \cite{GSW13}, a bit $b$ is encrypted as
\[
B=AR+E+bG,\qquad R\leftarrow\Z_q^{d\times D}\text{ uniform},
\]
with independent errors for the entries of $E$ drawn from the finite sampler of \cref{lem:sampler}, independent of $R$; thus $\norm E_\infty\le d^2$. The pair $(R,b)$ is the \emph{opening}, retained when private evaluation needs it. More generally a matrix $AR+E+bG$ \emph{encodes $b$ under $A$ with error at most $e$} if $\norm E_\infty\le e$.

\begin{lemma}[Changing plaintexts]\label[lemma]{lem:plaintexts}
Fix two $c$-bit plaintext vectors independently of the fresh key and encryption randomness. Generate a common $A$ with a hidden projection and encrypt each bit of one of the two vectors independently under $A$. Give $A$ and all ciphertexts to a quantum test, which may generate other fields from these public data and auxiliary information independent of the fresh coins. If the resulting reduction fits \cref{ass:lwe}, its distinguishing gap is at most
\[
\Gamma(c)=2\rho+2cD\bigl(2^{-d^\delta}+\nu\bigr).
\]
\end{lemma}

\begin{proof}
The simulation uses neither the hidden projection nor the openings of the challenged encryptions. First replace $A$ by a uniform matrix at cost $\rho$. Then change the $cD$ encrypted columns, one at a time, to independent uniform columns: for a column use the second component of an LWE challenge with the same matrix, adding the known bit times the corresponding gadget column (a uniform column stays uniform); \cref{lem:sampler} and \cref{ass:lwe} bound each step by $\nu+2^{-d^\delta}$. The other fresh encryptions can be generated with known openings from the supplied public matrix. Reverse the changes for the other plaintext vector, including restoring the matrix distribution; the central distribution of independent uniform columns is the same for both vectors. Conditioning on the independent auxiliary information shows that plaintexts fixed by that information are also covered.
\end{proof}

\subsection{The scalar dual-mode step}\label{sec:scalar}

The quantum part of the construction rests on one LWE image. Fix a matrix $A$ with hidden projection $a$ and a matrix $B$ that encodes a bit $b$ under $A$ with error at most $E_*$; $B$ may be a fresh encryption or the output of an evaluation. With the widths of \cref{sec:numerics}, the receiver prepares a uniform superposition over a bit $\alpha$, $s\in\Z_q^d$, $r\in[L]_0^D$ and $e\in[L_0]_0^M$, computes and measures
\[
y=As+Br+e+\alpha\Delta ,
\]
erases $e$ reversibly, measures $s$ and $r$ in the Fourier bases, records the negatives of the frequency labels as $\hat s$ and $\hat r$, and keeps the qubit $\alpha$. In mode zero the sender rounds $a^\top y$ to the nearer of $0$ and $q/2$. In mode one it seeks $h\in\Z_q^M$ with
\[
\norm h_\infty\le T_0,\qquad A^\top h=\hat s,\qquad\norm{\hat r-B^\top h}_\infty\le T ,
\]
returns $h_M\bmod2$, and returns zero if there is no such $h$.

\begin{lemma}[Scalar prediction]\label[lemma]{lem:scalar}
Let $B$ encode $b$ under $A$ with error at most $E_*$ and with a known opening. If $b=0$, the mode-zero rule predicts the $Z$ outcome of the retained qubit with error zero. If $b=1$, the mode-one rule returns the same bit for every valid opening and predicts the $X$ outcome of the retained qubit with error at most $Mq/(2L_0T_0)+Dq/(2LT)$. Both rules are deterministic and total on every string of the prescribed length.
\end{lemma}

\begin{proof}
If $b=0$, then $a^\top A=0$ and $B=AR+E$ give $a^\top y-\alpha q/2=a^\top Er+a^\top e$, of magnitude at most $MDE_*L+ML_0<q/8$ by \cref{lem:numerics}; hence measuring $y$ fixes $\alpha$, and rounding returns it.

If $b=1$ and $B=AR+E+G$, every solution $h$ satisfies $\norm{\hat r-R^\top\hat s-G^\top h}_\infty=\norm{\hat r-B^\top h+E^\top h}_\infty\le T+ME_*T_0<q/4$ by \cref{lem:numerics}, since $A^\top h=\hat s$ cancels the opening contribution. Recover the bits of each coordinate of $h$ from the least significant one by the gadget blocks, as in the proof of \cref{lem:agree-one}, and check the constraints; this gives the only possible candidate, independently of the valid opening used. For the error, the rule ignores $y$, so after the erasure of $e$ we may analyse the reduced state of $(\alpha,s,r)$, which is obtained from
\[
\frac1{\sqrt{\abs{\mathcal U}\abs{\mathcal E}}}\sum_{u\in\mathcal U,\ e\in\mathcal E}\ket u\ket{As+Br+\alpha\Delta+e},\qquad u=(\alpha,s,r),
\]
by tracing out the second register; here $\mathcal U$ is the box of initial labels and $\mathcal E=[L_0]_0^M$. Measure the second register in the Fourier basis instead, with outcome $h$. Then $h$ has the Fourier law of the error box, and the amplitude of $u$ acquires the phase $\exp\bigl(-\frac{2\pi i}qh^\top(As+Br+\alpha\Delta)\bigr)$. Since $\Delta=(q/2)e_M$, the qubit $\alpha$ has $X$ sign $(-1)^{h_M}$; the uniform register $s$ yields exactly $\hat s=A^\top h$; and the residual $\hat r-B^\top h$ has the Fourier law of the width-$L$ box, up to reflection. By the tail estimate in the proof of \cref{lem:single-trial}, the $M$ image frequencies exceed $T_0$ with probability at most $Mq/(2L_0T_0)$ and the $D$ residuals exceed $T$ with probability at most $Dq/(2LT)$; outside these tails $h$ satisfies the constraints and is the unique candidate.
\end{proof}

\begin{remark}[Relation to dual-mode OSP]\label[remark]{rem:scalar-osp}
In mode zero the image determines $\alpha$, and in mode one the sender recovers a Fourier sign. This is the dual-mode route to two-message OSP \cite[Theorem~5.7]{BK24}, with a mode given by an encrypted bit as in the polynomial-modulus construction of \cite[Section~6]{GV24} based on \cite{Bra18}. We analyse the bounded-box matrix version directly because we use it with evaluated encodings whose distribution may be far from fresh: a hiding theorem for honestly generated keys says nothing about them, and the hiding argument applies at key generation (\cref{sec:live}).
\end{remark}

\begin{corollary}[Two-message OSP from LWE]\label[corollary]{cor:scalar-osp}
Let the sender publish $(A,B)$, with $B$ a fresh encryption of its input bit under $A$, let the receiver run $\nrep$ independent scalar trials of \cref{sec:scalar} on this message and apply the CNOTs, readouts and final Clifford of \cref{sec:amplification}, and let the sender decode each trial by the rule of its mode (\cref{sec:scalar}) and combine the trial bits as in \cref{sec:amplification}. This realises \cref{def:osp} with per-key prediction error $e^{-\nrep/8}$ and hiding gap $\Gamma(1)$, at the size of \cref{lem:plaintexts}.
\end{corollary}

\begin{proof}
By \cref{lem:scalar}, each trial errs with probability at most $Mq/(2L_0T_0)+Dq/(2LT)\le\eta_1\le1/4$ at every key (\cref{lem:numerics}), and the trials are independent at a fixed key, so the argument of \cref{lem:amplified-helper} gives the error $e^{-\nrep/8}$ for the observables $X$ and $Y$. Hiding is \cref{lem:plaintexts} for the one-bit plaintexts $0$ and $1$.
\end{proof}

\subsection{Classical front ends}\label{sec:encrypted-evaluation}

The scalar step needs, at every address, a matrix that encodes the basis bit with small error under a terminal matrix, together with an opening. We obtain it from an ordinary encrypted computation whose output is decrypted by a short secret, and only that last decryption is converted into a matrix with a recoverable opening.

\begin{definition}[Front end with compact decryption]\label[definition]{def:front}
Fix a layout $\Lay$ with $p$ private bits and a fixed address length. A \emph{front end} for $\Lay$ consists of a classical PPT algorithm $(P,s)\leftarrow\alg{FGen}(\Lay,z)$ with a public string $P$ and a secret $s\in\{0,1\}^t$, a deterministic polynomial-time public map $v=\alg{FEval}(P,x)$ with values of a fixed length, and a deterministic polynomial-time map from $v$ to a branching program $\mathsf{BP}_v$ that reads bits of $s$, has size polynomial in $d$ and makes at most $2D$ reads on every path, such that $\mathsf{BP}_{\alg{FEval}(P,x)}(s)=f_z(x)$ for every supported $(P,s)$ and every address $x$. Its \emph{hiding gap} $\epsfront$ at size $T$ bounds, for two fixed descriptions $z_0,z_1$, the absolute difference between the acceptance probabilities of every test of size $T$ on $P$ generated from $z_0$ and from $z_1$; the secret $s$ and all other private data of $\alg{FGen}$ are withheld, and no oracle is provided.
\end{definition}

\paragraph{Evaluating a selector.} We evaluate branching programs in the style of \cite{BV14}. At a node with encrypted selector $B=AR_B+E_B+bG$ and child matrices $C_j=AR_j+E_j+v_jG$ ($j=0,1$) put
\[
P=\bin(C_1-C_0),\qquad C=C_0+BP .
\]
The identity $GP=C_1-C_0$ gives
\[
C=A(R_b+R_BP)+(E_b+E_BP)+v_bG .
\]
A leaf labelled $v$ has matrix $vG$, zero error and zero opening. Evaluating the nodes from the leaves up computes the public output matrix, and knowledge of the selector bits and their fresh openings also computes its opening by the displayed recursion. Every node uses a fresh-bit ciphertext as selector, possibly reused at different nodes. Since $P$ is binary, a path of length at most $r$ contributes error at most $rDd^2$ in maximum-entry norm; this deterministic bound is unaffected by reuse or correlations among nodes.

\begin{lemma}[Terminal conversion]\label[lemma]{lem:terminal}
Let $A$ be a matrix with hidden projection, and let $Q_1,\dots,Q_t$ be fresh encryptions under $A$ of the bits of $s$, with known openings. For every $v$, evaluating $\mathsf{BP}_v$ with selector matrices $Q_1,\dots,Q_t$ and leaf matrices $bG$ gives a public matrix $B=AR+E+\mathsf{BP}_v(s)G$ with $\norm E_\infty\le E_*$, whose opening $R$ is computable from $v$, $s$ and the openings of $Q_1,\dots,Q_t$ alone.
\end{lemma}

\begin{proof}
Apply the recursion for a selector from the leaves up. A leaf labelled $b$ has matrix $bG$, zero error and zero opening, and a node that reads bit $s_\iota$ outputs $C_0+Q_\iota\bin(C_1-C_0)$ with opening $R_{s_\iota}+R_{Q_\iota}\bin(C_1-C_0)$ and error $E_{s_\iota}+E_{Q_\iota}\bin(C_1-C_0)$. Each read adds at most $Dd^2$ to the error in maximum-entry norm and a path has at most $2D$ reads, so $\norm E_\infty\le2D^2d^2=E_*$. The recursion uses only the selector bits, the openings of the $Q_\iota$ and the public child matrices.
\end{proof}

\paragraph{Projecting and rounding.} For a public $v\in\Z_q^M$ and encrypted bits $a_i$, predicates of $a^\top v\bmod q$ are computed by a branching program that processes the $\ell$ bit planes in increasing order. Starting with carry zero, at plane $c$ read the $M$ bits $a_i$ in order and add the corresponding public bits of $v_i$ when selected; emit the parity of the running sum to finite control and replace the sum by its floor half for the next plane. By induction the sum is at most $2M$, and the final carry is discarded. The top three output bits and a flag for any nonzero lower bit determine the rounding and the strict distance comparisons to $0,q/2$ at threshold $q/8$, including all endpoints. This uses $D$ selector reads, and two projections in sequence use at most $2D$, the first result being kept in the finite control.

\begin{construction}[Leveled front end]\label[construction]{con:front}
Compile $\Lay$ into a padded leveled circuit of NAND and copy gates in which every gate reads only the immediately preceding level (wires are carried forward by copies), and append a single final copy of the output bit, even for a constant circuit; let $h\ge1$ be the resulting number of transitions. $\alg{FGen}(\Lay,z)$ encrypts the $p$ description bits under a matrix with hidden projection at level zero, and at each of the first $h-1$ transitions generates a new matrix with hidden projection and encrypts the $M$ projection bits of the preceding level under it. $P$ consists of all these matrices and ciphertexts, and $s$ is the projection of the last level, so $t=M$. $\alg{FEval}(P,x)$ evaluates the first $h-1$ transitions at $x$ as described below and returns the last column $v\in\Z_q^M$ of the ciphertext of the output wire, and $\mathsf{BP}_v$ is the projection program of a copy gate on the public vector $v$. For $h=1$ there is no transition and $v$ is the last column of the level-zero ciphertext of the output wire.
\end{construction}

\paragraph{Evaluating a circuit.} Represent each public address bit $\theta$ by $\theta G$. For a NAND gate use the last column of each input ciphertext as a public vector in the two-projection program, round both projected residues and output the NAND of the two bits; a copy uses one projection. All gates of one transition can use the same fresh encryptions of the preceding projection bits.

Indeed, the last column of $G$ is $\Delta$, so a valid encoding of a bit $b$ with error at most $E$, projected with its level's $a$, has last column projecting to $bq/2$ up to error at most $ME$. The fresh bound and the path calculation give at every level
\[
\norm E_\infty\le E_*=2D^2d^2,\qquad ME_*<q/4
\]
by \cref{lem:numerics}, so all input roundings are exact and the next output error depends only on the new selector errors; induction proves correctness at any polynomial depth. Every projection is encrypted only under a later key. The public data are the matrices and the encryptions of the description and of the successive projections; the private data are the description, the projections and the fresh openings. Evaluation at an address is public, and the output opening can be computed privately.

\begin{lemma}[The leveled front end]\label[lemma]{lem:front}
\Cref{con:front} is a front end in the sense of \cref{def:front}, with $t=M$, cache vectors of $M\ell$ bits and $D$ reads on every path. Within the budget of \cref{lem:plaintexts}, its hiding gap is at most $2(h-1)\Gamma(M)+\Gamma(p)$.
\end{lemma}

\begin{proof}
By the calculation above, the ciphertext of the output wire encodes $f_z(x)$ under the last matrix with error at most $E_*$, so its last column $v$ satisfies $s^\top v=f_z(x)q/2$ up to an error of magnitude at most $ME_*<q/4$, and the copy program, which makes $D$ reads, returns $f_z(x)$. For hiding, replace the encryptions of transition $\tau$ by encryptions of zero for $\tau=h-1,\dots,1$, in this order. At transition $\tau$ the plaintext, the projection of level $\tau-1$, is known from earlier keys, and the projection of the challenged matrix would be used only by the encryptions of transition $\tau+1$, which already encrypt zero, or, for $\tau=h-1$, only by $s$, which is withheld; each step costs at most $\Gamma(M)$ by \cref{lem:plaintexts}. Then change the $p$ description encryptions, whose projection is no longer used (for $h=1$ because $s$ is withheld), at cost at most $\Gamma(p)$, and restore the transition encryptions in forward order, at cost at most $\Gamma(M)$ each.
\end{proof}

\subsection{An exclusion hash}\label{sec:exclusion}

This step specialises the correlation-intractable hash of Peikert and Shiehian \cite[Construction~3.1 and Theorem~3.5]{PS19}. Given two projections $a_1,a_2$, let an input $P$ consist of $D$ pairs $P_k=(P_{1k},P_{2k})$ of columns in $\Z_q^M$, and define $g(P)\in\{0,1\}^D$ by $g_k(P)=0$ if for some $\beta\in\{0,1\}$
\[
\bigl|a_i^\top P_{ik}-\beta q/2\bigr|_q<q/8\qquad\text{for both }i=1,2,
\]
and $g_k(P)=1$ otherwise. A fresh independent matrix $\hat A$ with hidden projection $\hat a$ carries encryptions of two length-$M$ bit vectors: zero vectors for the \emph{ordinary} key and $a_1,a_2$ for the \emph{programmed} key. For each $k$ use these ciphertexts as selectors in the two-projection program that evaluates the comparison above, obtaining $C_k(P)$, and with $e_k$ the $k$-th unit vector of length $D$ define the public hash
\[
H(P)=\bin\Bigl(\Delta+\sum_{k=1}^DC_k(P)e_k\Bigr)\in\{0,1\}^D .
\]

\begin{lemma}[Exclusion]\label[lemma]{lem:exclusion}
Given both projections and other data independent of the fresh hash coins, replacing the ordinary key by the programmed key costs at most $\Gamma(2M)$ within the budget of \cref{lem:plaintexts}. For a programmed key, $H(P)\ne g(P)$ for every $P$ simultaneously, including inputs chosen after reading the key.
\end{lemma}

\begin{proof}
The cost bound is \cref{lem:plaintexts} for the two proposed $2M$-bit plaintexts. Suppose $H(P)=g(P)$ for some $P$. Multiplying by $G$ gives $\Delta+\sum_kC_k(P)e_k=Gg(P)$. Each $C_k(P)$ is a valid encoding of $g_k(P)$ under $\hat A$ with error at most $E_*$, so the gadget terms cancel and $\Delta+\hat A\hat R+\sum_kE_ke_k=0$ for an opening $\hat R$. Applying $\hat a^\top$ gives $q/2$ plus an error of magnitude at most $MDE_*<q/2$ (\cref{lem:numerics}), a contradiction.
\end{proof}

The ordinary hash is always restored before a change in which one of the projections $a_i$ is unavailable.

\subsection{The construction}\label{sec:posp-construction}

\begin{construction}[Programmable OSP with a compact decoder]\label[construction]{con:posp}
Take a public Boolean layout $\Lay$ with $p$ private input bits and a fixed address length, and the front end of \cref{con:front} for it, with $h\ge1$ transitions including the forced final copy. The public inputs are $\Lay$, $d$ and a positive odd $\nrep$.
\begin{enumerate}
\item $\Gen(\Lay,z)$: generate two terminal matrices $A_1,A_2$ with hidden projections $a_1,a_2$. For each cell $(i,j)\in\{1,2\}^2$ run $\alg{FGen}(\Lay,z)$ with independent coins, obtaining $(P_{ij},s_{ij})$, and encrypt the $M$ bits of $s_{ij}$ under $A_i$ with independent randomness; these are the \emph{terminal selectors} of the cell. Include an independent ordinary hash key (\cref{sec:exclusion}). Publish $\pk$, consisting of the public inputs, $A_1,A_2$, the four front strings, the $4M$ terminal selectors and the public hash key. Keep $k$, consisting of $\pk$, $z$, all projections and the openings of all ciphertexts; discard the secret data of the hash.
\item $\Prep(\pk,x)$: for each cell compute $v_{ij}=\alg{FEval}(P_{ij},x)$ and the matrix $B_{ij}$ of \cref{lem:terminal} from $\mathsf{BP}_{v_{ij}}$ and the terminal selectors of the cell, use the four matrices in $\nrep$ independent trials of \cref{sec:trial} with fresh registers, and apply the CNOTs, measurements and final Clifford of \cref{sec:amplification}. Output the ordered trial records followed by the $\nrep-1$ control readouts as one classical reply $r$, and keep the single output qubit.
\item $\Cache(\pk,x)$: return $(v_{11},v_{12},v_{21},v_{22})$; each is computable from the public data.
\item $\LocalKey(k)$: keep $d$, $\nrep$, $A_1,A_2$ with $a_1,a_2$, the four front secrets, the terminal selectors with their openings, and the public hash key. Their lengths do not depend on $h$, $p$ or the address length.
\item $\Dec(k,x,r)$: compute $b=f_z(x)$ in the clear and run the local decoder of \cref{lem:compact} on $\LocalKey(k)$, $\Cache(\pk,x)$, $b$ and $r$: reconstruct the four matrices and their openings from the cache by \cref{lem:terminal}; in each trial use the zero-mode decoder with row one if $b=0$, or the one-mode decoder with copy one of each row if $b=1$; and return the combined bit of \cref{sec:amplification}. An incorrectly sized reply gives zero, and a trial that fails a check of \cref{sec:trial} has decoded bit zero. A restricted decoder first checks membership in its set and returns zero outside it.
\end{enumerate}
\end{construction}

The front string and terminal selectors of a cell form one chain of $h+1$ matrices: $h$ matrices from the front end and the shared terminal matrix of its row.

\subsection{One quantum trial and its two decoders}\label{sec:trial}

\Cref{con:posp} uses two independent rows $i=1,2$, each with two independent front ends $j=1,2$ for the same program, whose terminal selectors are encrypted under the same terminal matrix $A_i$ with projection $a_i$. The four cells use one ordinary hash key. At a public address, \cref{lem:terminal,lem:front} show that the four output matrices satisfy
\[
B_{ij}=A_iR_{ij}+E_{ij}+bG,\qquad b=f_z(x),\qquad\norm{E_{ij}}_\infty\le E_* .
\]
Each row is the scalar step of \cref{sec:scalar} with two matrices, and the two rows share the retained qubit. The honest decoder uses row one in mode zero and the first copy of each row in mode one; the other choices are used in the security proof. Within this subsection and the next, the observables predicted in modes zero and one are $Z$ and $X$ respectively (the final Clifford of \cref{sec:amplification} maps them to $X$ and $Y$).

Use the widths $L,L_0$, $U,U_0$ and the frequency cutoffs $T,T_0$ of \cref{sec:numerics}. Initialise a uniform superposition over a common bit $\alpha$ and independent
\[
s_i\in\Z_q^d,\qquad r_{ij}\in[L]_0^D,\qquad e_i\in[L_0]_0^M ,
\]
let $w$ denote the concatenation, and compute and measure $y=Fw$, where
\begin{equation}\label{eq:trial-image}
y_i=A_is_i+\sum_{j=1}^2B_{ij}r_{ij}+e_i+\alpha\Delta,\qquad i=1,2 .
\end{equation}
We use the product of the ambient groups, modulo two for $\alpha$ and modulo $q$ elsewhere; $F$ is additive because $2\Delta=0$. All widths are powers of two, so the uniform boxes are prepared exactly with Hadamards and zero padding.
\begin{enumerate}
\item Prepare $D$ independent uniform superpositions over mask inputs $v_k$ of the same type as $w$, with $U,U_0$ in place of $L,L_0$. Coherently compute $P_k=Fv_k$, $c=H(P)$ and $w'_k=v_k+c_kw$.
\item Clear the masks by subtracting $w'_k-c_kw$ in their ambient groups and uncompute $c$ from $P$, using reversible evaluation with cleanup of all temporary registers. Measure $(P,w')$ in the computational basis as part of the reply. Clear each $e_i$ by subtracting the value determined by \eqref{eq:trial-image} and the remaining registers; no copy of the errors is kept.
\item Measure $s_i$ and $r_{ij}$ in the Fourier bases and record the negatives of the frequency labels as $z_i$ and $t_{ij}$, with the convention $\ket{\chi_h}=q^{-a/2}\sum_{v\in\Z_q^a}e^{2\pi ih^\top v/q}\ket v$ in dimension $a$. Keep the qubit $\alpha$ and return $(y,P,w',z,t)$.
\end{enumerate}
Fields have fixed lengths in the ambient groups; noncanonical restricted responses fail their range checks, and an incorrectly sized trial has default bit zero. A value outside a mode-specific range is checked only in the mode that uses that field. All rules below are deterministic on every string of the prescribed length, and the reader obtains the true mode from the plaintext program or, at the compact interface, as an input.

\paragraph{Zero mode.} Recompute $c=H(P)$. For every $k$ require
\[
Fw'_k=P_k+c_ky,
\]
and require the $r$ and $e$ fields of $w'_k$ to lie in $[2U]_0$ and $[2U_0]_0$ coordinatewise; on failure return zero. Otherwise round $a_i^\top y_i$ in the selected row. For valid encodings of zero, applying $a_i^\top$ to row $i$ of $Fw'_k$ eliminates the $A_i$ terms, and the error products and the error field contribute at most $B_Z<q/8$ (\cref{lem:numerics}).
Thus both projections of every response lie strictly within $q/8$ of the centre given by the response's bit. Honest records pass by additivity and $L\le U$, $L_0\le U_0$. The original $y$ obeys the same bound with the original $\alpha$, so on a fixed measured $y$ every opening in the honest superposition has the same bit, and the computational prediction is exact.

\begin{lemma}[Agreement in zero mode]\label[lemma]{lem:agree-zero}
With the programmed hash and four valid encodings of zero, the zero-mode decoders of the two rows agree on every record.
\end{lemma}

\begin{proof}
Failed checks give the same default in both rows. Suppose a passing record gives different rounded bits, and consider a coordinate $k$. If $c_k=0$, then $P_k=Fw'_k$ and the response bound puts both projections of $P_k$ within $q/8$ of a common centre, so $g_k(P)=0$. If $c_k=1$ and $g_k(P)=0$, then the projections of $P_k$ are within $q/8$ of a common centre and those of $P_k+y$ are within $B_Z$ of a possibly different common centre; subtracting puts both projections of $y$ strictly within $q/4$ of the same centre, contradicting disagreement. Hence $g_k(P)=c_k$ for every $k$, i.e.\ $H(P)=c=g(P)$, contrary to \cref{lem:exclusion}.
\end{proof}

\paragraph{One mode.} Ignore $y,P,w'$. In each row seek $h_i\in\Z_q^M$ with
\begin{equation}\label{eq:one-mode}
\norm{h_i}_\infty\le T_0,\qquad A_i^\top h_i=z_i,\qquad\norm{t_{ij}-B_{ij}^\top h_i}_\infty\le T\quad(j=1,2),
\end{equation}
using the algorithm of the next lemma. If either row fails, return zero; otherwise return $h_{1,M}+h_{2,M}\bmod2$ (well defined since $q$ is even).

\begin{lemma}[Agreement in one mode]\label[lemma]{lem:agree-one}
In each row, one valid encoding of one with a known opening suffices to compute this rule exactly on every record; the second matrix of the row may be arbitrary. In particular every choice of a valid copy per row gives the same decoder.
\end{lemma}

\begin{proof}
For a valid copy $j$, every solution of \eqref{eq:one-mode} satisfies
\[
\bigl\|t_{ij}-R_{ij}^\top z_i-G^\top h_i\bigr\|_\infty=\bigl\|t_{ij}-B_{ij}^\top h_i+E_{ij}^\top h_i\bigr\|_\infty\le B_X=T+ME_*T_0<q/4
\]
(\cref{lem:numerics}),
because $A_i^\top h_i=z_i$ cancels the opening contribution. Recover the bits of each coordinate of $h_i$ from the least significant one: after recovering the low $a'$ bits as a residue $u$ (starting with $a'=0$, $u=0$), subtract $2^{\ell-1-a'}u$ from the corresponding entry of gadget block $\ell-1-a'$ of $t_{ij}-R_{ij}^\top z_i$ (blocks numbered from zero). Higher unknown bits beyond the next one are annihilated modulo $q$, so the remainder is within $B_X$ of the next bit times $q/2$, and rounding recovers it. This yields the only possible candidate; then check all of \eqref{eq:one-mode} explicitly, including the residual for the other public matrix. The predicate being solved does not depend on the copy used, so the same candidate or failure is obtained from every valid copy.
\end{proof}

\subsection{Preservation of the Fourier sign}\label{sec:fourier-sign}

\begin{lemma}[Single-trial prediction]\label[lemma]{lem:single-trial}
At every supported key and address, before trials are combined and bases changed, the error of predicting the $Z$ outcome of the retained qubit in mode zero is zero, and the error of predicting its $X$ outcome in mode one is at most $\eta_1\le1/4$. Both probabilities are over the trial and the final measurement.
\end{lemma}

\begin{proof}
The response bound gives the first claim. Fix a supported key and an address of mode one, condition on an image $y$ of positive probability and defer the measurement of the proof registers. For a fixed opening $w$ of $y$ let $\ket{\phi_w}$ be the normalised superposition of proof records $(P,w')$. For fixed $w$, distinct mask tuples give distinct records, since $P$ determines $c$ and $v_k=w'_k-c_kw$, so all amplitudes are equal and nonnegative.

\emph{The proof registers carry little information about the opening.} For openings $w,\tilde w$ of the same $y$, translate the masks by $\tilde v_k=v_k+c_k(w-\tilde w)$, with $c$ the challenge of the original masks. By additivity and the common image, $F\tilde v_k=Fv_k=P_k$, so the challenge and the responses $\tilde v_k+c_k\tilde w=w'_k$ are preserved. On tuples that stay inside the mask boxes the translation is injective, the inverse being the translation with the two openings exchanged. Unrestricted coordinates have no boundary. In each restricted coordinate the displacement is either zero or a fixed signed difference of magnitude less than $L$ or $L_0$; although the choice depends on all masks, the lost tuples of that coordinate lie in a single boundary strip of the corresponding width. There are $4D$ restricted opening coordinates and $2M$ restricted error coordinates per mask, so a union bound over the $D$ masks gives
\[
\braket{\phi_{\tilde w}}{\phi_w}\ge1-\beta,\qquad\beta=D\Bigl(\frac{4DL}U+\frac{2ML_0}{U_0}\Bigr).
\]
For fixed $y$ the remaining opening labels $(\alpha,s,r)$ are orthogonal for different $w$, since the erased errors are determined by them. Choose any opening $w_y$ of the image and replace every proof vector by $\ket{\phi_{w_y}}$: each individual squared difference is at most $2\beta$, by orthogonality the joint squared difference is their weighted average, and by \eqref{eq:pure-td} any prediction error changes by at most $\sqrt{2\beta}$, also after averaging over images. This is an analysis of the honest distribution and needs no efficient choice of $w_y$.

\emph{The remaining registers.} The one-mode prediction ignores both the proof and the image, so after the replacement we may discard the fixed proof of each image. Discarding $y$ then gives exactly the reduced state of $(\alpha,s,r)$ obtained from
\[
\frac1{\sqrt{\abs{\mathcal U}\abs{\mathcal E}}}\sum_{u\in\mathcal U,\ e\in\mathcal E}\ket u\ket{D(u)+e}
\]
by tracing out the second register, where $u=(\alpha,s,r)$ ranges over the box $\mathcal U$ of initial labels, $\mathcal E=[L_0]_0^{2M}$ and $D_i(u)=A_is_i+\sum_jB_{ij}r_{ij}+\alpha\Delta$: measuring the second register gives the law of $y$ and the uniform superposition of the labels consistent with $y$, which is \eqref{eq:trial-image} after reversible erasure of $e$. For the analysis, measure the second register in the Fourier basis instead, with outcome $h=(h_1,h_2)$. The amplitude of $u$ is the Fourier coefficient of the error box at $h$ times $\abs{\mathcal U}^{-1/2}$ and the phase
\[
\prod_{i=1}^2\exp\Bigl(-\frac{2\pi i}qh_i^\top\Bigl(A_is_i+\sum_jB_{ij}r_{ij}+\alpha\Delta\Bigr)\Bigr).
\]
So $h$ has the Fourier law of the error box, and conditional on $h$ the phase factors by register. The common qubit has $X$ sign $(-1)^{h_{1,M}+h_{2,M}}$, since $\Delta=(q/2)e_M$; the uniform registers $s_i$ yield exactly $z_i=A_i^\top h_i$ under the negative-label convention; and the residuals $t_{ij}-B_{ij}^\top h_i$ have the Fourier law of the width-$L$ boxes, up to reflection.

\emph{Tails.} For a width-$S$ interval in $\Z_q$ and a nonzero centred label $j$, the geometric sum gives
\[
\frac1{qS}\Bigl|\sum_{a=0}^{S-1}e^{-2\pi ija/q}\Bigr|^2\le\frac1{qS\sin^2(\pi j/q)}\le\frac q{4Sj^2},
\]
using $\abs{\sin(\pi j/q)}\ge2\abs j/q$ for $\abs j\le q/2$; summing both tails beyond an integer $T'\ge1$ costs at most $q/(2ST')$. There are $2M$ image frequencies and $4D$ residuals. Outside these tails all of \eqref{eq:one-mode} holds, so \cref{lem:agree-one} recovers the correct parity. Including the replacement of the proof, the one-trial error is at most $\sqrt{2\beta}+Mq/(L_0T_0)+2Dq/(LT)=\eta_1$, which is at most $1/4$ by \cref{lem:numerics}, for every supported key and address.
\end{proof}

\subsection{Amplification and change of bases}\label{sec:amplification}

Repeat the trial independently $\nrep$ times at the fixed key and address. Use each qubit $j=2,\dots,\nrep$ as the control of a CNOT into the first qubit, read these controls in $X$ with outcome bits $c_j$, and set $c_1=0$; append the $\nrep-1$ bits to the reply. Let $b^{\mathrm{pred}}_j$ be the decoded bit of trial $j$ in the prescribed mode. In mode zero output $\bigoplus_jb^{\mathrm{pred}}_j$, and in mode one the majority of $b^{\mathrm{pred}}_j\oplus c_j$. After combining and reading the controls, apply $\Had S^\dagger$ to the retained qubit, where $S=\diag(1,i)$.

\begin{lemma}[Per-key prediction]\label[lemma]{lem:amplified-helper}
The preparation and decoder of \cref{con:posp} have prediction error at most $e^{-\nrep/8}$ at every supported key and address, for the observables $O_0=X$ and $O_1=Y$.
\end{lemma}

\begin{proof}
In mode zero each trial qubit is in the computational state given by its exact prediction (\cref{lem:single-trial}), and the CNOTs leave the parity of these bits on the first qubit, undisturbed by the $X$ readouts of the product-state controls. In mode one let $o_j$ be the outcomes of hypothetical $X$ measurements before the CNOTs. Pulling the final observables back through the CNOTs shows that the joint law of the final $X$ outcome of the first qubit and of the controls is that of $o_1$ and $c_j=o_j\oplus o_1$. Hence $b^{\mathrm{pred}}_j\oplus c_j\oplus o_1=b^{\mathrm{pred}}_j\oplus o_j$, and the majority fails only if at least half of the independent trial predictions are wrong; with error probability at most $1/4$ each, \cref{lem:hoeffding} bounds this by $e^{-2\nrep(1/4)^2}=e^{-\nrep/8}$. Finally $\Had S^\dagger$ conjugates $Z$ to $X$ and $X$ to $Y$, so the predictions refer to the observables of \cref{def:posp}.
\end{proof}

\subsection{Switching the encrypted program}\label{sec:live}

Fix two descriptions $z,z'$ of length $p$ in the same layout, an efficiently recognisable set $S$ on which $f_z=f_{z'}$, and an efficient circuit for the common bit; fix all auxiliary data independently of the fresh coins of the challenged helper. A test receives the public data and may apply the restricted decoder of \cref{def:posp}, which returns zero outside $S$; its public evaluations are unrestricted, and in particular it may compute addresses from the public data.

\begin{lemma}[Live addresses]\label[lemma]{lem:live}
In this experiment, changing $z$ to $z'$ costs at most
\[
\xi=4\bigl(4\Gamma(2M)+2h\Gamma(M)+\Gamma(p)\bigr)
\]
in absolute acceptance gap, provided all resulting tests fit the size bound of \cref{ass:lwe}. With any front end of secret length $t$ and hiding gap $\epsfront$ in place of \cref{con:front}, the same proof gives $4\bigl(4\Gamma(2M)+2\Gamma(t)+\epsfront\bigr)$.
\end{lemma}

\begin{proof}
Change the four cells one at a time. At the endpoints of a single change all four cells are correct on $S$ and compute the common bit there, even if their descriptions differ. The restricted oracle always takes the mode from the common-mode circuit on $S$ and returns the default outside $S$. For a controlled coherent call, the reduction reversibly computes membership in $S$, the common mode and the selected decoder, XORs the resulting bit into the answer register subject to the control, and reverses every temporary computation. When two decoders agree as Boolean functions, the corresponding query unitaries are identical, even on entangled inputs.

Fix the cell $(i,j)$ being changed. During its change the simulated decoders use: in mode zero, the projection $a_{3-i}$ of the other row; in mode one, the front secret and terminal selector openings of the sibling cell $(i,3-j)$ and of one cell of row $3-i$. Consider the following hybrids, all with the same test and its full set of oracle calls.
\begin{enumerate}
\item[$\mathsf H_0$:] the old description in cell $(i,j)$, the ordinary hash, and the canonical decoders (row one in mode zero, copy one of each row in mode one).
\item[$\mathsf H_1$:] the programmed hash. The reduction knows both terminal projections and all cell secrets and simulates the decoders from public data and these secrets; by \cref{lem:exclusion} the cost is at most $\Gamma(2M)$.
\item[$\mathsf H_2$:] the zero-mode decoder reads row $3-i$, and the one-mode decoder uses cell $(i,3-j)$ and a cell of row $3-i$. On $S$ all four cells encode the common bit, so by \cref{lem:agree-zero} (programmed hash) and \cref{lem:agree-one} the restricted decoders agree as Boolean functions on every input; the cost is zero.
\item[$\mathsf H_3$:] the ordinary hash again, with the decoder choices of $\mathsf H_2$; cost at most $\Gamma(2M)$.
\item[$\mathsf H_4$:] the $t$ terminal selectors of cell $(i,j)$ are replaced by encryptions of zero under $A_i$. The ordinary hash and the chosen decoders use neither $a_i$ nor the challenged openings, and the terminal selectors of the sibling are generated from the supplied public matrix $A_i$ with independently chosen openings, which requires only the sibling's own front secret. By \cref{lem:plaintexts} the cost is at most $\Gamma(t)$.
\item[$\mathsf H_5$:] the front end of cell $(i,j)$ is run on $z'$. Its secret appears nowhere else in the experiment, since the terminal selectors of the cell encrypt zero, so a reduction that receives the front string generates all other data itself; the cost is at most $\epsfront$.
\item[$\mathsf H_6$:] the terminal selectors of cell $(i,j)$ encrypt its new front secret; cost at most $\Gamma(t)$ by \cref{lem:plaintexts}, under the same conditions as in $\mathsf H_4$.
\item[$\mathsf H_7$:] the programmed hash; cell $(i,j)$ now honestly evaluates $z'$, so all secrets are again known. Cost at most $\Gamma(2M)$.
\item[$\mathsf H_8$:] the canonical decoders. All four cells encode the common bit on $S$, so by \cref{lem:agree-zero,lem:agree-one} the restricted decoders agree exactly; cost zero.
\item[$\mathsf H_9$:] the ordinary hash; cost at most $\Gamma(2M)$.
\end{enumerate}
In $\mathsf H_4$ to $\mathsf H_6$ the matrix computed for cell $(i,j)$ may fail to encode a bit; it is evaluated literally in the zero-mode proof check and in both one-mode residual checks, which are public computations. In mode zero only the other row's projection is needed, and in mode one the surviving cells provide valid openings while \cref{lem:agree-one} allows the remaining matrix to be arbitrary. Each comparison runs the whole test once, so its simulation size includes all live calls, and the distinguishing gap is charged once per replacement. Summing over the four cells gives $4\bigl(4\Gamma(2M)+2\Gamma(t)+\epsfront\bigr)$. For \cref{con:front} we have $t=M$ and, by \cref{lem:front}, $\epsfront\le2(h-1)\Gamma(M)+\Gamma(p)$, so the total is
\[
4\bigl(4\Gamma(2M)+2h\Gamma(M)+\Gamma(p)\bigr)=\xi .\qedhere
\]
\end{proof}

\subsection{Compact local decoding and circuit sizes}\label{sec:compact}

\begin{lemma}[Compact local interface]\label[lemma]{lem:compact}
For every supported key and address, the local computation of \cref{con:posp}, given the canonical cache and the correct mode, returns exactly the full decoder's bit on every reply. Its running time and the lengths of the local key, the cache and the reply are polynomial in $d$ and $\nrep$, independently of the program depth, the description length and the address length.
\end{lemma}

\begin{proof}
Every program ends with a forced copy transition, which uses only the last column $v$ of the penultimate public ciphertext, even for a constant program; $\Cache$ keeps this column for each of the four evaluations, a total of $4M\ell$ bits. The compact secret includes the terminal projections and matrices, the preceding projections, their final-transition ciphertexts and the openings of those ciphertexts, and the public hash data. Given these data and a supplied $v$ for one copy, reconstruct the terminal branching program $\mathsf{BP}_v$ of \cref{lem:terminal}. At a leaf the opening is zero, and at an internal node with selector bit $b$, ciphertext $B$, opening $R_B$, child matrices $C_0,C_1$ and child openings $R_0,R_1$ the opening is $R_b+R_B\bin(C_1-C_0)$. All selector bits belong to the preceding projection and all selector openings come from the terminal encryptions, so this calculation never reads the opening of the ciphertext whose last column was $v$. Thus the supplied columns, the compact secret, the correct mode and the reply suffice for the full decoder in time polynomial in $d,\nrep$. On arbitrary supplied columns the same literal calculation is used, and a trial that fails a check has bit zero as in \cref{sec:trial}; on canonical columns the reconstructed matrices and openings agree node by node with the full public and private evaluation, and the hash is the same public computation, so the outputs agree bitwise even when a reply fails one of the checks.

A direct count gives a local key of $(3Md+6M^2D+4MdD)\ell+6M$ bits beyond $d,\nrep$: two terminal matrices and the hash matrix contribute $3Md$ residues, the $4M$ terminal ciphertexts and $2M$ hash ciphertexts contribute $6M^2D$ residues, the terminal openings contribute $4MdD$ residues, and six projection vectors contribute $6M$ bits. The cache has $4M\ell$ bits and the reply $\nrep R_1+\nrep-1$ bits with $R_1$ as in \cref{sec:osp}. Each copy uses one projection program in the local computation, and its size, the $D$ hash computations and the checks and recovery steps per trial are polynomial in $d$; repetition adds a factor $O(\nrep)$.
\end{proof}

\begin{remark}[A smaller private key]\label[remark]{rem:smaller-key}
The full decoder of \cref{con:posp} reads only $z$, the terminal projection $a_1$, the front secrets $s_{11},s_{21}$ and the openings of the terminal selectors of these two cells, besides $\pk$: by \cref{lem:terminal} the four matrices and the two openings it uses are functions of these data and the cache. Retaining only them takes $p+3M+2MdD\ell$ bits beyond $\pk$, instead of $K_{\mathrm{row}}$ (\cref{sec:osp}). The reductions in the proof of \cref{lem:live} generate all keys themselves and may keep all coins, so this changes no statement.
\end{remark}

\paragraph{Use in later programs.} The local decoder needs only the cache, the mode, the reply and a compact secret. A hidden program that is generated later can therefore decode earlier helpers by an ordinary Boolean computation on their compact secrets, supplied replies and caches, while a separate public pass evaluates the earlier encrypted programs to compute the canonical caches; no encrypted evaluation is nested inside another hidden program, and the sizes of the hidden programs satisfy no recurrence. If $U(d,\nrep)$ bounds the combined length of a compact secret, a cache and a reply together with the cost of the local decoder, then by the count above $U$ is a fixed polynomial in $d$ and $\nrep$. This allows, for example, hidden bases that depend on the decoded outcomes of earlier helpers.

\begin{proof}[Proof of \cref{thm:posp}]
Apply \cref{con:posp}. \Cref{lem:amplified-helper,lem:compact} prove per-key prediction and compactness, and \cref{lem:live} gives the hiding gap with $\Gamma(c)$ from \cref{lem:plaintexts} and $2\rho=2^{-2d}$. The simulated test includes the descriptions, the agreement predicate, the common-mode circuit, all restricted decoder calls and the final decision. If the test makes $Q$ calls, one replacement needs a single simulation of the test and at most $Q$ computations and uncomputations of the restricted decoder; all additional work is polynomial in the layout and local parameters per invocation and for key generation, and each resulting circuit, including advice, must fit $2^{d^\delta}$. The advantage bound involves no factor that counts addresses or calls. There are $4h+2$ distinct chain matrices and one hash matrix; each address evaluation uses the prescribed transitions with the polynomial-size projection programs of \cref{sec:encrypted-evaluation}; and the quantum preparation uses reversible arithmetic, exact Hadamards and Fourier transforms over powers of two, realisable by Hadamards, controlled phase rotations and swaps with $O(\ell^2)$ gates per residue. This proves polynomial cost and gives the inputs to the length and precision estimates of \cref{sec:osp}.
\end{proof}

\section{Private Commuting Pauli Measurements}\label{sec:pcpm}

A private commuting Pauli measurement (PCPM) obtains all the signs of a commuting list of Paulis from a single classical record. The prover knows the public layout; only the verifier knows which list is read. The critical property is that one stabilizer-positive functional explains the answers to \emph{every} list, including lists that the intended application never asks. This is not a commitment to a quantum state in the sense of Gunn, Kalai, Natarajan and Vill\'anyi \cite{GKNV25}, where a classical commitment is later opened qubit by qubit in the standard or Hadamard basis: here the verifier encodes the hidden list in its public key, one record fixes all requested signs at once, and the comparison operator may have negative eigenvalues. \Cref{def:spcpm} asks for joint sign vectors, multiplicativity on every record and simultaneous domination of all joint events by one functional.

\subsection{The static interface}

\begin{definition}[Static PCPM]\label[definition]{def:spcpm}
A public layout fixes the security parameters, the number $m\ge1$ of measured qubits, a polynomial bound $k_{\max}\ge m$ on list lengths, and the lengths of the public key and of the classical record. An \emph{admissible question} is any list $C$ of at most $k_{\max}$ commuting Hermitian Paulis on $m$ qubits, including singletons, dependent lists and entangling lists. The scheme consists of polynomial-time algorithms
\[
(\pk,\vk)\leftarrow\Gen(\Lay,C),\qquad\pi\leftarrow\Prove(\pk,\rho),\qquad V=\Read(\vk,\pi),
\]
where the verifier generates $(\pk,\vk)$ using classical randomness and keeps $C$ private, the quantum prover acts on one prescribed $m$-qubit input $\rho$, and the deterministic classical reader returns $\abs{C}$ signs. The verifier publishes $\pk$ and retains $\vk$, which includes a copy of $\pk$. For the total readout of this definition, a malformed exterior encoding is replaced by the all-zero record of the prescribed length (an application may first reject it). The errors $(\epshide,\epsilon_c,\epsilon_d)$ at size budget $T$ must satisfy:
\begin{enumerate}
\item \emph{Hiding.} For any two admissible lists $C_0,C_1$, even of different unpadded lengths, and every size-$T$ test, the laws of $\pk$ generated for $C_0$ and for $C_1$ are $\epshide$-indistinguishable. The test may know both lists.
\item \emph{Completeness.} For every $C$, every supported key pair and every $\rho$ independent of the fresh execution of the honest prover, the law of $\Read(\vk,\Prove(\pk,\rho))$ is within total variation $\epsilon_c$ of $(\Tr(\rho\Pi_{C,v}))_v$.
\item \emph{Consistency.} At every supported key and on every record, $V$ extends to a multiplicative sign assignment $R$ on the group generated by $C$ and $-I$, with $R(-I)=-1$.
\item \emph{Domination.} For every size-$T$ prover $\mathcal A$ there is one $W\in\Lam_m$ such that for every admissible $C$ and every $v$,
\[
\Pr_{(\pk,\vk)\leftarrow\Gen(\Lay,C),\ \mathcal A}\bigl[\Read(\vk,\mathcal A(\pk))=v\bigr]\le(1+\epsilon_d)\Tr(W\Pi_{C,v}).
\]
The same $W$ must work for all questions, even in applications that ask only product questions. No extraction algorithm is required.
\end{enumerate}
\end{definition}

\subsection{A binary mask and a sign rule}\label{sec:mask}

For a label $s=(s_X,s_Z)\in\F_2^{2m}$ put $Js=(s_Z,0)$. On $m$ data qubits followed by $m$ additional qubits prepared in $\ket+$, the \emph{enlarged operator} $\zeta X^sZ^{Js}$ acts as $P=\zeta X^{s_X}Z^{s_Z}$ on the data and as $X^{s_Z}$ on the additional qubits, hence as $P$ on the data whenever the additional qubits are in $\ket{+}^{\otimes m}$. If $L$ is the span of the labels of a commuting list, then $s\cdot Js'=s_X\cdot s'_Z=s'_X\cdot s_Z=s'\cdot Js$ for all $s,s'\in L$.

Let $\Net\in\F_2^{N\times2m}$ have as rows $a_1^\top,\dots,a_N^\top$ the $N=\sum_{j=1}^3\binom{2m}{j}$ distinct nonzero binary vectors of weight at most three, in lexicographic order. For $b\in\F_2^N$ put
\[
\Tsym_b=\Net^\top\diag(b)\Net=\sum_{j}b_ja_ja_j^\top .
\]

\paragraph{Symmetric extension.} Given a commuting list with label span $L$, compute a symmetric $\Tsym$ with $\Tsym s=Js$ for all $s\in L$ as follows. Scan the labels of the list and then the standard basis, retaining a vector exactly when it increases the span; this gives a basis $u_1,\dots,u_{2m}$ whose first $\dim L$ elements span $L$. Prescribe $u_r^\top\Tsym u_v=u_r^\top Ju_v$ for all $r$ and all $v\le\dim L$, prescribe the transposed entries by symmetry (these agree on $L\times L$ by the identity above), and set the remaining entries to zero. Then $\Tsym u_v=Ju_v$ for $v\le\dim L$, as required. This \emph{fixed extension rule} is deterministic.

\paragraph{The mask.} For $\gamma\in\{0,1\}^{\binom{2m}{3}}$ define $\Mask(\Tsym,\gamma)$ as the solution $b$ of
\begin{equation}\label{eq:mask}
\Tsym_b=\Tsym
\end{equation}
whose weight-three coordinates are given by $\gamma$ in order. Every off-diagonal entry of \eqref{eq:mask} then determines the unique remaining weight-two coordinate, and every diagonal entry determines the weight-one coordinate. This is a bijection between free strings and solutions, so a uniform $\gamma$ gives a uniform solution.

\begin{construction}[Static PCPM from two-message OSP]\label[construction]{con:spcpm}
Use $N$ copies of the OSP of \cref{def:osp} with modes $O_0=X$ and $O_1=Y$, with public and reply fields padded to fixed common lengths and total deterministic local decoding.
\begin{enumerate}
\item $\Gen(\Lay,C)$: compute $L$ and $\Tsym$, sample a uniform $\gamma$ and set $b=\Mask(\Tsym,\gamma)$. For each row $j$ run the OSP sender on $b_j$ with independent coins, obtaining $(p_j,k_j)$. Publish $\pk=(\Lay,(p_j)_j)$ and keep $\vk=(\pk,C,b,(k_j)_j)$.
\item $\Prove(\pk,\rho)$: append $m$ qubits in $\ket+$ to $\rho$. Run the OSP receiver independently on each $p_j$, obtaining a reply $t_j$ and a target qubit. With the $2m$ enlarged data wires as controls, apply a CNOT for every nonzero entry of $\Net$, implementing $\ket y\ket w\mapsto\ket y\ket{w+\Net y}$. Measure the controls in the $X$ basis and the targets in the $Z$ basis, with outcome bits $p\in\F_2^{2m}$ and $z\in\F_2^N$ (bit zero meaning sign $+1$). Send $\pi=((t_j)_j,p,z)$.
\item $\Read(\vk,\pi)$: apply the exterior convention, decode $l_j=\Dec(k_j,t_j)$ for each $j$, and for each $P=\zeta X^{s_X}Z^{s_Z}$ in $C$ with label $s$ return
\begin{equation}\label{eq:sign}
u=\Net s,\qquad v_P=b\odot u,\qquad R(P)=\zeta\, i^{\abs{v_P}}(-1)^{s\cdot p+v_P\cdot z+u\cdot l}.
\end{equation}
The same formula defines $R(P)$ for every Hermitian Pauli whose label lies in $L$.
\end{enumerate}
Row $j$ is \emph{active} for $s$ if $u_j=a_j\cdot s=1$; only the decoded bits of active rows enter $R(P)$. The decoders are total, so every reply is decoded; the reader performs no global validity test of inactive replies.
\end{construction}

\begin{lemma}[Three properties of the mask]\label[lemma]{lem:mask}
Let $b=\Mask(\Tsym,\gamma)$ for a commuting list with label span $L$.
\begin{enumerate}
\item (Consistency) On every record, \eqref{eq:sign} is a multiplicative sign assignment on the group generated by the list and $-I$, with $R(\pm I)=\pm1$, and $\Pi_{C,R(C)}\ne0$.
\item (Born law) If every helper qubit is in the eigenstate of $O_{b_j}$ with eigenvalue $(-1)^{l_j}$, the signs returned for the list have exactly the joint law $(\Tr(\rho\Pi_{C,v}))_v$.
\item (Locality) For every fixed $s\in L$, the active coordinates of $b$ are uniform among the solutions of $\sum_{j:a_j\cdot s=1}b_ja_j=Js$. In particular this marginal depends only on $s$, not on the rest of the list or on the extension.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Consistency.} Reality: $\abs{v_P}\bmod2=\sum_jb_j(a_j\cdot s)^2=s^\top\Tsym_bs=s^\top Js=s_X\cdot s_Z$, and $\zeta^2=(-1)^{s_X\cdot s_Z}$, so $R(P)^2=1$. For $s,s'\in L$ we have $v_P\cdot v_{P'}=s^\top\Tsym_bs'=s^\top Js'=s_X\cdot s'_Z$, which equals $s_Z\cdot s'_X$ by commutation. The integer weight of $v_P\oplus v_{P'}$ is $\abs{v_P}+\abs{v_{P'}}-2\abs{v_P\odot v_{P'}}$, so $i^{\abs{v_P\oplus v_{P'}}}=i^{\abs{v_P}+\abs{v_{P'}}}(-1)^{s_Z\cdot s'_X}$; this factor cancels the sign $(-1)^{s_Z\cdot s'_X}$ produced by writing $PP'$ in the form $\zeta''X^{s_X+s'_X}Z^{s_Z+s'_Z}$. The exponents of $-1$ in \eqref{eq:sign} are additive, so $R(PP')=R(P)R(P')$, and $R(\pm I)=\pm1$ directly. Choosing independent generators of the list, the joint projector with their inferred signs has positive rank by \cref{lem:rank}, and every other element has the eigenvalue predicted by multiplicativity on its range, so $\Pi_{C,R(C)}\ne0$.

\emph{Born law.} Pulling the measured observable $X^s\otimes Z^{v_P}$ (on controls and targets) back through the CNOT network gives
\[
X^sZ^{\Net^\top v_P}\otimes X^{u}Z^{v_P}=X^sZ^{Js}\otimes X^uZ^{v_P},
\]
because $\Net^\top v_P=\sum_jb_j(a_j\cdot s)a_j=\Tsym_bs=Js$. With the scalar of \eqref{eq:sign}, the observable whose eigenvalue is reported as $R(P)$ is the enlarged Pauli tensored with $\prod_{j:u_j=1}(-1)^{l_j}O^{(j)}_{b_j}$, where $O_0=X$ and $O_1=Y=iXZ$. On the indicated helper eigenstates and on $\ket+^{\otimes m}$ this acts as $P$ on the data. All these observables commute, so the joint law of the reported signs is the joint Born law of the list on $\rho$.

\emph{Locality.} Multiplying \eqref{eq:mask} by $s$ gives the stated constraint on the active coordinates. Conversely, fix an assignment of the active coordinates satisfying it and let $D=\Tsym-\sum_{j\text{ active}}b_ja_ja_j^\top$; then $D$ is symmetric and $Ds=Js-Js=0$. We claim that the rank-one forms $a_ja_j^\top$ of the inactive rows span all symmetric matrices that annihilate $s$. Then the inactive completions of any admissible active assignment form a coset of the kernel of the linear map $b_{\mathrm{inactive}}\mapsto\sum_{j\text{ inactive}}b_ja_ja_j^\top$, so every admissible active assignment has the same number of completions, which proves uniformity. If $s=0$, all rows are inactive and the claim follows from the fact that the matrices $e_je_j^\top$ and $(e_j+e_k)(e_j+e_k)^\top$ span all symmetric matrices over $\F_2$ (the latter minus the two diagonal forms gives the symmetric off-diagonal pair). If $s\ne0$, pick $i$ with $s_i=1$ and put $z_j=e_j+s_je_i$ for $j\ne i$; these form a basis of $s^\perp$, the columns of a matrix $Z_0$ with a left inverse $H$. A symmetric $D$ with $Ds=0$ has all columns in $s^\perp$, so $D=Z_0HD=Z_0(HDH^\top)Z_0^\top$ with $HDH^\top$ symmetric. Expanding $HDH^\top$ in the spanning forms above writes $D$ as a sum of forms $z_jz_j^\top$ and $(z_j+z_k)(z_j+z_k)^\top$. The vectors $z_j$ and $z_j+z_k$ are nonzero, orthogonal to $s$ and of weight at most three, so they are inactive rows of $\Net$.
\end{proof}

\subsection{Comparison with one functional}\label{sec:pcpm-comparison}

The following lemma is the heart of the domination arguments. We state it abstractly so that it applies to the static scheme and to the QMA verifier of \cref{sec:qma}.

\begin{definition}[Comparison family]\label[definition]{def:comparison-family}
A \emph{comparison family} consists of an experiment $\mathsf{Exp}(b)$ for every mode vector $b\in\F_2^N$ and an event $\mathsf B$. Each experiment runs a fixed prover and produces a record that contains control bits $p\in\F_2^{2m}$, target bits $z\in\F_2^N$ and, for every row $j$, a decoded bit $l_j$; the event $\mathsf B$ and the bits $p,z$ are functions of the public part of the record (no secret validity checks). For a Pauli $P$, $R(P)$ is computed from $(b,p,z,l)$ by \eqref{eq:sign}. The family satisfies the \emph{comparison hypothesis with gap $\xi$} if for every $j$, all $b,b'$ that differ only in coordinate $j$, and every test of the polynomial size used below that reads the public part of the record and the bits $(l_{j'})_{j'\ne j}$ and may have $b,b'$ hardwired, the acceptance probabilities in $\mathsf{Exp}(b)$ and $\mathsf{Exp}(b')$ differ by at most $\xi$.
\end{definition}

For a commuting list $C$ let $\mathsf{Exp}_C$ denote $\mathsf{Exp}(\Mask(\Tsym,\gamma))$ for a uniform $\gamma$ sampled after an arbitrary symmetric extension $\Tsym$ of $C$ has been fixed (the extension may vary between questions); probabilities in $\mathsf{Exp}_C$ include $\gamma$.

\begin{lemma}[Weighted static comparison]\label[lemma]{lem:static-comparison}
Let $(\mathsf{Exp}(b))_b$ and $\mathsf B$ form a comparison family with gap $\xi$, put $\tau=2N\xi$ and $p_{\mathsf B}=\Pr_{\mathsf{Exp}(0)}[\mathsf B]$. There is a single $W\in\Lam_m^+$ with $\Tr W=p_{\mathsf B}+2^m\tau$ such that for every commuting list $C$ and every $v$,
\[
0\le\Tr(W\Pi_{C,v})-\Pr_{\mathsf{Exp}_C}\bigl[\mathsf B,\ R(C)=v\bigr]\le(1+\rank\Pi_{C,v})\tau ,
\]
and both sides vanish when $\Pi_{C,v}=0$. The operator $W$ is defined from the singleton experiments $\mathsf{Exp}_{(P)}$ and $\mathsf{Exp}(0)$ alone.
\end{lemma}

\begin{proof}
For every unsigned tensor Pauli $P\in\{I,X,Y,Z\}^{\otimes m}$ let $\alpha_P$ be the mean of $\ind_{\mathsf B}R(P)$ in $\mathsf{Exp}_{(P)}$, except that $\alpha_I=p_{\mathsf B}$; extend by $\alpha_{-P}=-\alpha_P$. On a record outside $\mathsf B$ the statistic is zero.

\emph{Means are approximately list-independent.} Let $C$ be a list whose label span contains the label $s$ of $P\ne I$. By \cref{lem:mask}(3) the active coordinates (for $s$) of the masks in $\mathsf{Exp}_C$ and $\mathsf{Exp}_{(P)}$ have the same law. Couple the two experiments by sampling these active coordinates once and then completing each mask independently according to its conditional law. For a fixed coupled pair $(b,b')$, the two masks differ only in inactive coordinates; change them one at a time. The statistic $\ind_{\mathsf B}R(P)\in\{-1,0,1\}$ depends only on the public part of the record and on the decoded bits of active rows, which are never changed, so the Boolean test of mean $(1+\ind_{\mathsf B}R(P))/2$ satisfies the comparison hypothesis at every step. Summing over at most $N$ steps and averaging over the coupling, the means of $\ind_{\mathsf B}R(P)$ in $\mathsf{Exp}_C$ and $\mathsf{Exp}_{(P)}$ differ by at most $2N\xi=\tau$. For $P=I$ the statistic is $\ind_{\mathsf B}$, which reads no decoded bit, so changing all $N$ coordinates to zero shows $\abs{\Pr_{\mathsf{Exp}_C}[\mathsf B]-p_{\mathsf B}}\le N\xi\le\tau$. Since $R(-P)=-R(P)$ by \cref{lem:mask}(1), the same bounds hold for signed Paulis.

\emph{One operator.} Put $Q=2^{-m}\sum_P\alpha_PP$; by orthogonality $\Tr(QP)=\alpha_P$ and $\Tr Q=p_{\mathsf B}$. For $C=(C_1,\dots,C_k)$ and $v$, expand
{\ifllncs\small\fi
\[
\Pi_{C,v}=2^{-k}\sum_{S\subseteq[k]}\Bigl(\prod_{i\in S}v_i\Bigr)\prod_{i\in S}C_i ,\qquad
\ind[R(C)=v]=2^{-k}\sum_{S\subseteq[k]}\Bigl(\prod_{i\in S}v_i\Bigr)R\Bigl(\prod_{i\in S}C_i\Bigr),
\]}
where the second identity uses multiplicativity (\cref{lem:mask}(1)) for the mask of $\mathsf{Exp}_C$. Each product $\prod_{i\in S}C_i$ is $\pm$ an unsigned Pauli whose label lies in the span of $C$, so by the previous paragraph each of the $2^k$ terms of $\Tr(Q\Pi_{C,v})$ differs from the corresponding term of $\Pr_{\mathsf{Exp}_C}[\mathsf B,R(C)=v]$ by at most $2^{-k}\tau$. Hence the two quantities differ by at most $\tau$. Each comparison uses one efficient test per fixed product (its description has $2m$ label bits and a phase); no test computes the expansion.

\emph{Positivity.} Put $W=Q+\tau I$. A nonzero joint projector has rank at least one, so $\Tr(W\Pi_{C,v})=\Tr(Q\Pi_{C,v})+\tau\rank\Pi_{C,v}$ gives both inequalities. If $\Pi_{C,v}=0$, the event $R(C)=v$ is impossible by \cref{lem:mask}(1), so both sides vanish. Hence $W$ is nonnegative on every joint projector, i.e.\ $W\in\Lam^+_m$, and $\Tr W=p_{\mathsf B}+2^m\tau$. All the means $\alpha_P$ were fixed before $C$ was chosen, so a single operator works throughout.
\end{proof}

\begin{theorem}[Static PCPM from two-message OSP]\label[theorem]{thm:spcpm}
Suppose the OSP has per-key prediction error $\eta$ and hiding gap $\xi$ at the size of the reductions below. Then \cref{con:spcpm} satisfies \cref{def:spcpm} with
\[
\epshide\le N\xi,\qquad \epsilon_c\le N\eta,\qquad \epsilon_d\le2^{m+1}N\xi .
\]
With only key-averaged OSP correctness, the completeness bound holds averaged over keys for inputs independent of the keys. The dimension factor in $\epsilon_d$ requires quantitative hiding when $m$ grows.
\end{theorem}

\begin{proof}
\emph{Consistency} is \cref{lem:mask}(1) together with the fixed exterior convention.

\emph{Hiding.} Fix the masks sampled for two questions and switch the $N$ public messages one at a time; each switch costs $\xi$. Average over the masks.

\emph{Domination.} For a fixed prover, $\mathsf{Exp}(b)$ (the scheme run with OSP senders on the modes $b$) together with the certain event $\mathsf B$ (the exterior convention always yields a record of legal length) is a comparison family with gap $\xi$: a test as in \cref{def:comparison-family} is converted into an OSP distinguisher that generates all other senders itself, embeds the challenge public message as row $j$, runs the prover and decodes every row $j'\ne j$ with its own keys. \Cref{lem:static-comparison} gives $W'\in\Lam^+_m$ with $\Tr W'=1+2^m\tau$ and $\Pr[\Read=v]\le\Tr(W'\Pi_{C,v})$; put $W=W'/(1+2^m\tau)$ and $\epsilon_d=2^m\tau=2^{m+1}N\xi$.

\emph{Completeness.} Fix a key pair and the replies $t$, hence the decoded bits $l$. By the Born-law calculation, each reported sign is the outcome of an observable that acts on helper $j$ either trivially or as $(-1)^{l_j}O^{(j)}_{b_j}$, so every helper observable $O^{(j)}_{b_j}$ commutes with all of them. Measuring all helper observables first therefore leaves the joint law of the reported signs unchanged. By per-key prediction and independence of the fresh helper executions, the probability that some outcome differs from its prediction is at most $N\eta$. Conditional on the replies and on all predictions being correct, the data are still in state $\rho$ and every helper is in the indicated eigenstate, so the signs have exactly the Born law by \cref{lem:mask}(2). Hence the total variation distance is at most $N\eta$; averaging gives the key-averaged version.
\end{proof}

\paragraph{Work and security budget.} If the OSP public, additional private and reply lengths are $P_0,K_0,R_0$ and its sender uses $b_0$ random bits, the public data beyond the layout occupy $NP_0$ bits, the private fields beyond them have length $\abs{\enc(C)}+N+NK_0$ for a fixed padded encoding of lists, and the proof and generation tapes have lengths $NR_0+2m+N$ and $\binom{2m}3+Nb_0$. Key generation uses binary linear algebra and $N$ sender calls. The honest prover adds at most $3N$ CNOTs, $m$ plus states and $2m+N$ readouts to its $N$ helper calls, and reading $k$ signs takes $N$ decodings and $O(k(N+m))$ bit operations using sparse rows and phases accumulated modulo four. Each hiding reduction at size $T$ uses one circuit of size $T$, at most $N-1$ other sender executions, at most $N-1$ local decodings, two hardwired masks and one sign test; the remaining work is polynomial in $m$, $k_{\max}$ and the message lengths. Neither the $N$ hybrids nor the projector expansion multiply $T$.

\begin{remark}[Relation to ordinary OSP]\label[remark]{rem:spcpm-osp}
Conversely, a static PCPM that hides the one-qubit questions $X$ and $Z$ realises two-message OSP in the real bases \cite{BK24}: the sender generates the public message for its chosen question, the receiver prepares an EPR pair, proves on the first half and keeps the second, and the sender reads the sign. Measuring the retained half in the chosen basis commutes with the proving operation and prepares the corresponding eigenstate on the first half with a uniform sign, so the prediction error is at most the measurement error, and public hiding gives basis hiding. The forward reduction to $m$ qubits above incurs the dimension-dependent loss $2^m$.
\end{remark}

\section{A Three-Qubit Test and a Clifford Average}\label{sec:triple}

The QMA verifier asks for a three-qubit resource, the $\CCZ$ magic state, and uses six tested triples to bound the score of a calculation with one Toffoli gate (\cref{sec:qma}). The identities below are versions of magic-state injection by gate teleportation \cite{GC99,BK05} and of the twirl of \cite{BK05}, written so that they remain valid on stabilizer-positive functionals.

Write $p(z)=z_1z_2z_3$ over $\F_2$, let $U=\CCZ$ act by the phase $(-1)^{p(z)}$, and put
\[
\ket{\cczk}=U\ket{+++},\qquad\ket{\cczk_e}=Z^e\ket{\cczk},\qquad\Mg_e=\proj{\cczk_e},\qquad\Mg=\Mg_0 ,
\]
for $e\in\F_2^3$, where a bit vector exponent selects the sites of a tensor Pauli. For $u\in\F_2^3$ let $K_u=UX^uU$.

\paragraph{The triple test.} Choose a direction $u\in\F_2^3$ uniformly. If $u=0$, measure all three wires in $Z$ and pass. If $u\ne0$, measure the commuting Paulis $X^u,Z^{r_1},Z^{r_2}$ for a fixed basis $r_1,r_2$ of $u^\perp$. The two $Z$ signs determine the pair $\{z,z+u\}$; multiply the $X^u$ sign by $(-1)^{p(z)+p(z+u)}$, which is constant on the pair, and pass exactly when the result is positive. On the pair, $K_u\ket z=(-1)^{p(z)+p(z+u)}\ket{z+u}$, so the reported result is a measurement of $K_u$. A Clifford implementation maps $\ket z\mapsto\ket{w\cdot z,r_1\cdot z,r_2\cdot z}$ for a fixed $w$ with $w\cdot u=1$, applies $\Had$ to the first wire and reads all wires in $Z$; the change of coordinates is invertible and maps $X^u$ to $X$ on the first wire. Every direction accepts $\ket{\cczk}$ with certainty, since $K_u\ket{\cczk}=UX^u\ket{+++}=\ket{\cczk}$. Since $\sum_uX^u=8\proj{+++}$, the average pass and fail effects are
\begin{equation}\label{eq:EF}
E=\tfrac18\sum_u\tfrac{I+K_u}2=\tfrac12(I+\Mg),\qquad F=\tfrac12(I-\Mg).
\end{equation}

\begin{lemma}[Clifford average on a triple]\label[lemma]{lem:twirl}
Let $L_G\ket z=\ket{Gz}$. The channel $\mathcal T$ that conjugates first by $K_u$ and then by $UL_GU$, for independent uniform $u\in\F_2^3$ and $G\in\GL(3,2)$, is a mixture of Clifford conjugations. The operators $\sigma_-=(I-\Mg)/7$ and $\sigma_+=\mathcal T(\proj{0{+}{+}})$ are mixtures of stabilizer states, $\sigma_+=(\Mg+\sigma_-)/2$, and for every operator $B$ on a triple
\begin{align}
\mathcal T(B)&=\Mg\Tr(\Mg B)+\sigma_-\Tr((I-\Mg)B)=\Mg\Tr(EB)+(2\sigma_--\Mg)\Tr(FB),\label{eq:twirl}\\
\Mg\Tr(EB)&=\mathcal T(B)+(2\sigma_+-3\sigma_-)\Tr(FB).\label{eq:inverse-twirl}
\end{align}
All three identities hold with the identity channel on an arbitrary reference adjoined.
\end{lemma}

\begin{proof}
\emph{Clifford.} $K_u\ket z=(-1)^{p(z)+p(z+u)}\ket{z+u}$ and the exponent has degree at most two. For $UL_GU\ket z=(-1)^{p(z)+p(Gz)}\ket{Gz}$: in the multilinear polynomial $p(Gz)=\prod_i(\sum_jG_{ij}z_j)$ only products of three distinct variables contribute to the cubic coefficient, which is $\sum_\sigma\prod_iG_{i\sigma(i)}=\det G=1$ over $\F_2$; so $p(Gz)+p(z)$ has degree at most two. Phases of degree at most two are products of $Z$ and $\CZ$ (up to a global sign) and the affine permutations use $X$, $\CNOT$ and swaps.

\emph{Average.} The basis $\ket{\cczk_e}=U\Had^{\otimes3}\ket e$ diagonalises $K_u$ with eigenvalues $(-1)^{u\cdot e}$, so averaging over $u$ kills every off-diagonal matrix unit in this basis. The second conjugation permutes the labels: $UL_GU\ket{\cczk_e}=\ket{\cczk_{G^{-\top}e}}$, since $L_G\Had^{\otimes3}\ket e=\Had^{\otimes3}\ket{G^{-\top}e}$. The label $0$ is fixed and the seven nonzero labels form one orbit, so $\mathcal T(B)=\Mg\Tr(\Mg B)+\frac17\sum_{e\ne0}\Mg_e\Tr((I-\Mg)B)$, which is the first identity because $\sum_{e\ne0}\Mg_e=I-\Mg$. Substituting $\Mg=E-F$ and $I-\Mg=2F$ gives the second form.

\emph{Stabilizer mixtures.} Each failure outcome of the triple test is a joint outcome of three independent commuting Paulis on three qubits, hence a rank-one stabilizer projector by \cref{lem:rank}; so $F$ is a nonnegative combination of stabilizer states and $\sigma_-=F/\Tr F$ is a stabilizer mixture. The channel $\mathcal T$ maps the stabilizer state $\proj{0{+}{+}}$ to a stabilizer mixture. Since $\abs{\braket{\cczk}{0{+}{+}}}^2=\abs{\braket{+++}{0{+}{+}}}^2=1/2$, the first identity gives $\sigma_+=(\Mg+\sigma_-)/2$, i.e.\ $\Mg=2\sigma_+-\sigma_-$, and substituting this into the second form of \eqref{eq:twirl} gives \eqref{eq:inverse-twirl}. Expanding the triple register in matrix units proves the versions with a reference.
\end{proof}

\begin{lemma}[Injection]\label[lemma]{lem:injection}
Apply three CNOTs from three data wires to the corresponding wires of a triple in state $\ket{\cczk_e}$, measure the triple in $Z$ with result $y$, and apply the Clifford phase $(-1)^{p(y+z)+p(z)}$ to every data basis vector $\ket z$. The branch operator on the data is $2^{-3/2}(-1)^{e\cdot y}Z^eU$. In particular, for $e=0$ the eight corrected branches implement $\CCZ$ exactly, and conjugating the target by Hadamards implements a Toffoli gate.
\end{lemma}

\begin{proof}
Since $\ket{\cczk_e}=2^{-3/2}\sum_w(-1)^{p(w)+e\cdot w}\ket w$, after the CNOTs the outcome $y$ corresponds to $w=y+z$, with amplitude $2^{-3/2}(-1)^{p(y+z)+e\cdot(y+z)}$ on $\ket z$. Multiplying by the correction gives $2^{-3/2}(-1)^{e\cdot y}(-1)^{e\cdot z+p(z)}$, as claimed. For fixed $y$ the correction has degree at most two in $z$, hence is Clifford.
\end{proof}

\section{Reusable QMA Verification with Coherent Access}\label{sec:qma}

The private question consists of one history test per block and independent three-qubit tests, all on disjoint registers, and the verifier only reads commuting Pauli signs. The difficulty is to obtain a soundness gap on the whole set $\Lam_m$ of pseudo-states. We first derive the ordinary spectral gap of the history test and then justify taking high powers of the test inside a signed calculation on a pseudo-state.

\begin{theorem}[Reusable QMA argument]\label[theorem]{thm:qma}
Under \cref{ass:lwe}, every QMA promise problem has a private non-interactive verification scheme with statement-independent key generation by the classical verifier, a QPT prover that sends one classical message, and a deterministic stateless private verifier, in the model of \cref{def:decision-game}. For all $\lambda$ at least a threshold that depends only on $\delta$, $d_{\mathrm{LWE}}$, the QMA verifier and the fixed polynomials of the construction:
\begin{enumerate}
\item \emph{Completeness.} For every key pair in the support of $\KeyGen$, every $x\in\Lyes$ of length $n$ and every valid witness $\rho$, the honest prover using $b_R$ independent copies of $\rho$ is rejected with probability at most $2^{-\lambda}$.
\item \emph{Adaptive soundness.} Every adversary of size at most $2^\lambda$ that makes at most $2^\lambda$ coherent decision queries outputs a pair $(X,\Pi)$ with $X\in\Lno$ and $D_{\vk}(X,\Pi)=1$ with probability at most $2^{-\lambda}$.
\end{enumerate}
All honest lengths and costs, including the number $b_R=R\,b\,r_0$ of witness copies with $r_0=45$, are polynomial in $n+\lambda$; the explicit choices of $R$ and $b$ are in \cref{sec:qma-parameters}.
\end{theorem}

\subsection{A normal form for the verifier}\label{sec:normal-form}

Call a gate a \emph{mixed-basis sign gate} if it is a Hermitian involution on at most three wires that is diagonal, with eigenvalues $\pm1$, in a tensor product of $X$ and $Z$ bases. Examples are $\mathrm{Toffoli}$ (bases $Z,Z,X$), $\CNOT$ ($Z,X$), $X$ ($X$), $\CCZ$ ($Z,Z,Z$), $\CZ$ ($Z,Z$) and $\Had^{\otimes2}\CZ\Had^{\otimes2}$ ($X,X$). A Hadamard can be replaced by sign gates. Ma and Natarajan \cite[Lemma~4.1]{MN25} express $\Had\otimes\Had$ through gates that are each diagonal in the $Z$ or the $X$ basis, using $\hat G\,\CZ\,\hat G=\SWAP\cdot(\Had\otimes\Had)$ for $\hat G=(\Had\otimes\Had)\CZ(\Had\otimes\Had)$; conjugating by $\Had\otimes\Had$ gives the form we use: with $\CZ=D$ and $\Had_2=\Had\otimes\Had$,
\begin{equation}\label{eq:hadamard}
D\,(\Had_2D\Had_2)\,D=\SWAP\cdot\Had_2 ,
\end{equation}
since the $(u,v)$ entry of either side equals $(-1)^{u_1v_2+u_2v_1}/2$ (sum over the two intermediate bits). Applied to a data wire and a fresh spectator in $\ket0$, the right side moves $\Had$ applied to the data onto the spectator and leaves $\ket+$ on the old wire; we relabel the wires and never use the old one again.

\begin{lemma}[Phase sectors]\label[lemma]{lem:sectors}
On two auxiliary wires let $S\ket j=\ket{j+1}$ for $0\le j<3$ and $S\ket3=-\ket0$, and put $\zeta=e^{i\pi/4}$. The vectors $\ket{\psi_r}=\frac12\sum_{j=0}^3\zeta^{-rj}\ket j$ for $r\in\{1,3,5,7\}$ form an orthonormal eigenbasis of $S$ with eigenvalues $\zeta^r$. Replacing every $T$ gate by $S$ controlled on the original wire implements $T^r$ in sector $r$. A Hadamard test of $S$ (a fresh control in $\ket0$, $\Had$, controlled $S$, $\Had$) returns zero with probability $(1+\cos(r\pi/4))/2$, and a strict majority of $b$ such tests distinguishes the sectors $\{1,7\}$ from $\{3,5\}$ with error at most $e^{-b/4}$ in each sector. Controlled $S$ is the product of a $\CCZ$ on the control and the pair, a Toffoli flipping the high bit controlled by the control and the low bit, and a $\CNOT$ flipping the low bit controlled by the control; all three are mixed-basis sign gates.
\end{lemma}

\begin{proof}
$S^4=-I$, the wraparound coefficient satisfies $-\zeta^{-3r}=\zeta^r$ for odd $r$, and so $S\ket{\psi_r}=\zeta^r\ket{\psi_r}$; distinct eigenvalues give orthogonality. On a control bit $c$ the controlled operation multiplies by $\zeta^{rc}$ and leaves $\ket{\psi_r}$ unchanged, which is $T^r$. The Hadamard test returns zero with probability $\abs{(1+\zeta^r)/2}^2=(1+\cos(r\pi/4))/2$, i.e.\ $(1\pm1/\sqrt2)/2$, and leaves the sector unchanged, so the test bits are independent. The deviation from $1/2$ is $1/(2\sqrt2)$, so \cref{lem:hoeffding} bounds the majority error by $e^{-2b/8}$. For the decomposition: the $\CCZ$ produces the sign on $\ket3$ for control one, and the Toffoli and $\CNOT$ then increment the pair modulo four.
\end{proof}

\begin{lemma}[Normal form]\label[lemma]{lem:normal-form}
Let $(\Lyes,\Lno)$ be in QMA. Let $r_0=45$. For every odd $b\ge21$ there is a uniform family of verifiers $V'_x$, with $\eta_b=e^{-b/18}\le1/3$, such that:
\begin{enumerate}
\item $V'_x$ acts on the statement wires (initialised to $x$), clean ancillas (initialised to zero), a witness register for $b r_0$ copies of a witness of the original verifier, and an unrestricted two-qubit phase register. It applies a sequence of mixed-basis sign gates whose schedule, for fixed $b$, depends only on $n$, and accepts on a final computational-basis readout of one wire.
\item If $x\in\Lyes$ and $\rho$ is a valid witness, then $V'_x$ accepts $\rho^{\otimes br_0}\otimes\proj{\psi_1}$ with probability at least $1-2\eta_b$.
\item If $x\in\Lno$, then $V'_x$ accepts every state of the witness and phase registers, possibly entangled with each other and with a reference, with probability at most $\eta_b$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Native gates.} Run $r_0=45$ copies of the original verifier and accept on a strict majority, computed reversibly. A strict majority fails on valid witnesses only if the fraction of accepting copies is at most $22/45<2/3-1/6$, and on a NO input it succeeds only if that fraction is at least $23/45>1/3+1/6$; by \cref{lem:hoeffding} with deviation $1/6$ (and by the eigenbasis argument below for entangled witnesses) both errors are at most $e^{-45/18}<1/12$, giving completeness at least $11/12$ and soundness at most $1/12$. Approximate the resulting unitary over the native gate set by \cref{lem:synthesis,cor:precision}, approximating every bounded-arity gate (controlled gates as a whole) with fresh scratch and total error $1/12$; the extra scratch is ignored at the output. The resulting native verifier has completeness at least $2/3$ and soundness at most $1/3$ with $r_0$ witness copies, and we expand $T^{-1}=T^7$.

\emph{Majority.} Run $b$ copies of the native verifier and compute the majority reversibly. On independent valid witnesses, \cref{lem:hoeffding} with deviation $1/6$ bounds the failure probability by $\eta_b$. If $P_x$ is the acceptance effect of one copy on its witness space, the majority effect is the sum over majority-accepting patterns of tensor products of $P_x$ (on accepting positions) and $I-P_x$; in a product eigenbasis of $P_x$ its diagonal entries are majority probabilities of independent Bernoulli variables with means at most $1/3$ on a NO input, hence at most $\eta_b$. So the bound holds for entangled witnesses.

\emph{Phase sectors.} Replace every $T$ by controlled $S$ on a common phase register (\cref{lem:sectors}), add $b$ Hadamard tests of $S$ with fresh controls, and accept iff a strict majority of the test bits is zero and the majority above accepts. The honest prover supplies sector $1$, preparable from two plus states by the phases $\zeta^{-1}$ and $\zeta^{-2}$ on the low and high wires. Sector $7$ implements the entrywise complex conjugate of the circuit; since the statement and ancilla inputs and the final readout are real, its acceptance on a witness equals the original acceptance on the conjugate witness, so its optimum is the same. Sectors $3$ and $5$ pass the sector majority with probability at most $e^{-b/4}\le\eta_b$. All controlled actions preserve the sectors and the final readout ignores the phase register, so cross terms between sectors vanish even for entangled inputs, and the acceptance probability is a convex combination of the per-sector acceptances. This gives soundness $\eta_b$ and completeness $1-2\eta_b$.

\emph{Sign gates.} Toffoli, $\CNOT$ and $X$ are sign gates, controlled $S$ is a product of three by \cref{lem:sectors}, every Hadamard (including those of the tests) is replaced by \eqref{eq:hadamard} with a fresh spectator, and the majorities and the final conjunction are reversible classical circuits. Finally $b\ge21$ gives $\eta_b\le e^{-21/18}<1/3$.
\end{proof}

\subsection{A history test and its spectral gap}\label{sec:history}

Checking a quantum proof through a Hamiltonian test whose terms are measured with single-qubit Pauli measurements goes back to Morimae, Nagaj and Schuch \cite{MNS16}, and Fitzsimons, Hajdu\v{s}ek and Morimae \cite{FHM18} make explicit the verification of a completed computation through its history state. Their verifiers receive a physical proof; here the test is applied to a pseudo-state, and the gap must be controlled for correlated signed operators (\cref{sec:signed-qma,sec:squaring}).

Pad the gate list of $V'_x$ with identities to $L-1$ gates $U_1,\dots,U_{L-1}$, where $L$ is the least power of two with $L\ge\max\{2,l+1\}$ for $l$ gates, and put $V_0=I$, $V_j=U_j\cdots U_1$. Every $U_j$ is a Hermitian involution diagonal in a product basis. For initialised data $\ket\psi$ (statement and ancillas set, witness and phase registers arbitrary) define the history state \cite{KSV02}
\[
\ket{\mathrm{hist}(\psi)}=\frac1{\sqrt L}\sum_{j=0}^{L-1}\ket{c_j}V_j\ket\psi,\qquad c_j=j\oplus\lfloor j/2\rfloor .
\]
The $c_j$ form the binary reflected Gray code on $\log L$ wires: the map is invertible (recover the bits from the most significant one) and consecutive codewords differ in exactly one bit. The honest prover prepares a uniform binary clock, applies each $U_j$ controlled on the clock being at least $j$, uncomputes all comparison bits and applies the Gray map; this is an isometry and applies to mixed inputs by linearity. Let $a$ be the total width of clock and data.

\paragraph{The slot test.} Let $K$ be the least power of two with $K\ge L+1$. Choose one of $K$ slots uniformly; every slot specifies a Pauli readout on each wire.
\begin{enumerate}
\item \emph{Input slot:} read all wires in $Z$; if the clock reads $c_0$, require the prescribed initial bits.
\item \emph{Output slot:} read all wires in $Z$; if the clock reads $c_{L-1}$, require acceptance.
\item \emph{Edge slot $j$} for $j=1,\dots,L-1$: read the clock bit that changes between $c_{j-1}$ and $c_j$ in $X$ and the other clock bits in $Z$, and read the data in the product basis diagonalising $U_j$ (in $Z$ on wires not acted on). If the unchanged clock bits match the edge, require that the product of the $X$ sign and the eigenvalue of $U_j$ be $+1$.
\item \emph{Remaining slots:} read all wires in $Z$ and pass.
\end{enumerate}
The checks are vacuous outside their clock conditions. Let $A$ be the average pass effect, $R_j=\bra{c_j}\otimes I$, $P$ the projector onto initialised data and $B$ the projector onto rejecting final data. On the two-dimensional clock space of an edge the $X$ readout of the changing bit exchanges the two times, and $U_j=U_j^\dagger=U_j^{-1}$, so the edge failure effect is
\[
\tfrac12(R_j-U_jR_{j-1})^\dagger(R_j-U_jR_{j-1}).
\]
Every history lies in the kernel of all edge failure effects and passes the input slot. For an honest YES history even a fixed slot fails with probability at most $2\eta_b/L$, since only the output slot can fail, with clock weight $1/L$.

\begin{lemma}[Spectral gap]\label[lemma]{lem:gap}
On a NO input, $\norm A\le1-g$ with $g=1/(25KL^2)$.
\end{lemma}

\begin{proof}
For a unit vector $\phi$ put $z_j=V_j^\dagger R_j\phi$ and $v=Pz_0$. Summing the failure effects of the slots,
\[
e:=K\langle\phi|(I-A)|\phi\rangle=\norm{z_0-v}^2+\frac12\sum_{j=1}^{L-1}\norm{z_j-z_{j-1}}^2+\norm{BV_{L-1}z_{L-1}}^2 ,
\]
using $V_0=I$ and $R_j\phi-U_jR_{j-1}\phi=V_j(z_j-z_{j-1})$. For $0\le j\le L-1$, the triangle inequality and Cauchy--Schwarz with weights $1,\frac1{\sqrt2},\dots$ on the norms and $1,\sqrt2,\dots$ on the other factor give
\[
\norm{z_j-v}\le\norm{z_0-v}+\sum_{r\le j}\norm{z_r-z_{r-1}}\le\sqrt{(1+2j)e}\le\sqrt{(2L-1)e}.
\]
By \cref{lem:normal-form}, an initialised input is rejected with probability at least $1-\eta_b\ge2/3$, so
\[
\sqrt{2/3}\,\norm v\le\norm{BV_{L-1}v}\le\norm{BV_{L-1}z_{L-1}}+\norm{z_{L-1}-v}\le\sqrt e+\sqrt{(2L-1)e}.
\]
Hence, using $L\ge2$,
{\ifllncs\small\fi
\[
\norm{z_j}\le\norm{z_j-v}+\norm v\le\sqrt e\Bigl(\sqrt{3/2}+\bigl(1+\sqrt{3/2}\bigr)\sqrt{2L}\Bigr)\le\sqrt{Le}\Bigl(\tfrac{\sqrt3}2+\sqrt2+\sqrt3\Bigr)\le5\sqrt{Le}.
\]}
The clock strings exhaust the clock basis, so $1=\sum_{j=0}^{L-1}\norm{z_j}^2\le25L^2e$, i.e.\ $\langle\phi|A|\phi\rangle\le1-1/(25KL^2)$. Since $0\le A\le I$, this bounds the norm.
\end{proof}

\begin{remark}[Why a further step is needed]\label[remark]{rem:two-time}
The spectral gap does not by itself bound $\Tr(WA)$ for a pseudo-state. Initialise one data bit to zero, apply $X$ and require the output zero; every initialised computation rejects. Yet $W=\frac14(I+Z_{\mathrm{data}}+X_{\mathrm{clock}}X_{\mathrm{data}})$ passes every slot: $Z_{\mathrm{data}}$ has sign $+1$ with certainty in both endpoint slots and the product of the two $X$ signs is $+1$ with certainty in the edge slot. The two nonidentity Paulis anticommute, and a pure stabilizer state has nonzero expectation only on Paulis that belong, up to sign, to its stabilizer group, so at most one of the two expectations is nonzero on any stabilizer state; hence $W\in\Lam_2$.
\end{remark}

\subsection{Bounding a signed calculation with tested triples}\label{sec:signed-qma}

One \emph{block} consists of one history (width $a$) and $6t$ triples in $t$ groups of six. The honest prover supplies $\ket{\cczk}$ on each triple. The verifier tests every triple independently by the triple test of \cref{sec:triple} and requires all tests, including the history slot, to pass. For $W\in\Lam_{a+18t}$ define
\[
w(C)=\Tr\bigl(W(C\otimes E^{\otimes6t})\bigr),
\]
so that $w(A)$ is the pass probability of a block under the ideal Pauli law of $W$. For a circuit that scores each classical branch $z$ by $s_z$, its \emph{score operator} is $C=\sum_zs_zD_z$, where $D_z$ is the effect of branch $z$ on the input.

\begin{lemma}[Signed Clifford calculation]\label[lemma]{lem:signed-qma}
Let $C$ be the score operator, on the history register, of a circuit with stabilizer ancillas, adaptive Clifford operations, Pauli measurements, independent classical randomness and at most $t$ Toffoli gates on every branch. If all scores lie in $[-1,1]$, then $\abs{w(C)}\le1$.
\end{lemma}

\begin{proof}
For each group of six triples consider the following experiment, used only in the analysis. Reserve a uniformly random site and test the other five independently.
\begin{enumerate}
\item If all five pass, output the reserved triple after the channel $\mathcal T$ of \cref{lem:twirl}, with sign $+1$.
\item If exactly one fails, test the reserved site as well; if it passes, supply $\sigma_+$ with sign $+1$ with probability $2/5$, or $\sigma_-$ with sign $-1$ with probability $3/5$.
\item Otherwise terminate with score zero.
\end{enumerate}
Write $\mathcal E(B)=\Tr(EB)$, $\mathcal F(B)=\Tr(FB)$ and $D_*=2\sigma_+-3\sigma_-$. In signed expectation the first branch applies $\mathcal T$ to each site $i$ with coefficient $1/6$ and pairs all other sites with $\mathcal E$. For a failure at site $i$ with all other sites passing, the second branch occurs for each of the five other choices of reserve and supplies the signed average $D_*/5$, so its total coefficient is $\frac56\cdot\frac15=\frac16$ for the map $D_*\mathcal F$ at $i$. By \eqref{eq:inverse-twirl} the sum of the two maps is
\[
\frac16\sum_{i=1}^6\bigl(\mathcal T_i+D_*\mathcal F_i\bigr)\otimes\bigotimes_{j\ne i}\mathcal E_j\colon\ B\longmapsto\Mg\Tr(E^{\otimes6}B),
\]
also with a reference adjoined; here every term uses the same output register. Apply these maps to all groups, multiply the signs, consume one resulting triple per Toffoli by \cref{lem:injection} and discard unused triples (using $\Tr\Mg=1$). By linearity, first on matrix units and then on arbitrary correlated inputs, the signed expectation of the whole experiment on $W$ equals $w(C)$. Every actual branch of the experiment uses only stabilizer operations and has final score in $[-1,1]$, so \cref{lem:closure} bounds the expectation by one in absolute value, even though $W$ is only a pseudo-state.
\end{proof}

\subsection{Squaring the test and repeating it on correlated blocks}\label{sec:squaring}

\paragraph{The test as a flag measurement.} Prepare and retain a uniform slot register by Hadamards. For each history wire, controlled on the predicate that the slot requests $X$ on it, swap the wire into a fresh zero wire, and apply a Hadamard to the fresh wire unconditionally. The reversible slot predicate reads the fresh wire for an $X$ outcome and the original wire for a $Z$ outcome; compute all checks reversibly into a flag and retain all work registers. Orthogonal slot labels give exactly the average effect: $A=\iota^\dagger V^\dagger DV\iota$, where $\iota$ adjoins clean work wires, $V$ is the unitary and $D$ projects the flag onto one. Controlled swaps and reversible logic use only Clifford gates and Toffolis.

\paragraph{Squaring.} Suppose a test has effect $C=\iota^\dagger V^\dagger DV\iota$. Run $V$, copy the flag to a fresh wire, undo $V$ and check that all original work wires are zero. On the branch with clean work and copied flag one the operator on the input is $\iota^\dagger V^\dagger DV\iota=C$, so the effect of this branch is $C^2$; with copied flag zero the operator is $I-C$ and the effect is $(I-C)^2$. Complementing the latter event gives a test with effect $2C-C^2$. Computing the zero check and the copied flag into one new flag shows that the $C^2$ test again has the form $\iota'^\dagger V'^\dagger D'V'\iota'$, so the construction iterates.

Choose $k$ to be the least power of two with $k\ge(2a+2)/g$. Iterate the squaring for $C=A,A^2,\dots,A^{k/2}$ and form the test of $2C-C^2$ at each level. If $s_i$ and $u_i$ are the gate count and width at level $i$, either next circuit has gate count at most $2s_i+O(u_i)$ and width $O(u_i)$, using a linear chain of Toffolis for the zero check; hence for a constant $c_{\mathrm{sq}}>1$ that depends only on the gate set, all are bounded by $(s_0+u_0)c_{\mathrm{sq}}^{\log k}$. Let $t$ be the maximum of one and the Toffoli counts of these circuits. The same circuits are used for every $x$, with the bits of $x$ supplied as constants, so $t$ depends only on the public values $n$ and $b$, and it can be computed in polynomial time by generating and counting the gates.

\begin{lemma}[Gap on a pseudo-state]\label[lemma]{lem:pseudo-gap}
On every NO input, every $W\in\Lam_{a+18t}$ satisfies $w(A)\le1-1/(2k)$.
\end{lemma}

\begin{proof}
By \cref{lem:signed-qma} applied to the test of $2C-C^2$ (scores in $[0,1]$, at most $t$ Toffolis), $2w(C)-w(C^2)\le1$, i.e.\ $1-w(C^2)\le2(1-w(C))$. Iterating over $C=A,A^2,\dots,A^{k/2}$ gives $1-w(A^k)\le k(1-w(A))$. For every tensor Pauli $P'$ on the history register, scoring the sign of $P'$ is a Clifford experiment, so $\abs{w(P')}\le1$; and $2^{-a}\abs{\Tr(P'A^k)}\le\norm{A^k}$ because the trace sums $2^a$ diagonal entries of $P'A^k$, each bounded by $\norm{A^k}$. Expanding $A^k$ in the Pauli basis and using \cref{lem:gap},
\[
\abs{w(A^k)}\le4^a\norm{A}^k\le4^a(1-g)^k\le4^ae^{-gk}\le e^{-2}(4e^{-2})^a<\tfrac12 .
\]
Hence $k(1-w(A))>1/2$. The spectral decay was used only to bound ordinary matrix coefficients of $A^k$.
\end{proof}

\begin{lemma}[Repetition on correlated blocks]\label[lemma]{lem:repetition}
Let $m=R(a+18t)$ and let $W\in\Lam_m$ be independent of the uniform slots and triple directions of $R$ blocks. On a NO statement, under the ideal joint Pauli law of $W$ all blocks pass with probability at most $(1-1/(2k))^R$.
\end{lemma}

\begin{proof}
Condition on any positive-probability prefix of choices and outcomes of the first blocks. Summing the outcome projectors of later blocks gives the identity, so the probability of the prefix does not depend on later choices, and the later choices remain independent and uniform. By \cref{lem:closure} the conditional marginal on the next block belongs to $\Lam_{a+18t}$, so \cref{lem:pseudo-gap} bounds its pass probability. Averaging over passing prefixes and iterating gives the claim.
\end{proof}

\subsection{Key generation, proof and private verification}\label{sec:qma-construction}

With $R$ blocks put
\[
m=R(a+18t),\qquad N=\sum_{j=1}^3\binom{2m}j,\qquad\ell_{\mathrm{tape}}=R\log K+18Rt+\binom{2m}3 .
\]
A \emph{tape} consists of $R$ slots, $6Rt$ three-bit directions and the free weight-three coordinates of \eqref{eq:mask}; every tape gives a legal question. The slots and directions specify a global commuting list $C$ of $m$ independent single-site and triple Paulis on all $m$ wires; let $\beta$ map a tape to the mask $\Mask(\Tsym,\gamma)$ of $C$ for the fixed extension rule $\Tsym$ and the free coordinates $\gamma$ of the tape. This map is deterministic polynomial time and does not depend on the statement: $x$ is used only in the input slot, to check the prescribed initial bits after reading the $Z$ signs. The fields of the tape are ordered as listed, and a slot word is read as a binary index.

\ifdim\dimexpr\pagegoal-\pagetotal\relax<5\baselineskip\newpage\fi
\begin{construction}[Private verification of a QMA statement]\label[construction]{con:qma}
\leavevmode
\begin{enumerate}
\item $\KeyGen(1^\lambda,\mathbf B)$. The verifier computes the parameters of \cref{sec:qma-parameters}. It generates a key $\tk$ of the puncturable function of \cref{lem:tree} with $n$-bit addresses and $\ell_{\mathrm{tape}}$-bit outputs, and sets $H(x)=F_{\tk}(x)$. For every $j\in[N]$ let $\Lay_j$ be the layout (\cref{def:posp}) with private description $z=(\sigma,\kappa,\kappa',x^\circ,o)$, consisting of a selector bit $\sigma$, a tree key $\kappa\in\{0,1\}^{u_0}$, sibling seeds $\kappa'\in\{0,1\}^{nu_0}$, a target address $x^\circ\in\{0,1\}^n$ and an override bit $o$, and with public address $x\in\{0,1\}^n$, that computes
\[
f_z(x)=\begin{cases}\beta(F_\kappa(x))_j&\text{if }\sigma=0,\\ o&\text{if }\sigma=1\text{ and }x=x^\circ,\\ \beta(F_{(x^\circ,\kappa')}(x))_j&\text{if }\sigma=1\text{ and }x\ne x^\circ,\end{cases}
\]
where $F_{(x^\circ,\kappa')}$ is evaluation with the punctured key $(x^\circ,\kappa')$ of \cref{con:tree}; the circuits $\Lay_1,\dots,\Lay_N$ are padded to a common size, and the description length is $p=(n+1)u_0+n+2$. For each $j$, the verifier runs $\Gen(\Lay_j,z_j)$ with independent coins on the honest description $z_j=(0,\tk,0^{nu_0},0^n,0)$, whose program is $f_{z_j}(x)=\beta(H(x))_j$. The public key $\pk$ consists of the header, the public bounds, the schedule, the layouts and the ordered helper public keys. The verifier publishes $\pk$ and keeps the secret verification key $\vk$, which contains $\pk$, $\tk$ and all private helper keys.
\item $\Prove(\pk,x,\rho^{\otimes b_R})$: partition the copies into $R$ groups of $br_0$, prepare one history per group with sector-one phase register and initialised data, and supply $6Rt$ triples in state $\ket{\cczk}$. Run the prover of \cref{con:spcpm} jointly on the $m$ wires, invoking every helper at address $x$ with fresh workspace. Send the helper replies, the $2m$ control bits and the $N$ target bits. The prover receives no tape and no feedback.
\item $\Read(\vk,x,\pi)$: reject an invalid statement encoding or an invalid outer proof length. Recompute $H(x)$, the slots, the directions, the list and the modes. Decode each helper's reply at address $x$ (\cref{def:posp}), evaluate \eqref{eq:sign}, and return one exactly if every history and triple check passes. Since $\Dec$ is total, malformed internal replies are decoded like all others; there is no global validity check of inactive helpers, which would interfere with the comparison of Pauli statistics.
\end{enumerate}
\end{construction}

\begin{lemma}[Completeness]\label[lemma]{lem:qma-completeness}
For every key pair $(\pk,\vk)$ in the support of $\KeyGen$ and every $x\in\Lyes$ chosen after seeing $\pk$, the honest prover is rejected with probability at most $2R\eta_b/L+N\eta+\epsilon_{\mathrm{synth}}$, where $\epsilon_{\mathrm{synth}}$ bounds the total gate approximation error.
\end{lemma}

\begin{proof}
For a fixed key pair and a YES input, each block's slot fails on the honest history with probability at most $2\eta_b/L$ and all ideal triples pass for every direction, so the ideal Born law rejects with probability at most $2R\eta_b/L$. The modes at $x$ form a valid mask for the list selected by $H(x)$, and at fixed $(\pk,\vk,x)$ the data state is independent of the fresh helper invocations, so the per-key, per-address completeness of \cref{thm:spcpm} (with the prediction bound of \cref{def:posp}) adds $N\eta$, even if $x$ and the witness were chosen after inspecting $\pk$. No randomness of the tape is needed. Finite gates add $\epsilon_{\mathrm{synth}}$ by \cref{cor:precision}.
\end{proof}

\subsection{Adaptive soundness with a coherent decision oracle}\label{sec:qma-soundness}

Fix a NO statement $x^*$ of length $n$ and an adversary of size $T$ that makes at most $Q$ queries. For a key pair and a decision procedure $D$, the final \emph{score} is $\ind_{X=x^*}D(x^*,\Pi)$ for the output $(X,\Pi)$, and zero on malformed outputs; all reductions can hardwire $x^*$ and evaluate the score without deciding the promise problem. For the norm estimate below we purify the execution by retaining coins, controls and measurement records; the actual reductions run the original circuit, since tracing out these registers recovers its state at each query.

\paragraph{Refreshing the target.} First switch the $N$ private descriptions, one at a time, from $z_j$ to the punctured representation $(1,0^{u_0},\kappa'_*,x^*,\beta(H(x^*))_j)$, where $(x^*,\kappa'_*)=\tk\{x^*\}$; by \cref{lem:tree} the old and new programs compute the same function on the whole address space. In each comparison the reduction knows $\tk$, computes all modes, and generates the other helpers itself; with $S=\{0,1\}^n$ and the common-mode circuit $x\mapsto\beta(H(x))_j$, it answers every query reversibly with the challenged restricted decoder (uncomputing all scratch after the answer has been XORed in) and uses the same decoder in the final score. By \cref{def:posp} these changes cost at most $N\xi$. Next, with $\tk\{x^*\}$ the punctured key and $\omega^*$ the target tape, evaluate the verifier with
\[
H^*(x)=\begin{cases}\omega^*&x=x^*,\\ F_{\tk\{x^*\}}(x)&x\ne x^*,\end{cases}
\]
and with overrides $\beta(\omega^*)_j$; for the true target tape this changes nothing. Replace $\omega^*$ by an independent uniform string: given the sibling seeds and the candidate tape a reduction generates all helpers and evaluates all decisions, so \cref{lem:tree} bounds the cost by $\epstree$. Call the result the \emph{refreshed experiment}; only its target tape is uniform and independent of the punctured data.

\begin{lemma}[Target feedback disabled]\label[lemma]{lem:blanked}
In the refreshed experiment, answer every oracle query at $x^*$ by zero and all other queries as before. For every sender within the reduction budgets, the probability that it returns a candidate at $x^*$ accepted by the refreshed target checker is at most
\[
s=\bigl(1+2^{m+1}N\xi\bigr)\Bigl(1-\frac1{2k}\Bigr)^R .
\]
\end{lemma}

\begin{proof}
Fix the candidate $(x^*,0^{L_Q})$, with $L_Q$ the honest proof length of \cref{sec:qma-parameters}, and replace by it a missing output, an output $(X,\Pi)$ with $X\ne x^*$ and an output with an invalid outer encoding; such outputs have score zero, so this can only increase the success probability. For $b\in\F_2^N$ let $\mathsf{Exp}(b)$ be the experiment in which helper $j$ has the punctured description with override $b_j$, the oracle answers zero at $x^*$ and the true decision (computed from $\tk\{x^*\}$) elsewhere, the sender runs and outputs its candidate, and every helper's reply is decoded at $x^*$; the event $\mathsf B$ is certain. This is a comparison family with gap $\xi$ (\cref{def:comparison-family}). Indeed, if $b,b'$ differ only at $j$, the two descriptions agree on $S=\{x:x\ne x^*\}$ with common mode $\beta(F_{\tk\{x^*\}}(x))_j$, computable from the punctured data; a reduction generates all other helpers itself and simulates each oracle call coherently: it computes the indicator of $x\ne x^*$, conditions every necessary call to the restricted decoder of helper $j$ on that bit, decodes the other helpers locally, XORs the decision into the answer register and uncomputes all work registers. On the target subspace this is exactly the identity, as in the blanked oracle. Afterwards it decodes all helpers $j'\ne j$ at $x^*$ with its own keys and runs the test. \Cref{def:posp} bounds the gap by $\xi$ for each such reduction, including all its calls.

By \cref{lem:static-comparison} there is a single $W'\in\Lam^+_m$ with $\Tr W'=1+2^m\tau=1+2^{m+1}N\xi$ such that $\Pr_{\mathsf{Exp}_C}[R(C)=v]\le\Tr(W'\Pi_{C,v})$ for every commuting list $C$ and all $v$; in particular $W=W'/\Tr W'\in\Lam_m$ does not depend on the slots and directions. In the refreshed experiment the target tape is uniform, so given its slots and directions the free coordinates are uniform and the overrides have exactly the law of $\mathsf{Exp}_C$ for the corresponding list $C$. Summing the domination over the accepting outcomes for these choices, averaging over the choices and applying \cref{lem:repetition} gives the bound. No repetition or conditioning of the cryptographic comparison is required.
\end{proof}

\begin{proposition}[Restoring the decision bit]\label[proposition]{prop:restore}
With the actual key generation algorithm and decision oracle, the probability of adaptive false acceptance is at most
\begin{equation}\label{eq:qma-soundness}
2^n\Bigl((2Q+1)^2s+N\xi+\epstree\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
The argument is the hybrid method of \cite{BBBV97} in the form of the one-way-to-hiding lemma \cite{Unr15,AHU19}, applied to the target set of a fixed statement. Fix the coins used to generate the keys in the refreshed experiment, write $D_*$ for the refreshed decision and $D_0(x,\pi)=\ind_{x\ne x^*}D_*(x,\pi)$; the controlled oracles $O_*$ and $O_0$ act identically on disabled calls. Let $\psi_i$ be the purified state just before query $i$ with oracle $O_0$, let $\Pi_i$ project onto enabled queries to $x^*$ whose candidate passes the refreshed checker, and put $w_i=\norm{\Pi_i\psi_i}^2$; define $\psi_{\mathrm{out}},\Pi_{\mathrm{out}},w_{\mathrm{out}}$ likewise at the output. Branches that use fewer calls are padded with calls whose enable wire is off.

For each $i$, the sender that runs the original circuit with oracle $O_0$ until just before query $i$, measures its enable, address and proof registers, and submits the measured pair (or the fixed candidate on a disabled, terminated or wrongly addressed branch) succeeds with probability at least $w_i$ and uses at most $i-1$ queries. Hence $\E w_i\le s$ by \cref{lem:blanked}, and likewise $\E w_{\mathrm{out}}\le s$; the expectations are over the randomness of key generation, and each bound may use a different pseudo-state.

Let $\phi_{\mathrm{out}}$ be the final state with all answers restored. The two query gates coincide outside $\Pi_i$, so $(O_*-O_0)\Pi_i=O_*-O_0$, and with $U_{>i}$ the restored suffix after query $i$,
\[
\phi_{\mathrm{out}}-\psi_{\mathrm{out}}=\sum_{i=1}^QU_{>i}(O_*-O_0)\Pi_i\psi_i,\qquad\norm{\Pi_{\mathrm{out}}\phi_{\mathrm{out}}}\le\sqrt{w_{\mathrm{out}}}+2\sum_{i=1}^Q\sqrt{w_i},
\]
since the suffix is an isometry, the projection is contractive and $\opnorm{O_*-O_0}\le2$. The triangle inequality in $L^2$ over the randomness of key generation bounds the root mean square of the left side by $(2Q+1)\sqrt s$, so the refreshed success probability is at most $(2Q+1)^2s$. Undoing the two refreshing comparisons costs $N\xi+\epstree$; each simulates the whole adversary, which is why these errors are added outside the query factor. Finally, the events for different targets $x^*\in\Lno$ are disjoint, and there are at most $2^n$ of them.
\end{proof}

\subsection{Parameters and efficiency}\label{sec:qma-parameters}

\begin{proof}[Proof of \cref{thm:qma}]
Put $B_0=n+3\lambda+10$ and start with $b=21$. For each trial compute $L,K,a,g,k$ and set $R=2kB_0$; replace $b$ by $2b+1$ until
\[
2R\,2^{-\lfloor b/18\rfloor}\le2^{-B_0}.
\]
The left side bounds $2R\eta_b$. The loop terminates at a polynomial $b$ because $\log R=O(\log(b+n+\lambda))$ while the decay exponent grows linearly in $b$. Then fix $t,m,N,\ell_{\mathrm{tape}}$ in this order; the squaring recurrence and all these choices have polynomial cost.

Let $D_{\mathrm{crypt}}=B_0+m+1+\lceil\log N\rceil$ and let $\nrep$ be the least odd integer with $\nrep\ge8D_{\mathrm{crypt}}$. We need
\[
\epstree\le2^{-B_0},\qquad\max\{\xi,\eta\}\le2^{-D_{\mathrm{crypt}}} .
\]
Fix an integer $c>1/\delta$ and let $B_{\mathrm{pub}}$ be the number of wires and gates of the classical circuit that maps a tape to the list $C$ and its modes $\beta$ and evaluates the acceptance predicate of the blocks on the signs (it depends on $n,m,R,t,K$ but not on any LWE dimension). For \cref{thm:qma} set $T=Q=2^\lambda$ once and for all. This fixes the parameters independently of the polynomial number of submissions. Put
\[
\mathsf b=B_{\mathrm{pub}}+n+\lambda+\ell_{\mathrm{tape}}+D_{\mathrm{crypt}}+\lceil\log(T+Q+2)\rceil+10 .
\]
Take for both the tree and the helpers the least power of two $d\ge\max\{d_0,\mathsf b^c\}$, with independent coins. First use the tree parameters to compute the sizes of both tree representations and of the padded circuits for the modes, and then generate the helpers.

\emph{Size of the reductions.} Each reduction runs at most one adversary or one prefix with one copy of its advice, computes at most $Q$ oracle answers and one final score. A reversible evaluation of a Boolean circuit of size $s'$ takes $O(s')$ gates with clean scratch, and one simulated decision needs at most two calls to each restricted decoder (computation and uncomputation). For ordinary helper keys this is a local computation; for a challenged key the restricted oracle is supplied in the program comparison and implemented by the reduction of \cref{thm:posp} in the subsequent LWE comparison. In the disabled-target case, testing the sign of one fixed Pauli at the target uses only known keys. Hence each final LWE test has at most $(T+Q+1)\poly(\mathsf b,d)$ gates, including the generation of the other keys and of all public data, with one hardwired address, query index or Pauli as needed. The tree, the layouts and the row lengths are fixed polynomials in $\mathsf b,d$, and so are the prefactors of the elementary errors in \cref{lem:tree} and \cref{thm:posp}. Since $d^\delta$ eventually dominates every fixed multiple of $\mathsf b+\log d$ (\cref{rem:scaling}), all tests fit $2^{d^\delta}$ and both error budgets hold; also $\eta=e^{-\nrep/8}\le2^{-D_{\mathrm{crypt}}}$. No test enumerates the choices of its hardwired data.

\emph{Soundness.} Now $2^{m+1}N\xi\le2^{-B_0}$ and $(1-1/(2k))^R\le e^{-B_0}$, so $s\le(1+2^{-B_0})e^{-B_0}\le2^{1-B_0}$. For $Q\le2^\lambda$, $(2Q+1)^2\le9\cdot2^{2\lambda}$, so \eqref{eq:qma-soundness} is at most $2^n2^{-B_0}(18\cdot2^{2\lambda}+2)\le2^{n+2\lambda+5-B_0}=2^{-\lambda-5}$.

\emph{Completeness.} Let $G_{\mathrm{hon}}$ bound the number of elementary operations of the honest algorithm before synthesis. Apply \cref{lem:synthesis} with clean-input isometry error $2^{-B_0}/(G_{\mathrm{hon}}+1)$ per nonnative rotation, including controlled rotations as whole gates, with fresh zero wires that are retained and ignored. By \cref{cor:precision}, $\epsilon_{\mathrm{synth}}\le2^{-B_0}$, and \cref{lem:qma-completeness} gives rejection probability at most $3\cdot2^{-B_0}\le2^{-\lambda}$. The approximation is confined to the honest algorithm; the classical decision and its reversible evaluation are exact.

\emph{Lengths and costs.} All helpers use the description length $p=(n+1)u_0+n+2$ of the layouts $\Lay_j$ and a common padded row size, with the row index $j$ in the public layout. With the counts of \cref{sec:osp} and $b_{\mathrm{row}}$ the random bits per helper, the public key length, full verifier storage, proof length and number of random bits used for key generation (excluding layouts and format fields) satisfy
{\ifllncs\small\fi
\[
P_Q=NP_{\mathrm{row}},\quad K_Q\le P_Q+u_0+NK_{\mathrm{row}},\quad L_Q=NR_{\mathrm{row}}+2m+N,\quad b_Q=u_0+Nb_{\mathrm{row}} .
\]}
The $N$ helper invocations cost $O(N(C+1)(\nrep+1)u^{16})$ in the notation of \cref{sec:osp}; the $R$ history preparations cost $O(Ra)$ for initialisation and routing plus $O(RL\log L)$ for clock arithmetic and controlled sign gates; the $6Rt$ triples cost $O(Rt)$; and the network adds $m$ plus states, at most $3N$ CNOTs and $2m+N$ readouts. Thus a constant multiple of $N(C+1)(\nrep+1)u^{16}+R(a+L\log L+t)+m+N$ suffices for $G_{\mathrm{hon}}$, and synthesis adds $O(G_{\mathrm{hon}}(B_0+\log(G_{\mathrm{hon}}+1)))$ gates and wires. Verification adds one tree evaluation, the binary linear algebra of \eqref{eq:mask}, $O(m(N+m))$ bit operations for the $m$ signs and $O(m)$ for the slot and triple predicates. The witness count is $b_R=Rbr_0$. The verifier holds the same key throughout.

\emph{Arbitrary budgets.} For a prescribed size bound $T_{\max}$ and query bound $Q_{\max}$, run the construction with $\lambda'=\max\{\lambda,\lceil\log(T_{\max}+1)\rceil,\lceil\log(Q_{\max}+1)\rceil\}$. The honest costs then depend polynomially on the logarithms of these bounds, and the error is at most $2^{-\lambda'}\le2^{-\lambda}$.
\end{proof}

\section*{Disclosure of AI assistance}
\addcontentsline{toc}{section}{Disclosure of AI assistance}

This work was developed through extensive interaction between the human authors and two AI systems, ChatGPT (OpenAI) and Claude (Anthropic). The human authors formulated the research problem, non-interactive classical verification of QMA, and suggested several directions of investigation, including existing protocols for the classical verification of quantum computation (CVQC), secure two-party computation between a classical client and a quantum server, oracle-model constructions, quantum correlation-intractable hashing, and the Fiat--Shamir transform. Guided by these suggestions, the AI systems developed the base construction for QMA verification.

The human authors subsequently directed the research by raising concerns about complexity-theoretic barriers, suggesting relevant cryptographic techniques, and proposing approaches to simplifying the construction and its analysis, including separating amplification from the underlying protocol and exploring connections to no-signalling correlations. They also directed the extension of the QMA results to adaptive verification and to reuse of the verifier's public key.

The human authors proposed the central abstraction underlying this work: the isolation of an LWE-based cryptographic primitive on which the QMA verifier is built. The AI systems contributed substantially to the formalization and development of this abstraction, the design of the constructions, their security analyses, the mathematical proofs, and the preparation of the manuscript.

\ifllncs
    \bibliographystyle{plain}
    \pdfbookmark[1]{References}{references}
\else
    \bibliographystyle{alpha}
    \phantomsection
    \addcontentsline{toc}{section}{References}
\fi
\bibliography{abbrev0,bibliography}

\end{document}